\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,array,needspace,longtable}
\usepackage[margin=.95in,headheight=14pt]{geometry}
\usepackage{tikz}
\usetikzlibrary{positioning,arrows.meta,calc}
\usepackage[colorlinks=true,linkcolor=red,citecolor=blue,urlcolor=blue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\hypersetup{pdftitle={Simplicity of the first positive Neumann eigenvalue on geodesic triangles in space forms},pdfauthor={Santiago Pineda Montoya},pdfsubject={Spectral geometry and elliptic boundary value problems}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Sph}{\mathbb S^2}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cM}{\mathcal M}
\newcommand{\grad}{\nabla}
\newcommand{\sg}{S_K}
\newcommand{\la}{\lambda}
\newcommand{\co}{C_K}
\newcommand{\dn}{\partial_\nu}
\newcommand{\D}{\mathbb D}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Area}{\mathcal A}
\newcommand{\T}{^{\mathsf T}}
\allowdisplaybreaks[2]
\title{Simplicity of the first positive Neumann eigenvalue\\ on geodesic triangles in space forms}
\author{Santiago Pineda Montoya}
\date{}
\begin{document}
\maketitle
{\renewcommand{\thefootnote}{}\footnotetext{\emph{Date:} 11 December 2026.\newline\emph{2020 Mathematics Subject Classification:} Primary 58J50, 35P15; Secondary 35J25, 35B05.\newline\emph{Key words and phrases:} Neumann eigenvalues, multiplicity, geodesic triangles, space forms, Hatcher's conjecture, mixed eigenvalues, shape derivative.}}
\begin{abstract}
Hatcher conjectured that the first positive Neumann eigenvalue of a nonequilateral geodesic triangle of constant curvature is simple. An analytic proof of this conjecture is given in every curvature, for spherical triangles contained in an open hemisphere: the eigenvalue is double exactly for equilateral triangles. The result extends Hatcher's theorem for nonacute hyperbolic triangles, the planar theorems of Siudeja and of Chen, Gui and Yao, and the nonacute spherical theorem of Seto, Wei and Xia. For acute triangles two monotone boundary traces of the Euclidean eigenfunction are continued along a path of curved triangles; the continuation uses a strict ordering of mixed eigenvalues obtained by conformal reflection. For spherical triangles with three obtuse angles a vector eigenvalue problem is realized on a weighted disk made of four copies of the triangle, and the signs of its eigenfunctions give three restrictions on the radial critical distance. When all sides exceed a quarter of a great circle, the symmetric matrix of a double first positive pair has invertible differential with respect to the three labelled side lengths. The key estimate compares a weighted inequality for trace-free Hessians with the mass in three disjoint sectors and reduces to a polynomial inequality with positive coefficients. A maximum of the common eigenvalue over a compact set of hypothetical exceptions then gives a contradiction.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*{\l@section}{\@dottedtocline{1}{0em}{2em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction and main result}\label{sec:intro}

The question studied here is whether the first positive Neumann eigenvalue of a geodesic triangle of constant curvature is simple. The introduction recalls the problem and what was known, states the main theorem together with the results it improves, describes the method of proof with a diagram of the dependencies between the results, and fixes the notation used throughout.

\subsection{The problem and previous results}\label{sec:intro-problem}

Let $T$ be the interior of a nondegenerate geodesic triangle with finite vertices in the complete simply connected surface $M_K$ of constant curvature $K$. The sides are minimizing segments. For $K>0$ the closed triangle is assumed to lie in an open hemisphere, and $T$ is the convex triangle bounded by the three segments. The Neumann eigenvalues of the nonnegative Laplace operator on $T$, counted with multiplicity, are written
\[
 0=\mu_0(T)<\mu_1(T)\le\mu_2(T)\le\cdots .
\]
Thus $\mu_1(T)$ is simple exactly when $\mu_1(T)<\mu_2(T)$.

Hatcher proved that $\mu_1(T)$ is simple for every nonacute triangle of negative curvature \cite[Corollary~1.4]{Hatcher}, and conjectured, right after that corollary, that the same holds for every nonequilateral triangle in every curvature. In the plane, Siudeja proved simplicity for every nonequilateral triangle \cite[Theorem~1.2]{Siudeja}, and Chen, Gui and Yao described the critical points, the vertex values and the nodal line of the first eigenfunction \cite[Theorem~1.2]{CGY}. On the sphere, Seto, Wei and Xia proved simplicity for nonacute triangles of diameter at most $\pi/2$ outside the birectangular family \cite[Theorem~1.4]{SWX}, together with a comparison with a mixed eigenvalue \cite[Proposition~4.1]{SWX} that is used below. The spherical problem also contains triangles with three obtuse angles, including the regular octant and a one-parameter family of larger equilateral triangles. Their double eigenvalues prevent an unrestricted extension of the hyperbolic nonacute conclusion. The question addressed here is simplicity only: nothing is asserted about interior critical points of first eigenfunctions.

\subsection{Main result}\label{sec:intro-results}

The main theorem settles Hatcher's conjecture in every curvature.

\begin{mainthm}\label{thm:main}
For a triangle as above with side lengths $a,b,c$,
\[
 \mu_1(T)=\mu_2(T)\quad\Longleftrightarrow\quad a=b=c .
\]
In the equality case $\mu_2(T)<\mu_3(T)$.
\end{mainthm}

Theorem~\ref{thm:main} contains Hatcher's Corollary~1.4 \cite{Hatcher}, which covers nonacute triangles of negative curvature, and proves the conjecture stated after that corollary for every nonequilateral triangle of every curvature. In the plane it reduces to the theorems of Siudeja \cite[Theorem~1.2]{Siudeja} and of Chen, Gui and Yao \cite[Theorem~1.2]{CGY}. On the sphere it extends the theorem of Seto, Wei and Xia \cite[Theorem~1.4]{SWX}, which covers nonacute triangles of diameter at most $\pi/2$, to every triangle in an open hemisphere. The cases not covered by previous work are therefore the acute triangles of nonzero curvature and the spherical triangles with three obtuse angles.

Four intermediate results carry the proof, and each of them improves a known statement. Theorem~\ref{thm:order} orders, in every curvature, the mixed eigenvalues with one Dirichlet side, and separately those with two Dirichlet sides, according to the lengths of those sides. In the plane the ordering with two Dirichlet sides is due to Siudeja \cite[Theorem~1.1]{S}, the ordering with one Dirichlet side was conjectured by him \cite[Conjecture~1.2]{S}, and the complete ordering was proved by Chen, Gui and Yao \cite[Theorem~1.3]{CGY}; Theorem~\ref{thm:order} carries to curved triangles the comparisons between problems with the same number of Dirichlet sides. Theorems~\ref{main} and~\ref{iso} establish simplicity for acute triangles of curvature $\pm1$, a class covered neither by Hatcher's Corollary~1.4 nor by the theorem of Seto, Wei and Xia, and so extend to curved triangles the planar simplicity of Siudeja and of Chen, Gui and Yao. Theorem~\ref{thm:short-side} gives simplicity for spherical triangles with three obtuse angles and a side of length at most $\pi/2$. Such triangles have a side longer than $\pi/2$, hence diameter larger than $\pi/2$, so they lie outside the range of \cite[Theorem~1.4]{SWX}. Finally, for spherical triangles with three obtuse angles and three sides longer than $\pi/2$, Theorem~\ref{thm:sheets} proves the trace test on all three sides and the strict bound $p<\pi/A_i$ at each vertex, and Theorem~\ref{thm:rank} proves that the matrix of a double first positive pair has invertible differential with respect to the side lengths. These two results have no counterpart in previous work.

\subsection{Method of proof}\label{sec:method}

At multiplicity two, evaluation of a real basis along the boundary gives a phase winding once around the circle. Green's identity with a radial eigenfunction forces two crossings of a single critical radius on each side where the phase changes by less than $\pi$. This gives a restriction on the angle cosines in the acute case. On the sphere it separates acute triangles from triangles with three obtuse angles, with the regular octant as the only right-angled possibility, at eigenvalue six. Section~\ref{sec:nodal} proves these facts. Its spherical Dirichlet comparison follows the rotational idea of Ashbaugh and Levine \cite{AshbaughLevine} and the elementary eigenfield construction of Appendix~\ref{app:obtuse}, which uses only the scalar equations and corner expansions.

\emph{Acute triangles.} Section~\ref{sec:order} orders the mixed ground energies by the lengths of the Dirichlet sides, extending a part of the planar comparisons in \cite{S,CGY}. The conformal map of the disk onto the triangle is normalized by three boundary marks, and the conformal densities at reflected points are compared; in positive curvature a uniform integrability estimate keeps the negative set small along a deformation. Section~\ref{sec:acute} continues the two weakly increasing boundary traces of a Euclidean eigenfunction along a path that is linear in the cosines of the angles. Strictness on the open edges is proved and vertex zeros are excluded. On a two-dimensional first eigenspace the resulting class of normalized eigenfunctions would be a proper nonempty subset of a circle that is both open and closed. The two isosceles configurations are treated separately.

\emph{Spherical triangles with three obtuse angles.} For this angle class the vector spectrum of Appendix~\ref{app:obtuse} gives simplicity when a side has length at most $\pi/2$. For longer sides the vector problem is represented in Section~\ref{sec:sheets} by a scalar transmission problem on four copies of the triangle. Topological restrictions on its sign domains give the missing third trace test and a strict upper bound on the spherical degree $p$ defined by $\mu_1=p(p+1)$. These conclusions also hold at double equilateral points.

\emph{Rank and maximality.} A real symmetric matrix of order two has three independent entries, and the three side lengths are independent local parameters. At a double eigenvalue the matrix of the isolated pair is scalar. If its derivative is invertible, every nearby scalar matrix occurs, and in particular the common eigenvalue can increase locally. To exploit this, an invertibility theorem and a compact set on which a hypothetical exception can be maximized are both needed. The shape identity of Section~\ref{sec:rank} reduces a loss of rank to the equality of two quadratic forms; a change of the two eigenfunctions makes their mean ambient gradients orthogonal. Keeping both directions in the Hessian estimate gives a lower bound for a matrix norm in Section~\ref{sec:hessian}. The same matrix has an upper bound from the mass of one sector at a time and from three smaller disjoint sectors taken together. Section~\ref{sec:scalar} proves the strict separation of the two bounds for every degree in $(1,2)$. Section~\ref{sec:global} treats the octant, excludes accumulation on the equilateral line and proves compactness on each relevant superlevel set; the final contradiction uses a maximum of the common eigenvalue. Figure~\ref{fig:dependencies} shows how the results depend on one another and on the cited results.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  res/.style={draw,rounded corners=2pt,align=center,inner sep=3pt,minimum height=8mm,text width=2.75cm},
  ext/.style={res,dashed,draw=black!55,fill=black!5},
  main/.style={res,very thick,fill=blue!6},
  arr/.style={-Latex,draw=black!70}]
\def\dx{3.25}\def\dy{1.55}
\node[ext]  (EU)  at (0,0)        {\cite{Siudeja} Thm.~1.2\\ \cite{CGY} Thm.~1.2};
\node[ext]  (H)   at (\dx,0)      {\cite{Hatcher}\\ \S\S3--4, Lem.~5.2,\\ Thm.~1.6, Cor.~1.4};
\node[ext]  (SWX) at (2*\dx,0)    {\cite{SWX}\\ Prop.~4.1, Thm.~1.4};
\node[ext]  (AL)  at (3*\dx,0)    {\cite{AshbaughLevine}\\ \S3};
\node[res]  (T31) at (0,-\dy)     {Thm.~\ref{thm:order}\\ Lemmas~\ref{lem:corners}--\ref{lem:sign}\\ mixed order};
\node[res]  (L21) at (\dx,-\dy)   {Lemma~\ref{lem:trace}\\ nodal arc, trace test};
\node[res]  (PA2) at (3*\dx,-\dy) {Prop.~\ref{prop:vector}\\ vector spectrum};
\node[res]  (L44) at (0,-2*\dy)   {Lemmas~\ref{strict}--\ref{nozero}\\ strict signs};
\node[res]  (L22) at (\dx,-2*\dy) {Lemma~\ref{lem:radial}\\ radial obstruction};
\node[res]  (P23) at (2*\dx,-2*\dy) {Prop.~\ref{prop:angle-classes}\\ angle classes};
\node[res]  (TA1) at (3*\dx,-2*\dy) {Thm.~\ref{thm:short-side}\\ a short side};
\node[res]  (T41) at (0,-3*\dy)   {Thms.~\ref{main} and~\ref{iso}\\ acute triangles};
\node[res]  (T51) at (2*\dx,-3*\dy) {Thm.~\ref{thm:sheets}, Cor.~\ref{cor:critical}\\ weighted disk};
\node[res]  (T61) at (2*\dx,-4*\dy) {Thm.~\ref{thm:rank}, full rank\\ Sections~\ref{sec:rank}--\ref{sec:scalar}};
\node[res]  (L9)  at (3*\dx,-4*\dy) {Lemmas~\ref{lem:oct}--\ref{lem:compact}\\ octant and\\ compactness};
\node[main] (TA)  at (1.5*\dx,-5*\dy) {Theorem~\ref{thm:main}};
\draw[arr] (H) -- (T31);
\draw[arr] (H) -- (L21);
\draw[arr] (SWX) -- (L21);
\draw[arr] (AL) -- (L21);
\draw[arr] (PA2) -- (L21);
\draw[arr] (PA2) -- (TA1);
\draw[arr] (PA2) -- (T51);
\draw[arr] (T31) -- (L44);
\draw[arr] (L21) -- (L22);
\draw[arr] (L22) -- (L44);
\draw[arr] (L22) -- (P23);
\draw[arr] (L22) -- (T51);
\draw[arr] (L44) -- (T41);
\draw[arr] (EU.west) to[out=200,in=160,looseness=1.1] (T41.west);
\draw[arr] (T51) -- (T61);
\draw[arr] (T51) -- (L9);
\draw[arr] (TA1) -- (L9);
\draw[arr] (P23.east) to[out=-20,in=110] (L9.north west);
\draw[arr] (T61) -- (L9);
\draw[arr] (T41) -- (TA);
\draw[arr] (L9) -- (TA);
\end{tikzpicture}
\caption{Dependencies between the results. Dashed gray boxes are cited results, the thick box is the main theorem, and an arrow from one box to another means that the second result uses the first. Some arrows are omitted for readability: Lemmas~\ref{strict}--\ref{nozero} use \cite[Theorem~1.6]{Hatcher}; Theorem~\ref{iso} uses \cite[Theorem~1.1, Corollary~1.4]{Hatcher} and \cite[Theorem~1.4]{SWX}; Theorem~\ref{thm:sheets} also uses Lemma~\ref{lem:trace}; Theorem~\ref{thm:rank} also uses Proposition~\ref{prop:vector}; Theorem~\ref{thm:main} also uses \cite[Theorem~1.2]{Siudeja} in the plane and \cite[Corollary~1.4]{Hatcher} for nonacute hyperbolic triangles.}
\label{fig:dependencies}
\end{figure}

No step of the proof uses floating-point computation. The only finite calculation is the expansion of two polynomials with integer coefficients in Section~\ref{sec:scalar}, whose coefficients are printed in Appendix~\ref{app:coeff}. Two independent programs in exact rational arithmetic recompute this expansion and compare it with every printed coefficient. They are archived on Zenodo \cite{Code}, as described in \hyperref[sec:code]{Code and reproducibility} at the end.

\subsection{Notation and conventions}\label{sec:notation}

Multiplying the metric by a constant $c>0$ multiplies all eigenvalues by $c^{-1}$ and preserves multiplicities, so $K\in\{-1,0,1\}$ may be assumed except along rescaled paths. Let $S_K$ solve $S_K''+KS_K=0$ with $S_K(0)=0$, $S_K'(0)=1$, and put $C_K=S_K'$; thus $S_1(r)=\sin r$, $S_0(r)=r$ and $S_{-1}(r)=\sinh r$. Boundary data in a form domain are imposed by traces. All eigenfunctions are taken real; complex test functions are indicated explicitly. The symbols in the first part of the following table keep the stated meaning throughout and are not used with any other meaning. Those in the second part are fixed in Sections~\ref{sec:rank}--\ref{sec:global}, where they are not used with any other meaning.

\begin{center}
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.67\linewidth}@{}}
\toprule
Symbol & Meaning\\\midrule
\endhead
$M_K$, $S_K$, $C_K$ & simply connected surface of curvature $K$; $S_K''+KS_K=0$, $S_K(0)=0$, $S_K'(0)=1$; $C_K=S_K'$\\
$\cQ_G(u)$, $\cM_G(u)$ & energy $\int_G|\nabla u|^2\dd A$ and mass $\int_Gu^2\dd A$ on a domain $G$, with $\dd A$ the intrinsic area\\
$\mu_j(G)$, $\lambda_1^D(G)$ & Neumann eigenvalues, $\mu_0=0$; first Dirichlet eigenvalue\\
$\lambda(G;E)$ & first mixed eigenvalue on $G$ with Dirichlet data on the union of sides $E$ and Neumann data on the rest of $\partial G$\\
$B_K(R)$ & geodesic disk of radius $R$ in $M_K$\\
$\partial_\nu$ & derivative in the exterior unit conormal $\nu$ (written without subscript)\\
$\Phi_\lambda$, $\nu_K(R)$, $\nu_\pm$, $r_*$ & regular radial solution \eqref{eq:zero-angular}; first positive radial Neumann eigenvalue of $B_K(R)$; $\nu_\pm=\nu_{\pm1}$; the critical radius of Lemma~\ref{lem:radial}\\
$V_i$, $e_i$, $s_i$, $A_i$ & vertex, opposite side, side length and interior angle (Sections~\ref{sec:sheets}--\ref{sec:global} and Appendix~\ref{app:obtuse}); in Sections~\ref{sec:order} and~\ref{sec:acute} the vertices are named by single letters, which also denote the angles\\
$n_i$, $r_i$ & exterior unit normal of the plane of $e_i$; $r_i=-\cos A_i$\\
$p$, $\gamma$ & spherical degree $\mu_1=p(p+1)$; vector energy $\gamma=p(p-1)$\\\midrule
\multicolumn{2}{@{}l}{\emph{Sections~\ref{sec:rank}--\ref{sec:global}}}\\[2pt]
$\Omega$, $T$, $X$ & spherical triangle; real symmetric matrix of order three; position vector\\
$\mathcal E$, $M(s)$ & real first positive eigenspace; matrix of the first positive pair in labelled side coordinates $s$\\
$F[u]$, $E_u$, $B_i$ & ambient gradient field of the harmonic extension of $u$; its energy matrix; angle variation matrix \eqref{eq:Bi}\\
$D_w$, $D$, $|\cdot|_*$ & normalized vertex matrix \eqref{eq:Dw}; its weighted difference \eqref{eq:matrixD}; Frobenius norm divided by $\sqrt2$\\
$\mathcal J(R)$, $\mathsf I$, $\mathsf J$ & radial square integral; its lower bounds at $\pi/4$ and $\pi/2$\\\bottomrule
\end{longtable}
\end{center}

Every symbol not in the table is local: it is defined in the section where it appears, at its first use, and keeps that meaning only there. A symbol bound inside a single proof keeps its meaning only in that proof. In Sections~\ref{sec:nodal}--\ref{sec:acute} and Appendix~\ref{app:obtuse} the triangle is written $T$, and in Section~\ref{sec:scalar} the auxiliary constants and polynomials are written in sans-serif type.

\subsection{Organization}\label{sec:organization}

Section~\ref{sec:nodal} studies nodal lines, the radial obstruction and the spherical angle classes. Section~\ref{sec:order} proves the ordering of mixed eigenvalues, and Section~\ref{sec:acute} proves simplicity for acute triangles of nonzero curvature. Section~\ref{sec:sheets} studies the weighted disk for spherical triangles with three obtuse angles and long sides. Sections~\ref{sec:rank}--\ref{sec:scalar} prove the full rank theorem, and Section~\ref{sec:global} concludes the proof of Theorem~\ref{thm:main}. Appendix~\ref{app:obtuse} treats the spherical vector problem and triangles with a short side, and Appendix~\ref{app:coeff} lists the integer coefficients of the final polynomial comparison.

\section{Nodal traces and radial comparison}\label{sec:nodal}

At a double eigenvalue, Green's identity supplies two linear constraints on the same boundary flux. The geometry of the nodal arc converts those constraints into a lower bound on the number of sign changes.

The first positive eigenvalue is the minimum of the Rayleigh quotient $\cQ_T(u)/\cM_T(u)$ over nonzero $u\in H^1(T)$ with $\int_Tu=0$. Equivalently, it is the minimum of $\cQ_T(u)/\min_{c\in\R}\cM_T(u-c)$ over nonconstant $u\in H^1(T)$. In a projective (gnomonic or Klein) chart the metric is smooth on a neighborhood of the closed triangle and the boundary is Lipschitz, so $H^1(T)$ embeds compactly in $L^2(T)$ and the min--max principle for closed forms applies to every Neumann, Dirichlet or mixed problem used below.

\subsection{The first nodal arc and its trace on a side}\label{sec:trace}

Suppose that $\mu_1(T)$ is double and let $u,w$ be a real basis of its eigenspace. A side $e$ of $T$ \emph{satisfies the trace test} if every continuous function $\omega\not\equiv0$ on the closed side $e$ that has finitely many zeros and satisfies $\int_e\omega u\dd s=\int_e\omega w\dd s=0$ changes sign at least twice in the open side. The test does not depend on the choice of the basis.

\begin{lemma}[Nodal arc and edge traces]\label{lem:trace}
Let $T$ be a nondegenerate spherical geodesic triangle in an open hemisphere. Every nonzero real eigenfunction of $\mu_1(T)$ has a single nodal arc, with two distinct endpoints on $\partial T$ and no other zero on $\partial T$, and its interior zeros are regular. The eigenspace of $\mu_1(T)$ has dimension at most two. If it has dimension two, at least two sides of $T$ satisfy the trace test, and if moreover $\diam T\le\pi/2$, all three sides satisfy it. On every Euclidean or hyperbolic triangle the same conclusions hold, and in the double case all three sides satisfy the trace test.
\end{lemma}

\begin{proof}
\emph{Step 1. Local structure of zeros.}
The local expansion of \cite[Sections~3--4]{Hatcher} is recalled here, with estimates for the angular series. At a vertex take geodesic polar coordinates $(r,\theta)$ with $0<\theta<\beta$, where $\beta$ is the angle. Let $x=S_K(r)/(1+S_K'(r))$. The metric is $4(\dd x^2+x^2\dd\theta^2)/(1+Kx^2)^2$. Test the weak equation on annular sectors with a single Neumann angular mode $\cos(\alpha_m\theta)$, $\alpha_m=m\pi/\beta$, $m=0,1,\ldots$, multiplied by a compactly supported radial function. The corresponding Fourier coefficient has radial factor $x^{\alpha_m} v_m(x)$, where
\[
 v_m(0)=1,\qquad
 v_m'(x)=-x^{-2\alpha_m-1}\int_0^x\frac{4\mu_1t^{2\alpha_m+1}}{(1+Kt^2)^2}v_m(t)\dd t.
\]
Indeed, on $[0,x_0]$ the integrated equation is a contraction for $x_0$ small. With $L=\max_{[0,x_0]}4\mu_1/(1+Kx^2)^2$, the integral operator has norm at most $Lx_0^2/(4\alpha_m+4)$. Take $Lx_0^2/4<1/3$ so $|v_m-1|\le1/2$ uniformly in $m$. A second solution obtained by reduction of order has leading power $x^{-\alpha_m}$ for $m\ge1$ and a logarithm for $m=0$. It has infinite energy and is excluded in each mode by the finite energy of the eigenfunction.

The Fourier coefficients $c_m(x_0)$ at $x_0$ are bounded by the $L^2$ norm of the trace on the circle $x=x_0$. Since the coefficient at radius $x$ is $c_m(x_0)\,x^{\alpha_m}v_m(x)/(x_0^{\alpha_m}v_m(x_0))$ and $1/2\le v_m\le 3/2$, the $m$th mode and its angular derivative are bounded by $C(1+\alpha_m)(x/x_0)^{\alpha_m}$ for $x\le x_0$. Thus the vertex value comes from the constant mode. When it vanishes, let $m\ge1$ be the first nonzero index, which exists by unique continuation. After division by $x^{\alpha_m}$ the remaining modes are bounded in $C^1([0,\beta])$ by $C\sum_{j>m}(1+\alpha_j)^2x_0^{-\alpha_m}(x/x_0)^{\alpha_j-\alpha_m}$, which tends to zero with $x$, while $v_m(x)\to1$. Hence the series divided by $x^{\alpha_m}$ converges as $x\downarrow0$ in $C^1([0,\beta])$ to the nonzero multiple $c_m(x_0)x_0^{-\alpha_m}v_m(x_0)^{-1}\cos(\alpha_m\theta)$. Each of the $m$ simple zeros in $(0,\beta)$ therefore persists as exactly one zero on every sufficiently small circle, by strict monotonicity near it. These zeros vary smoothly with positive radius, and the function has no other zeros near the vertex. Hence exactly $m$ nodal arcs leave it.

In the interior the solution is analytic in conformal coordinates. At a zero its first nonzero homogeneous term is harmonic, so a zero of order $k$ has $2k$ incident arcs by the same angular argument. Across an open side even reflection gives an analytic solution, whose leading term at a zero is a multiple of $r^k\cos(k\theta)$ in conformal polar coordinates based on that side. Thus $k$ arcs enter $T$, with $k\ge2$ if the tangential derivative also vanishes. No side segment is nodal by uniqueness for the zero Cauchy data. These descriptions give a finite graph on $\overline T$ by compactness. In particular every zero has a neighborhood meeting only the branches just described, and the singular points and boundary zeros are isolated.

\emph{Step 2. Eigenvalue comparisons.}
In all three geometries the comparison
\begin{equation}\label{eq:AL-comparison}
 \mu_1(T)\le\lambda_1^D(T).
\end{equation}
is needed. On the sphere it follows from a direct version of the rotational derivative argument of Ashbaugh and Levine \cite[Section~3]{AshbaughLevine}. Let $\phi$ be a Dirichlet ground state and put $\mathbf G=x\times\nabla\phi$ for the unit position vector $x$. Each coordinate is a derivative of $\phi$ along a divergence-free Killing field, so it has zero integral by the zero trace of $\phi$. The field belongs to $H^1$ and satisfies
\[
 \sum_{k=1}^3\cQ_T(G_k)=\lambda_1^D(T)\sum_{k=1}^3\cM_T(G_k).
\]
Only the construction of the Dirichlet fields and the corner estimates in the proof of Proposition~\ref{prop:vector} are used here. They follow from odd reflection, separation in a sector of angle less than $\pi$, and a cutoff at each corner. In particular they require no nodal assertion, spectral comparison, or sign property of the triangle. The identity is the weak field equation tested on $\mathbf G$ itself, since $\mathbf G$ is orthogonal to the exterior normal on each side and its normal derivative is parallel to that normal. Applying the scalar Neumann inequality to each coordinate proves \eqref{eq:AL-comparison}, as $\int_T|\mathbf G|^2=\cQ_T(\phi)>0$.

For $K\le0$, and also for $K=1$ with $\diam T\le\pi/2$, the stronger comparison
\[
 \mu_1(T)\le\lambda(T;\partial T\setminus e)\le\lambda_1^D(T)
\]
holds for every side $e$. Here $\lambda(T;\partial T\setminus e)$ has Neumann condition on $e$ and Dirichlet condition on the other two sides. The right inequality is form-domain inclusion. For the left one a common proof is given, based on the test functions of Hatcher \cite[Lemma~5.2]{Hatcher} and Seto, Wei and Xia \cite[Proposition~4.1]{SWX}.

Put $\lambda=\lambda(T;\partial T\setminus e)>0$, let $\varphi$ be a mixed ground state, and write
\[
 \mathcal B(f,g)=\int_T(\nabla f\cdot\nabla\overline g-\lambda f\overline g).
\]
The next step constructs $\eta\in H^1(T;\C)$ satisfying $-\Delta \eta=\lambda \eta$, $\partial_\nu \eta=0$ on $e$, and $\mathcal B(\eta,\eta)\le0$, with nonzero trace on the open Dirichlet edges. Green's identity then gives $\mathcal B(\eta,\varphi)=\int_{\partial T}\varphi\,\partial_\nu\overline\eta\dd s=0$, because $\varphi$ vanishes on the Dirichlet edges and $\partial_\nu\eta=0$ on $e$; also $\mathcal B(\varphi,\varphi)=0$. Choose $(\alpha,\beta)\in\C^2\setminus\{0\}$ with $\int_T(\alpha\eta+\beta\varphi)=0$ and put $f=\alpha\eta+\beta\varphi$. The two functions are independent, since only $\eta$ has nonzero trace on the Dirichlet edges, so $f\ne0$, and $\mathcal B(f,f)=|\alpha|^2\mathcal B(\eta,\eta)\le0$. The real and imaginary parts $f_1,f_2$ of $f$ have zero mean and satisfy $\cQ_T(f_1)+\cQ_T(f_2)\le\lambda(\cM_T(f_1)+\cM_T(f_2))$, so one of them is a nonzero mean-zero trial of quotient at most $\lambda$. Hence $\mu_1(T)\le\lambda$.

In the plane use $\eta=\exp(i\sqrt\lambda\,s)$ for the linear coordinate $s$ parallel to $e$. In the hyperbolic upper half-plane with $e$ vertical take $\eta=y^q$, $q=(1-\sqrt{1-4\lambda})/2$, where the square root is nonnegative when real. Then $q(1-q)=\lambda$ and $|q|^2\le\lambda$. Thus in both geometries the equation and boundary condition hold and $|\nabla \eta|^2\le\lambda|\eta|^2$ pointwise.

On the sphere take $e=AB$ in $\{z=0\}$ with third vertex $C$ at height $h>0$, where $z=x_3$. Denote angles by $A,B,C$ and opposite lengths by $a,b,c$. Write $\varpi(\varpi+1)=\lambda$, $\varpi>0$, and use
\[
 \eta=(x_1+ix_2)^\varpi .
\]
Since $A$ and $B$ lie on the equator and all vertex products are nonnegative by $\diam T\le\pi/2$, the horizontal projections of the three vertices have pairwise nonnegative scalar products. Three nonzero plane vectors with pairwise angles at most $\pi/2$ lie in an arc of directions of length at most $\pi/2$: of the three consecutive gaps between their directions, which add up to $2\pi$, one must be at least $3\pi/2$. The horizontal projection of a point of $\overline T$ is a nonnegative combination of the projections of the vertices, so it lies in a closed quadrant, and it vanishes only at a vertex whose projection vanishes, which can only be $C$. Hence $\arg(x_1+ix_2)$ has a continuous branch on $\overline T$ minus the pole, and $\eta$ is well defined. The function is the restriction of a homogeneous harmonic function of degree $\varpi$ and is even across the equator. At a polar vertex its size and gradient are $O(r^\varpi)$ and $O(r^{\varpi-1})$ in distance $r$ to that vertex, so $\eta\in H^1$. The identity $\mathcal B(\eta,\varphi)=0$ follows first for bounded mixed tests cut off near that vertex, then for all mixed tests by truncation and the logarithmic cutoff described in Appendix~\ref{app:obtuse}. For $\mathcal B(\eta,\eta)$ the extra boundary integral on a circle of radius $r$ is $O(r^{2\varpi})$.

On $AC$ and $BC$ the exterior normal derivatives of $z$ are the constants $\cos A$ and $\cos B$, since the exterior normal to $e$ is $-(0,0,1)$ and the angle between exterior normals is supplementary to the corner angle. Along $AC$ at distance $s$ from $A$, $z=\sin A\sin s$ increases up to $h$ since $b\le\pi/2$, and likewise on $BC$. Since $|\eta|^2=(x_1^2+x_2^2)^\varpi=(1-z^2)^\varpi$ and $\partial_\nu(1-z^2)^\varpi=0$ on $e$, where $z=0$, the real part of Green's identity gives
\[
\begin{split}
 \mathcal B(\eta,\eta)&=\tfrac12\int_{\partial T}\partial_\nu(1-z^2)^\varpi\dd s\\
 &=-\varpi\int_0^h z(1-z^2)^{\varpi-1}
 \left(\frac{\cos A}{\sqrt{\sin^2 A-z^2}}+
       \frac{\cos B}{\sqrt{\sin^2 B-z^2}}\right)\dd z .
\end{split}
\]
These integrals are understood as limits at $h$, with both numerators zero when $h=1$. From $h=\sin b\sin A=\sin a\sin B$ and the cosine law $\cos A=(\cos a-\cos b\cos c)/(\sin b\sin c)$ and its analogue for $B$,
\[
 h(\cot A+\cot B)=\sin b\cos A+\sin a\cos B=\frac{(\cos a+\cos b)(1-\cos c)}{\sin c}=(\cos a+\cos b)\tan(c/2)\ge0,
\]
since $a,b\le\pi/2$. As $\cot A+\cot B=\sin(A+B)/(\sin A\sin B)$ and $0<A+B<2\pi$, this gives $A+B\le\pi$, so $\cos A\ge-\cos B$. For $0<z<h$ the function $t\mapsto t/\sqrt{1-z^2-t^2}$ is odd and increasing on $|t|<\sqrt{1-z^2}$, an interval containing both cosines. The parenthesis is nonnegative, proving $\mathcal B(\eta,\eta)\le0$.

\emph{Step 3. The nodal graph is a path.} Let $u$ be a nonzero real eigenfunction of $\mu_1(T)$. Since $\int_Tu=0$, there are at least two nodal domains. For each domain $G$ let $u_G$ agree with $u$ there and be zero elsewhere. The function belongs to $H^1(T)$, with gradient $\mathbf 1_G\nabla u$. The traces match on the nodal arcs, and the finitely many junctions can be excised in the weak derivative formula since $u$ is bounded and the lengths of the excision circles tend to zero. Testing the equation with $u_G$ gives $\cQ_T(u_G)=\mu_1\cM_T(u_G)$. If there were three domains, a nonzero combination of two such restrictions could be chosen with zero integral. The disjoint interiors give this combination quotient $\mu_1$, so it is a minimizer and hence an eigenfunction. It vanishes on the third domain, contradicting unique continuation. This argument includes arbitrary multiplicity. Suppose that the nodal graph contains a cycle. Choose a simple cycle in a projective chart. Its bounded Jordan region lies in $T$ by convexity, and its closure meets the polygon boundary only at points of the cycle, necessarily among the finitely many boundary zeros. Any nodal domain $\Omega_0$ in that region therefore gives a restriction with zero boundary trace almost everywhere. It belongs to $H^1_0(T)$ after extension by zero and has quotient $\mu_1(T)$. Therefore $\lambda_1^D(T)\le\mu_1(T)$, and \eqref{eq:AL-comparison} gives equality. Then the extension by zero is a Dirichlet ground state of $T$ that vanishes on a nonempty open set, which contradicts the positivity of the Dirichlet ground state. Hence the nodal graph is a forest.

Let $N_\partial$ be the number of vertices of the nodal graph on $\partial T$, $N_c$ its number of connected components, $N_{\rm int}$ its number of interior vertices and $N_E$ its number of edges, after inserting vertices of degree two where needed so that the graph is simple. Every vertex of degree one lies on $\partial T$, because interior zeros have at least two incident arcs, and every tree has at least two vertices of degree one. Hence $N_\partial\ge2N_c$. Adding the boundary circle, subdivided at the $N_\partial$ boundary vertices, yields a connected planar graph with $N_{\rm int}+N_\partial$ vertices and $N_E+N_\partial$ edges. By Euler's formula the number of its faces inside the disk is
\[
 1+(N_E+N_\partial)-(N_{\rm int}+N_\partial)=1+N_E-N_{\rm int}=1+N_\partial-N_c,
\]
where the last equality uses $N_E=N_{\rm int}+N_\partial-N_c$ for a forest. The faces inside the disk are the two nodal domains, so $N_\partial=N_c+1$. Together with $N_\partial\ge2N_c$ this gives $N_c=1$ and $N_\partial=2$. The nodal graph is a tree with exactly two vertices on $\partial T$, both of degree one, so it is a path whose two endpoints are its only boundary points. All interior vertices have degree two, so every interior zero is regular by Step~1. This proves the assertion on the nodal arc.

\emph{Step 4. Dimension.} Fix a vertex and consider the linear map that sends an eigenfunction of $\mu_1(T)$ to its first two angular coefficients at that vertex (the coefficients of $m=0$ and $m=1$ in Step~1). If both vanish for a nonzero eigenfunction, then by Step~1 at least two nodal arcs leave the vertex, which contradicts Step~3. The map is therefore injective into $\R^2$, and the eigenspace has dimension at most two.

\emph{Step 5. The phase of the traces.} Assume that the eigenspace is two-dimensional, with real basis $u,w$, and put $F=(u,w)$ on $\partial T$. If $F(x)=0$ at a point $x$ of an open side, choose $(c_1,c_2)\ne0$ with $c_1\partial_\tau u(x)+c_2\partial_\tau w(x)=0$, where $\partial_\tau$ is the tangential derivative. Then $c_1u+c_2w$ has both value and gradient zero at $x$, by the Neumann condition, so by Step~1 at least two nodal arcs leave $x$, which contradicts Step~3. If $F$ vanishes at a vertex, the combination with vanishing first angular coefficient gives the same contradiction. Hence $F\ne0$ on $\partial T$, and the phase $F/|F|\colon\partial T\to S^1$ is defined. On an open side its derivative does not vanish, since otherwise the combination orthogonal to $F(x)$ would have a double zero at $x$. At a vertex the unique combination (up to scale) that vanishes there has a nonzero first angular coefficient. Its leading term is a nonzero multiple of $r^{\pi/\beta}\cos(\pi\theta/\beta)$ and has opposite signs on the two incident sides. Hence the phase takes values on opposite sides of its vertex value along the two incident edges. Since it is strictly monotone locally on each open edge, it is a local homeomorphism at the vertex as well. A local homeomorphism between circles is a covering. For each direction $\vartheta\in S^1$ the points where the phase equals $\vartheta$ or $-\vartheta$ are the zeros on $\partial T$ of the combination orthogonal to $\vartheta$, and by Step~3 there are exactly two of them. Thus the covering has one sheet. Orient $\partial T$ so that the phase increases. The increments of the phase along the three sides are positive and add up to $2\pi$, so at least two of them are less than $\pi$.

\emph{Step 6. The trace test on a side with increment less than $\pi$.} Let $e$ be such a side. The values of the phase on the closed side $e$ form an arc of length less than $\pi$, so some combination of $u$ and $w$ is strictly positive on the whole closed side. For a point $x$ of the open side, the combination orthogonal to $F(x)$ vanishes at $x$ and, because the phase is strictly monotone on $e$ and does not reach the antipodal direction there, it has no other zero on $e$ and changes sign at $x$. Let $\omega\not\equiv0$ be continuous on $e$ with finitely many zeros. If $\omega$ does not change sign in the open side, pairing it with the positive combination gives a nonzero integral. If it changes sign exactly at one point $x$, pairing it with the combination that changes sign at $x$, signed suitably, gives a nonzero integral. Hence a weight orthogonal to both traces changes sign at least twice, and $e$ satisfies the trace test.

\emph{Step 7. All sides in the mixed comparison range.}
Suppose $K\le0$ or $K=1$ and $\diam T\le\pi/2$. No first positive Neumann eigenfunction can have both nodal endpoints on one closed side $e$. Indeed, the arc and the subsegment joining the endpoints in $e$ enclose a nodal domain meeting the other two sides at most at vertices. Its restriction extended by zero is an admissible mixed trial of quotient $\mu_1(T)$ by Step~3. By Step~2 it would attain $\lambda(T;\partial T\setminus e)$ and vanish on a nonempty open set, contradicting unique continuation. In the double case a phase increment at least $\pi$ along $e$ would give two antipodal directions on that closed side. The combination orthogonal to them would have both endpoints there. Thus every increment is less than $\pi$, and Step~6 gives the trace test on all three sides.
\end{proof}

\subsection{The unique radial critical distance}\label{sec:radial}

For $K\in\{-1,0,1\}$ let $\Phi_\lambda$ be the regular radial solution of
\begin{equation}\label{eq:zero-angular}
 (S_K\Phi_\lambda')'+\lambda S_K \Phi_\lambda=0,\qquad
 \Phi_\lambda(0)=1,\quad \Phi_\lambda'(0)=0.
\end{equation}
Let $\nu_K(R)$ be the first positive radial Neumann eigenvalue of the disk $B_K(R)$ (with $R<\pi$ if $K=1$), and write $\nu_+=\nu_1$ and $\nu_-=\nu_{-1}$. Then $\nu_K(R)$ is the principal Dirichlet eigenvalue on $(0,R)$ of
\begin{equation}\label{eq:radial-operator}
 -y''+\left(-\frac K4+\frac{3}{4S_K(r)^2}\right)y,
\end{equation}
with the regular condition at $r=0$. Indeed, differentiating \eqref{eq:zero-angular} shows that $Z=\Phi_\lambda'$ satisfies $Z''+(S_K'/S_K)Z'+\bigl(\lambda-K-S_K'^2/S_K^2\bigr)Z=0$, where $S_K''=-KS_K$ was used. The Liouville substitution $y=\sqrt{S_K}\,Z$ removes the first-order term and, by $S_K'^2=1-KS_K^2$, gives $-y''+(-K/4+3/(4S_K^2))y=\lambda y$. The regular behavior is $y=O(r^{3/2})$. Conversely, let $y$ be a nontrivial regular solution at a positive eigenvalue $\lambda$ of the Dirichlet problem and put $Z=y/\sqrt{S_K}$. Its leading expansion is $Z(r)=c_1r+O(r^3)$, $c_1\ne0$, with a differentiated expansion by the indicial equation. Put
\[
 \Phi(r)=-\lambda^{-1}\lim_{t\downarrow0}
 \left(Z'(t)+\frac{S_K'(t)}{S_K(t)}Z(t)\right)+\int_0^r Z(t)\dd t.
\]
The limit is $2c_1$. The derivative of $Z'+(S_K'/S_K)Z+\lambda\Phi$ is identically zero by the equation for $Z$, and its value at zero is zero by construction. Dividing $\Phi$ by its nonzero initial value gives \eqref{eq:zero-angular}, with the Neumann condition at $R$ precisely when $y(R)=0$. The one-dimensional potential is positive for all three curvatures. This correspondence identifies the lowest Dirichlet mode with the first positive radial Neumann mode and shows that its radial derivative has one sign in $(0,R)$.

At a singular endpoint the form used is the Friedrichs form, the closure of the energy of \eqref{eq:radial-operator} on compactly supported smooth functions. Near zero the two exponents are $3/2$ and $-1/2$, and only the regular solution is square integrable. For $K=1$ the value $\nu_+(\pi)$ is also defined by this one-dimensional problem, with the same regular condition in $\pi-r$ at the right endpoint. The form domain is $H_0^1(0,R)$. The potential is positive and bounded above by a constant times $1+r^{-2}+(R-r)^{-2}$. The one-dimensional Hardy inequality at each end therefore bounds the form by the squared $H_0^1$ norm, and the converse bound follows from Poincar\'e's inequality. In particular the form domain embeds compactly in $L^2$. The ground state can be chosen nonnegative by taking its absolute value. An interior zero would then give zero Cauchy data, so the ground state is strictly positive on the open interval. Orthogonality now identifies any eigenfunction of one sign as a ground state. Extending a ground state by zero proves monotonicity under enlargement of the interval. Equality would make that extension a ground state vanishing on an open subinterval, so the decrease is strict, including at $R=\pi$. In the flat case \eqref{eq:radial-operator} is the Bessel operator of order one, $y=\sqrt r\,J_1(\sqrt\lambda r)$, and $\nu_0(R)=j_{1,1}^2/R^2$, where $j_{1,1}$ is the first positive zero of $J_1$.

For an acute spherical triangle with angles $A,B,C$ opposite the sides $a,b,c$, all sides are shorter than $\pi/2$ by the cosine law for angles, $\cos a=(\cos A+\cos B\cos C)/(\sin B\sin C)>0$, and the diameter equals the longest side. Indeed, let $m_{\min}>0$ be the smallest pairwise scalar product of the three unit vertex vectors, which is positive because all sides are shorter than $\pi/2$. Any two convex combinations of the vertex vectors have scalar product at least $m_{\min}$ and norm at most one, and normalizing them can only increase their scalar product, which stays positive. Every point of the closed triangle is the normalization of such a combination, so the cosine of the distance between two points of the triangle is at least $m_{\min}$, with equality for the extremal pair of vertices. In particular Lemma~\ref{lem:trace} applies to every side of an acute spherical triangle.

\begin{lemma}[Radial obstruction]\label{lem:radial}
Let $D=\diam T$ and $\mu=\mu_1(T)$. The function $\Phi_\mu'$ has at most one zero in $(0,D]$. Assume that $\mu$ is double, and let $e$ be a side that satisfies the trace test and along which the distance from the opposite vertex is not constant. Then $\Phi_\mu'$ has a zero $r_*\in(0,D]$, and the distance from the opposite vertex crosses $r_*$ exactly twice in the open side $e$, with a sign change at each crossing. The radius $r_*$ is independent of the side, and $\mu=\nu_K(r_*)$. If $\mu$ is double and either $K\le0$ or $T$ is acute spherical, then, with $a$ the shortest side and $h$ the altitude to it,
\begin{equation}\label{eq:radial-obstruction}
 h<r_*<a,\qquad
 \nu_K(a)<\mu\le \lambda_1^D(B_K(D/2)).
\end{equation}
In each of these cases every altitude of $T$ is shorter than $r_*$.
\end{lemma}

\begin{proof}
\emph{The upper bound for $\mu$.}
Choose $x_1,x_2\in\overline T$ realizing $D$ and write $R=D/2$. On the sphere $R<\pi/2$ by the open hemisphere hypothesis. For $i=1,2$ extend the positive Dirichlet ground state of the disk $B_i=B_K(x_i,R)$ by zero and restrict it to $T$, obtaining $\phi_i\in H^1(T)$. Simplicity and rotational invariance make the ground state radial, and integration of its radial equation gives strict decrease for $0<\varrho=d(x_i,\cdot)<R$.

Let $\mathbf n$ be the outward unit normal on an open side, so that $\partial_\nu$ is the derivative in the direction $\mathbf n$. Wherever the distance is differentiable there,
\[
 S_K(\varrho)\partial_\nu\varrho=
 \begin{cases}
 -x_i\cdot\mathbf n& K=1,\\
 (x-x_i)\cdot\mathbf n& K=0,\\
 -\langle x_i,\mathbf n\rangle_L& K=-1 .
 \end{cases}
\]
Indeed the first and third identities follow from $\cos\varrho=x_i\cdot x$ and $\cosh\varrho=-\langle x_i,x\rangle_L$, with Lorentz signature $(-,+,+)$. All three expressions are nonnegative by the supporting half-space property, and strictly positive for $x_i$ opposite the side. Thus $\partial_\nu\phi_i\le0$ on $\partial T\cap B_i$. The intersection $T\cap B_i$ is convex with nonempty interior, hence Lipschitz in projective coordinates. Green's identity there, with zero trace on the circular part, gives for $\Lambda=\lambda_1^D(B_K(R))$
\[
 \cQ_T(\phi_i)=\Lambda\cM_T(\phi_i)+\int_{\partial T\cap B_i}\phi_i\,\partial_\nu\phi_i\dd s
 \le\Lambda\cM_T(\phi_i).
\]
The two open disks are disjoint by the triangle inequality. Both trials are nonzero and their mass and energy cross terms vanish. A nonzero mean-zero combination therefore gives $\mu\le\Lambda$.

\emph{At most one zero.}
Use $\psi(r)=S_K(r)^{-1/2}\sin(\pi r/R)$ in the Dirichlet quotient on $B_K(R)$. It vanishes at $R$ and belongs to $H_0^1$ since $\psi=O(r^{1/2})$ and $\psi'=O(r^{-1/2})$ at the center. With $y=\sqrt{S_K}\psi$ integration by parts gives
\[
 \int_0^R S_K\psi'^2\dd r
 =\int_0^R\left(y'^2-\left(\frac K4+\frac{1}{4S_K^2}\right)y^2\right)\dd r .
\]
The boundary term vanishes because $(S_K'/S_K)y^2$ tends to zero at each end. Dividing by $\int_0^R S_K\psi^2\dd r=\int_0^R y^2\dd r$ gives
\[
 \mu\le\Lambda<-\frac K4+\frac{\pi^2}{R^2}
 =-\frac K4+\frac{4\pi^2}{D^2}.
\]
If $\Phi_\mu'$ had two zeros in $(0,D]$, restrict $Y=\sqrt{S_K}\Phi_\mu'$ to its first two nodal intervals and extend each restriction by zero to $(0,D)$. Both belong to the Friedrichs form domain and have quotient $\mu$ for \eqref{eq:radial-operator}. Indeed $Y=O(r^{3/2})$ and $Y'=O(r^{1/2})$ make the boundary term vanish at zero, and $Y$ vanishes at the remaining endpoints. Their mass and energy cross terms vanish as well, even if the second zero equals $D$. Min--max gives a second eigenvalue at most $\mu$, whereas comparison with $-\mathrm d^2/\mathrm d r^2-K/4$ with Dirichlet endpoints gives at least $4\pi^2/D^2-K/4$. This is a contradiction.

\emph{The crossings.} Let $V_e$ be the vertex opposite $e$ and $\varrho=d(V_e,\cdot)$, and let $u$ be an eigenfunction of $\mu$. Green's identity for $u$ and $\Phi_\mu(\varrho)$, which solves the same equation and is smooth on $\overline T$, gives $\int_{\partial T}u\,\partial_\nu\Phi_\mu(\varrho)\dd s=0$ because $\partial_\nu u=0$. On the two sides through $V_e$ the function $\varrho$ has zero normal derivative, and on $e$ one has $\partial_\nu\varrho>0$ by the computation in the first paragraph, now with strict inequality because $V_e$ does not lie on the great circle or geodesic of $e$. Thus
\[
 \int_e u(x)\,\Phi_\mu'(\varrho(x))\,\partial_\nu\varrho(x)\dd s=0
\]
for every eigenfunction $u$. Since $\varrho$ is not constant on $e$, the weight $\Phi_\mu'(\varrho)\,\partial_\nu\varrho$ is nonzero as a function and real-analytic on a neighborhood of the closed side in its supporting geodesic. Indeed the vertex is off that geodesic, and in the spherical case the closed side avoids the antipode. Thus it has finitely many zeros, and by the trace test it changes sign at least twice in the open side. As $\partial_\nu\varrho>0$, the sign changes are those of $\Phi_\mu'(\varrho(x))$. Near $r=0$ one has $\Phi_\mu'(r)=-\mu r/2+O(r^3)<0$, so $\Phi_\mu'$ must vanish somewhere in $(0,D]$, and by the first part it has exactly one zero $r_*$ there. Then $\Phi_\mu'<0$ on $(0,r_*)$ and $\Phi_\mu'(r_*)=0$, so the conjugate $\sqrt{S_K}\,\Phi_\mu'$ is, up to sign, the Dirichlet ground state of \eqref{eq:radial-operator} on $(0,r_*)$, and $\mu=\nu_K(r_*)$. The zero of $\Phi_\mu'$ at $r_*$ is simple by uniqueness for the equation of its conjugate. Each sign change of the weight therefore forces $\varrho$ to cross $r_*$. In particular $r_*<D$. In arc length along the side, $\cos\varrho$ on the sphere is a nonconstant sinusoid on an interval of length less than $\pi$, so each level occurs at most twice. In the plane $\varrho^2$ has second derivative $2$, and in the hyperbolic plane $\cosh\varrho$ has second derivative $\cosh\varrho$ since a unit-speed hyperboloid geodesic satisfies $x''=x$. Strict convexity gives the same bound on the number of crossings. Thus there are exactly two, and uniqueness of the radial zero makes $r_*$ the same for every tested side of nonconstant distance.

\emph{The altitude inequalities.}
In an acute spherical triangle all sides are shorter than $\pi/2$ by the cosine law for angles. Thus $\diam T<\pi/2$ by the observation preceding the lemma. Here and for all $K\le0$, Lemma~\ref{lem:trace} applies to every side. Consider the following strictly increasing function of the distance on each relevant range,
\[
 f_K(\varrho)=
 \begin{cases}
  -\cos\varrho & K=1,\\
  \varrho^2 & K=0,\\
  \cosh\varrho & K=-1 .
 \end{cases}
\]
Its second derivative in arc length is strictly positive, equal to $\cos\varrho$ in the spherical case. Hence no distance is constant. The two crossings of $f_K(r_*)$ imply that the minimum is attained strictly between them, below $f_K(r_*)$, and that both endpoint values exceed $f_K(r_*)$. The minimizing point is the foot of the altitude by first variation, and the endpoint distances are the other two side lengths. Applying this to all sides proves the strict inequalities for every altitude and side. Finally $\mu=\nu_K(r_*)>\nu_K(a)$ by strict decrease.
\end{proof}

For an equilateral triangle in any of the three geometries the first positive eigenspace is exactly two-dimensional. The rotation through $2\pi/3$ about the center maps the eigenspace to itself. The rotation fixes no nonzero eigenfunction. Otherwise it would preserve the unordered pair of endpoints of its nodal arc and, having odd order, fix both endpoints. It has no fixed point on $\partial T$. A real representation of a rotation of order three without fixed vectors has even dimension, and by Lemma~\ref{lem:trace} the dimension is at most two, so it equals two and the rotation acts irreducibly on it.

\subsection{Spherical angle classes}\label{sec:angle-classes}

The value $6$ separates the acute and obtuse cases. The regular octant realizes the transition.

\begin{proposition}\label{prop:angle-classes}
If the first positive eigenvalue of a unit-sphere triangle is double, then the triangle is acute with $\mu_1>6$, or it has three obtuse angles with $2<\mu_1<6$, or it is the regular octant with $\mu_1=6$.
\end{proposition}

\begin{proof}
Suppose first that the distance from a vertex $V$ to its opposite side is constant. A great-circle arc at constant distance from $V$ lies on its equator. Thus polar coordinates about $V$ give $0<r<\pi/2$ and $0<\theta<\beta$ for some $0<\beta<\pi$.

Use the orthonormal Neumann cosine basis of the angular interval, of frequencies $m_\ell=\ell\pi/\beta$ for $\ell\ge0$. Parseval in $\theta$, first away from $r=0$ and then by monotone convergence, writes mass and energy as sums over radial coefficients $f_\ell$ of the terms
\[
 \int_0^{\pi/2}|f_\ell|^2\sin r\dd r,\qquad
 \int_0^{\pi/2}\left(|f_\ell'|^2\sin r+
      \frac{m_\ell^2|f_\ell|^2}{\sin r}\right)\dd r .
\]
Here the angular derivative uses the corresponding sine basis, by integration by parts. Only $f_0$ is subject to a mean-zero constraint. The minimum of the radial quotient over mean-zero $f_0$ is $\nu_+(\pi/2)$, and $\nu_+(\pi/2)=6$. Indeed $P_2(\cos r)=(3\cos^2r-1)/2$ solves \eqref{eq:zero-angular} at $\lambda=6$, and its derivative $-3\cos r\sin r$ has one sign in $(0,\pi/2)$ and vanishes at $\pi/2$; by the correspondence with \eqref{eq:radial-operator}, a radial Neumann eigenfunction whose derivative has one sign is the first positive one.

For $m=m_\ell>0$ the positive function $f(r)=\sin^m r$ solves
\[
 -(\sin r\,f')'+\frac{m^2}{\sin r}f=m(m+1)\sin r\,f,\qquad f'(\pi/2)=0.
\]
It is regular at zero and is the ground mode for this quotient. Indeed a minimizer exists by compactness on the closed single-mode subspace, can be taken nonnegative, and has positive inner product with $f$. Testing against each other gives equality of eigenvalues. In each sector the regular solutions with a fixed eigenvalue form a space of dimension at most one, since the second solution of the radial equation is singular at $r=0$. The numbers $m_\ell(m_\ell+1)$ increase strictly for $\ell\ge1$. Hence the global first positive value is $\min\{6,m_1(m_1+1)\}$ and equality of the two entries is necessary and sufficient for multiplicity two. No mixture of modes of larger quotient can attain this minimum. The tie occurs exactly at $\beta=\pi/2$, giving the regular octant.

Otherwise, by Lemma~\ref{lem:trace} there are two sides that satisfy the trace test, and by Lemma~\ref{lem:radial} the same radius $r_*$ is crossed twice in each of them. Let $x(\sigma)$ be the arc-length parametrization of one such side, of length less than $\pi$, and let $V$ be the opposite vertex. The function $\sigma\mapsto V\cdot x(\sigma)=\cos d(V,x(\sigma))$ is a nonconstant sinusoid $M\cos(\sigma-\sigma_0)$ with $M>0$. Put $c=\cos r_*$. Two crossings of a positive level $c$ within an interval of length less than $\pi$ are $\sigma_0\pm\arccos(c/M)$ after a common shift of $\sigma_0$ by a multiple of $2\pi$, because the other consecutive pairs of solutions are farther than $\pi$ apart. Thus they bracket the maximum. Similarly two crossings of a negative level bracket the minimum, and a zero level is crossed at most once. Hence $r_*\ne\pi/2$. If $r_*<\pi/2$, the maximum of $\cos d(V,\cdot)$ lies strictly inside the side and the inward distance derivative at each endpoint is strictly negative, since the neighboring minima of the sinusoid are $\pi$ away from the maximum. By the first variation formula, the derivative of $d(V,\cdot)$ at an endpoint, in the direction of the side, equals minus the cosine of the angle of the triangle at that endpoint, so both angles at the endpoints of the side are acute. If $r_*>\pi/2$, the same rule shows that both are obtuse. The two tested sides contain all three vertices as endpoints, so all three angles are acute or all three are obtuse, according to the position of $r_*$.

Finally $\nu_+(\pi/2)=6$ by the radial polynomial above, and $\nu_+(\pi)=2$, by $\Phi(r)=\cos r$ in \eqref{eq:zero-angular}, whose conjugate $y=-\sqrt{\sin r}\sin r$ has the regular Dirichlet behavior at both ends of $(0,\pi)$. Since $\mu_1=\nu_+(r_*)$ by Lemma~\ref{lem:radial} and $r_*\le D<\pi$, strict monotonicity of $\nu_+$ gives $\mu_1>2$, and $\mu_1>6$ exactly when $r_*<\pi/2$.
\end{proof}

\section{Conformal reflection and the order of mixed eigenvalues}\label{sec:order}

Let $T$ be a nondegenerate geodesic triangle in the simply connected complete surface of constant curvature $K$. For $K>0$ take the shorter geodesic arcs and assume the closed triangle lies in an open hemisphere. Denote its vertices by $P,Q,R$, their angles by $\alpha_P,\alpha_Q,\alpha_R\in(0,\pi)$ and the opposite sides by $e_P,e_Q,e_R$. Write $\ell_i$ for the length of $e_i$. For a nonempty union $E$ of sides set
\[
 \lambda(T;E)=\min_{\substack{0\ne f\in H^1(T)\\ f|_E=0}}
 \frac{\int_T |\nabla f|^2\dd A}{\int_T f^2\dd A}.
\]
Functions are real. The boundary constraint is a trace condition and the other sides have natural Neumann data.

\begin{theorem}\label{thm:order}
If $\ell_Q<\ell_R$, then for each $E_0\in\{\varnothing,e_P\}$,
\[
 \lambda(T;E_0\cup e_Q)<\lambda(T;E_0\cup e_R).
\]
Equal lengths give equality.
\end{theorem}

For a scalene triangle with sides $S,M,L$ in order of increasing length this gives
\[
 \lambda(T;S)<\lambda(T;M)<\lambda(T;L),\qquad
 \lambda(T;S\cup M)<\lambda(T;S\cup L)<\lambda(T;M\cup L).
\]
In the plane, the ordering with two Dirichlet sides is due to Siudeja \cite[Theorem~1.1]{S}, who also conjectured the ordering with one Dirichlet side \cite[Conjecture~1.2]{S}; Chen, Gui and Yao proved this conjecture together with the complete planar ordering \cite[Theorem~1.3]{CGY}, which also compares one Dirichlet side with two, as in $\lambda(T;L)<\lambda(T;S\cup M)$. Theorem~\ref{thm:order} extends to every curvature the comparisons between problems with the same number of Dirichlet sides; the comparison between one and two Dirichlet sides is not needed here. The proof below uses no spectral assertion about the pure Neumann problem.

\paragraph{Lengths and angles.}
The proof uses the equivalence $\ell_Q<\ell_R\iff\alpha_Q<\alpha_R$. To check the spherical case, rescale to curvature one and write $a=\ell_P$, $b=\ell_Q$, $c=\ell_R$ in the rescaled metric. Besides the strict triangle inequalities, $a+b+c<2\pi$ holds. Indeed, applying the strict triangle inequality to the path from $Q$ to $R$ through the antipode of $P$ gives $a<(\pi-c)+(\pi-b)$. Subtracting the two cosine laws gives
\[
 \cos\alpha_Q-\cos\alpha_R=
 \frac{\sin(b-c)\,[\cos(b+c)-\cos a]}{\sin a\sin b\sin c}.
\]
The bracket is negative since $a<b+c<2\pi-a$, and $|b-c|<\pi$. In curvature $-1$ the corresponding numerator is $\sinh(b-c)[\cosh a-\cosh(b+c)]$ and all denominator factors are hyperbolic sines. In the flat case the same difference is $(c-b)((b+c)^2-a^2)/(2abc)$. This proves the equivalence in every curvature by constant rescaling.

\subsection{A disk with three fixed marks}

Write $z_P=1$, $z_Q=\exp(2\pi i/3)$ and $z_R=\bar z_Q$ on the boundary of the unit disk $\D$. Orient the surface so that $P,Q,R$ are in positive boundary order. There is a unique orientation-preserving conformal map $F:\D\to T^\circ$ extending to a homeomorphism of the closures and taking $z_P,z_Q,z_R$ to $P,Q,R$, respectively. Indeed, a conformal chart covers the closed triangle, using stereographic projection from an omitted point in the spherical case. Apply the Riemann mapping theorem, Carath\'eodory's boundary correspondence for Jordan domains and the unique disk automorphism matching two positive triples of boundary points. Set
\[
 F^*g=e^{2U}|\dd z|^2,\qquad V=e^{2U},\qquad
 \sigma z=\bar z,\qquad H=\{z\in\D:\operatorname{Im}z>0\}.
\]
Integrals on the disk and its subsets use Euclidean area unless otherwise indicated. The reflection $\sigma$ exchanges the two arcs at $z_P$. The arc on the upper semicircle runs from $z_P$ to $z_Q$ and represents $e_R$.

\begin{lemma}[Corner control and variation]\label{lem:corners}
For a mark $z_i$ corresponding to an angle $\alpha_i$, put $\varkappa_i=\alpha_i/\pi$. Near that mark,
\begin{equation}\label{eq:corner}
 U(z)=(\varkappa_i-1)\log|z-z_i|+u_i(z),\qquad
 u_i\in H^1\cap C^0
\end{equation}
locally up to the boundary. The density $V$ is bounded below by a positive constant and belongs to $L^{\beta_0}(\D)$ for some $\beta_0>1$.

For a spherical triangle of curvature one and side lengths $a,b,c$, let $T_k$ have these same lengths in curvature $k\in[0,1]$, with $T_0$ Euclidean. The triangles exist throughout this interval. With the same three marks the corresponding $U_k$ vary continuously in the topology of locally uniform convergence in $\D$, and
\[
 \sup_{0\le k\le1}\|V_k\|_{L^{\beta_0}(\D)}<\infty
\]
for a common $\beta_0>1$.
\end{lemma}

\begin{proof}
\emph{The local coordinate at a corner.}
In geodesic polar coordinates centered at a vertex the metric is $\dd s^2+S_K(s)^2\dd\theta^2$, where $S_K(s)$ equals $\sin(\sqrt K s)/\sqrt K$, $s$ or $\sinh(\sqrt{-K}s)/\sqrt{-K}$ according as $K>0$, $K=0$ or $K<0$. Put $C_K=S_K'$ and write
\[
 \rho_K(s)=\frac{S_K(s)}{1+C_K(s)},\qquad
 \zeta=\rho_K(s)e^{i\theta}.
\]
Since $C_K^2+K S_K^2=1$, one has $\rho_K'=1/(1+C_K)$ and $1+K\rho_K^2=2/(1+C_K)$. Thus the metric in this coordinate is $4|\dd\zeta|^2/(1+K|\zeta|^2)^2$. After rotation the incident edges bound the sector $0<\arg\zeta<\alpha_i$ locally.

Choose a holomorphic coordinate $z=z(w)$ with $z(0)=z_i$, $z'(0)\ne0$, taking a real interval into the unit circle and the upper half of a small disk into $\D$. Consider
\[
 h(w)=(\zeta\circ F\circ z(w))^{1/\varkappa_i},
\]
using the branch sending the sector into the upper half-plane. This map is continuous up to the real interval, with $h(0)=0$ and real boundary values. It extends by Schwarz reflection to an injective holomorphic map near zero. Indeed the two open half-disks have disjoint images in opposite half-planes, the original map is injective there on the upper side, and its boundary trace is injective by boundary correspondence and the fact that the two rays go to opposite real half-lines. In particular $h'(0)\ne0$. The conformal factor satisfies
\begin{align*}
 U(z(w))={}&\log(2\varkappa_i)+(\varkappa_i-1)\log|h(w)|+\log |h'(w)|\\
           &-\log(1+K|h(w)|^{2\varkappa_i})-\log|z'(w)|.
\end{align*}
The ratio $h(w)/(z(w)-z_i)$ is holomorphic and nonzero across zero. After subtracting the singular term in \eqref{eq:corner}, the only possibly nonsmooth term is $-\log(1+K|h|^{2\varkappa_i})$. This is continuous with gradient bounded by $C|w|^{2\varkappa_i-1}$ near zero. The squared bound is integrable since $\int_0^\delta t^{4\varkappa_i-1}\dd t<\infty$. This proves \eqref{eq:corner}.

At an open edge point the same argument, with a straight boundary line in the target and exponent one, gives a smooth conformal extension with nonzero derivative. Thus $V$ is positive and smooth off the marks up to the boundary. At a mark it is bounded above and below by positive multiples of $|z-z_i|^{2\varkappa_i-2}$. The lower bound on $V$ follows from $\varkappa_i<1$ and compactness off the corners. Local integrability of $V^{\beta_0}$ requires $\beta_0(1-\varkappa_i)<1$, which holds simultaneously at all three marks for some $\beta_0>1$.

\emph{A continuous family of Jordan curves.}
For $k>0$ construct a unit-sphere triangle with lengths $(a',b',c')=\sqrt k(a,b,c)$, then rescale. The lengths are in $(0,\pi)$ and satisfy the strict triangle and perimeter inequalities established above. In particular
\[
 |b'-c'|<a'<\min\{b'+c',2\pi-b'-c'\}.
\]
It follows that $\cos(b'+c')<\cos a'<\cos(b'-c')$. Thus
\[
 \cos\alpha_P(k)=
 \frac{\cos a'-\cos b'\cos c'}{\sin b'\sin c'}
\]
determines an angle strictly between zero and $\pi$. Drawing the two sides of lengths $c'$ and $b'$ at that angle gives the desired third length by the cosine law. The three unit vertex vectors are independent. A vector with dot product one against each of them defines an open hemisphere containing their nonzero nonnegative linear combinations after normalization, hence containing the closed convex triangle. The same formula and its cyclic versions show continuity of the angles for $k>0$. Taylor expansion gives the Euclidean values at zero.

Use the coordinate above centered at $P$, with $Q$ on the positive real ray. The vertex coordinates are $0$, $\rho_k(c)$ and $\rho_k(b)e^{i\alpha_P(k)}$. The chart omits only the antipode of $P$ when $k>0$. For clarity, the recentering map
\[
 M_{\xi,k}(\zeta)=\frac{\zeta-\xi}{1+k\bar\xi\zeta}
\]
is an orientation-preserving isometry in these coordinates wherever finite, by direct substitution in the metric. At $k=0$ it is a translation. For an edge of length $\ell$ from $\xi$ to $\eta$ a parametrization by the fraction $t$ of arclength is therefore
\[
 M_{\xi,k}^{-1}\left(\rho_k(t\ell)\,
       \frac{M_{\xi,k}(\eta)}{|M_{\xi,k}(\eta)|}\right),\qquad 0\le t\le1.
\]
The endpoints are distinct and are never antipodal. The inverse has no pole on this segment since the edge avoids the antipode of $P$. This proves joint continuity in $k,t$ even at zero. Joining the three parametrizations gives Jordan curves $J_k$ on a common parameter circle, jointly continuous with the parameter $k$. Their bounded interiors $\Omega_k$ are the coordinate images of the triangles. All lie in a fixed planar ball.

\emph{Continuity up to the circle with the three marks fixed.}
Let $f_k$ denote the planar coordinate of $F_k$. The Dirichlet integrals $\int_{\D}|Df_k|^2$ in the Hilbert--Schmidt norm equal $2|\Omega_k|$ and have a common bound $C$. For $z_0\in\partial\D$ and $0<\varepsilon<1$, write $L_k(s)$ for the length of the image of $\D\cap\partial B(z_0,s)$. The length of the source arc is at most $2\pi s$, so Cauchy--Schwarz and polar integration give
\[
 \int_{\varepsilon}^{\sqrt\varepsilon} L_k(s)^2\frac{\dd s}{s}
 \le 2\pi\int_{\D}|Df_k|^2\le 2\pi C.
\]
Consequently some $s\in(\varepsilon,\sqrt\varepsilon)$ has $L_k(s)\le(4\pi C/|\log\varepsilon|)^{1/2}$. The distance between the endpoint images is at most this number by continuity of each $f_k$ up to the boundary.

Two points approaching one another on the same $J_k$ bound an arc of diameter tending to zero uniformly in $k$. Indeed, if this failed, take a sequence of parameters tending to $k_0$ and pass to limits of the two endpoint parameters on the common circle. Injectivity of $J_{k_0}$ forces the limits to agree. Joint uniform continuity then makes the image of the short parameter arc shrink to a point. Apply this fact to the endpoint images just obtained. For small $\varepsilon$, at least two of the three marks lie on the part of the circle outside $B(z_0,s)$. Their images stay a positive distance apart by compactness and distinctness of the vertices. Hence the image arc of small diameter is the one belonging to the cap $\D\cap B(z_0,s)$. Its union with the image of the interior circular arc has uniformly small diameter since they share endpoints. The full cap image lies in the convex hull of this boundary, by the maximum principle for real linear functions composed with $f_k$. This proves uniform equicontinuity at the boundary, since the cap contains $\D\cap B(z_0,\varepsilon)$. On compact subsets of $\D$ use the Cauchy estimates and the common planar bound.

Given any sequence $k\to k_0$, a subsequence now converges uniformly on $\overline\D$ to a map $f$ holomorphic in $\D$. Its three prescribed boundary values exclude a constant limit. By Hurwitz's theorem the limit is injective in $\D$. Its boundary values lie on $J_{k_0}$. Every compact subset of $\Omega_{k_0}$ belongs to all sufficiently close domains, and every compact subset of the exterior stays outside. Both facts follow by invariance of winding number under the straight homotopy between sufficiently close parametrizations, which avoids the given compact set. Thus $f(\D)\subset\overline{\Omega}_{k_0}$, and openness gives $f(\D)\subset\Omega_{k_0}$. For any $y\in\Omega_{k_0}$ take a subsequential limit of the preimages $f_k^{-1}(y)$ in $\overline\D$. Uniform convergence implies that this limit maps to $y$, so it cannot be on the circle. This proves surjectivity. Uniqueness of the normalized map yields $f=f_{k_0}$, hence convergence for the full sequence. Derivatives converge on compact subsets of $\D$. In particular,
\[
 U_k=\log(2|f_k'|)-\log(1+k|f_k|^2)
\]
converges there locally uniformly to $U_{k_0}$, since $f_{k_0}'$ has no interior zero.

\emph{Uniform bounds at the marks.}
Fix $k_0$ and a mark $z_i$. Recenter at $\xi=f_k(z_i)$ with $M_{\xi,k}$, then rotate so that the first bounding ray has argument zero. These changes of coordinate are smooth near the vertex and vary continuously in $k$ since the rays are determined by distinct nonantipodal endpoints. A common small ball about the recentered origin works for the sector description when $k$ is near $k_0$. Indeed the two incident edges have fixed positive lengths and the opposite edge stays away from the vertex by joint continuity and compactness. Uniform convergence on $\overline\D$ now gives a common half-disk for the construction of $h_k$ at $z_i$.

The exponents $\varkappa_i(k)$ lie in a compact subinterval of $(0,1)$. The sector powers used for $h_k$ depend continuously on the parameter, including on the two rays and at zero. For instance, use the argument in $[0,\pi]$ away from zero and the bound $|\zeta|^{1/\varkappa_i(k)}\le|\zeta|$ for $|\zeta|\le1$ at zero. Hence the $h_k$ and their Schwarz reflections converge uniformly on a smaller disk. Their derivatives converge there on compact subsets. Since $h_{k_0}'(0)\ne0$ and $h_k(0)=0$, a further shrinking gives uniform positive lower and finite upper bounds on $|h_k'|$ and $|h_k(w)/w|$ with the removable value at zero. For the latter use $h_k(w)/w=\int_0^1 h_k'(tw)\dd t$ and keep the derivatives close to the same nonzero number $h_{k_0}'(0)$.

On the remaining circle arcs, recentering at an interior point of the corresponding side gives the same argument with exponent one. A finite cover of the arcs suffices, together with the interior bounds. With $\varkappa_*=\min_{k,i}\varkappa_i(k)>0$, compactness of the parameter interval thus gives a common bound
\[
 V_k(z)\le C\biggl(1+\sum_{i=P,Q,R}|z-z_i|^{2\varkappa_*-2}\biggr).
\]
Any $1<\beta_0<1/(1-\varkappa_*)$ gives the asserted uniform integrability.
\end{proof}

\subsection{Reflection of the conformal factor}

This subsection proves the key pointwise inequality: when $\ell_Q<\ell_R$, the conformal factor is larger at each point of the upper half-disk than at its reflection. In positive curvature the inequality is propagated from the flat case along the family of Lemma~\ref{lem:corners}.

\begin{lemma}[Strict reflection inequality]\label{lem:sign}
If $\ell_Q<\ell_R$, then
\[
                   U(z)>U(\sigma z)\qquad (z\in H).
\]
If $\ell_Q=\ell_R$, then $U=U\circ\sigma$ on $\D$.
\end{lemma}

\begin{proof}
For equal lengths the reflection $\iota$ in the angle bisector at $P$ is an isometry interchanging $Q$ and $R$. The map $\iota\circ F\circ\sigma$ is orientation preserving, conformal, and sends $z_P,z_Q,z_R$ to $P,Q,R$, so it equals $F$ by uniqueness. Since $\iota$ is an isometry, $(\iota\circ F\circ\sigma)^*g=\sigma^*F^*g=e^{2U\circ\sigma}|\dd z|^2$, and therefore $U\circ\sigma=U$.

Suppose $\ell_Q<\ell_R$. Write $\widetilde U=U\circ\sigma$, $\widetilde V=V\circ\sigma$ and $w=U-\widetilde U$. The curvature formula for a conformal metric and the geodesic condition on the open sides give
\[
 -\Delta U=K e^{2U}\quad\text{in }\D,\qquad
 \partial_\nu U=-1\quad\text{on }\partial\D\setminus\{z_P,z_Q,z_R\},
\]
where $\nu$ is the exterior Euclidean normal. In fact, for a Euclidean unit tangent $\tau$ to the circle the conformal connection adds $2(\partial_\tau U)\tau-\nabla U$ to its Euclidean acceleration $-\nu$. The resulting acceleration is tangential because the image curve is an unparametrized geodesic. Its Euclidean normal component is $-1-\partial_\nu U$, giving the asserted sign. Reflection preserves the exterior normal in the sense $D\sigma\,\nu(z)=\nu(\sigma z)$. Thus
\begin{equation}\label{eq:w}
 \begin{aligned}
 -\Delta w&=K(V-\widetilde V)&&\text{in }H,\\
 w&=0&&\text{on }(-1,1),\\
 \partial_\nu w&=0&&\text{on the open semicircle away from }z_Q.
 \end{aligned}
\end{equation}

\emph{Testing at the two exceptional points.}
At $z_Q$, since $\sigma z_Q=z_R$ and $\varkappa_Q<\varkappa_R$, \eqref{eq:corner} gives
\[
 w(z)=(\varkappa_Q-\varkappa_R)\log|z-z_Q|+O(1)\longrightarrow+\infty .
\]
At $z_P$ the two logarithms cancel identically since $|\sigma z-z_P|=|z-z_P|$. There $w=u_P-u_P\circ\sigma$ is continuous, has value zero at $z_P$ and belongs locally to $H^1$. At $-1$ both terms are smooth up to the boundary. Consequently $w^-=\max\{-w,0\}$ is bounded, belongs to $H^1(H)$, vanishes near $z_Q$ and has zero trace on the diameter. No finite-energy assumption on $w$ at $z_Q$ is needed.

Put $\mathcal Z=\{z\in H:w(z)<0\}$. The next claim is the energy identity
\begin{equation}\label{eq:energy}
 \int_H|\nabla w^-|^2=K\int_{\mathcal Z}(\widetilde V-V)w^- .
\end{equation}
Let $\chi_\varepsilon$ be zero for $|z-z_P|\le\varepsilon^2$, one for $|z-z_P|\ge\varepsilon$ and linear in $\log|z-z_P|$ between these radii. Then $\int_H|\nabla\chi_\varepsilon|^2\le2\pi/|\log\varepsilon|$. Use $-\chi_\varepsilon w^-$ as test function in \eqref{eq:w}. Green's formula applies on the half-disk with small neighborhoods of $z_P,z_Q$ removed since the test vanishes there, the diameter trace is zero and the circular boundary term vanishes. Using $\nabla w^-=-\mathbf 1_{\mathcal Z}\nabla w$ almost everywhere gives
\[
 \int_H\chi_\varepsilon|\nabla w^-|^2
 -\int_H w^-\nabla w\cdot\nabla\chi_\varepsilon
 =K\int_{\mathcal Z}\chi_\varepsilon(\widetilde V-V)w^- .
\]
The second integral tends to zero by Cauchy--Schwarz, boundedness of $w^-$ and local square integrability of $\nabla w$ at $z_P$. The other two terms converge by dominated convergence and Lemma~\ref{lem:corners}. This proves \eqref{eq:energy}.

\emph{Nonpositive curvature.}
On $\mathcal Z$ one has $\widetilde V>V$. For $K\le0$ the right side of \eqref{eq:energy} is nonpositive. Thus $w^-$ is constant and its diameter trace forces this constant to vanish. By interior continuity $w\ge0$ throughout $H$. The equation has the form $-\Delta w+c(z)w=0$, with
\[
 c(z)=-2K\int_0^1\exp\bigl(2[(1-t)\widetilde U(z)+tU(z)]\bigr)\dd t\ge0.
\]
This coefficient is locally bounded in $H$. The strong minimum principle and divergence at $z_Q$ give $w>0$ throughout $H$.

\emph{Positive curvature.}
A constant metric rescaling adds a constant to $U$ and leaves $w$ unchanged. Rescale to curvature one and use the family $T_k$ of Lemma~\ref{lem:corners}, adding subscripts $k$ to the quantities in \eqref{eq:w} and \eqref{eq:energy}. The strict side ordering is fixed, so the divergence at $z_Q$ and the energy identity hold at every parameter, independently of the interior sign. Consider
\[
 \mathcal I=\{k\in[0,1]: w_k\ge0\ \text{in }H\}.
\]
It contains zero by the flat case and is relatively closed by interior continuity. Fix $k_0\in\mathcal I$. Then $V_{k_0}\ge\widetilde V_{k_0}$, so $w_{k_0}$ is superharmonic. The strong minimum principle and the behavior at $z_Q$ give $w_{k_0}>0$ in $H$. For each $z\in H$, continuity in $k$ now gives $\mathbf 1_{\mathcal Z_k}(z)\to0$ as $k\to k_0$. Thus $|\mathcal Z_k|\to0$ by dominated convergence, without any uniform sign assumption at the circle.

For $z\in \mathcal Z_k$ one has
\[
 0<\widetilde V_k-V_k=\widetilde V_k(1-e^{-2w_k^-})
 \le 2\widetilde V_k w_k^- .
\]
Choose $1<\varsigma<\beta_0$ as allowed by Lemma~\ref{lem:corners}. Every $v\in H^1(H)$ with zero trace on the diameter satisfies
\[
 \|v\|_{L^{2\varsigma/(\varsigma-1)}(H)}^2\le C_\varsigma\int_H|\nabla v|^2 .
\]
Indeed the diameter has positive length, so the Poincar\'e inequality on this trace subspace controls the full $H^1$ norm by the gradient norm. The two-dimensional Sobolev embedding then applies with any finite exponent. Hence \eqref{eq:energy} and two applications of H\"older's inequality give
\begin{align*}
 \int_H|\nabla w_k^-|^2
 &\le 2k\int_{\mathcal Z_k}\widetilde V_k(w_k^-)^2\\
 &\le 2k\|\widetilde V_k\|_{L^\varsigma(\mathcal Z_k)}
           \|w_k^-\|_{L^{2\varsigma/(\varsigma-1)}(H)}^2\\
 &\le 2k C_\varsigma |\mathcal Z_k|^{1/\varsigma-1/\beta_0}\|V_k\|_{L^{\beta_0}(\D)}
                         \int_H|\nabla w_k^-|^2.
\end{align*}
The last multiplier tends to zero by the uniform bound of Lemma~\ref{lem:corners} and $1/\varsigma-1/\beta_0>0$. Thus near $k_0$ the gradient of the negative part vanishes, and the diameter trace gives $w_k^-=0$. This proves relative openness. Connectedness yields $\mathcal I=[0,1]$. Applying the same strict minimum principle at $k_0=1$ completes the proof.
\end{proof}

\subsection{Polarization and the mixed Rayleigh quotient}

The proof of Theorem~\ref{thm:order} polarizes a mixed ground state across the diameter. Polarization preserves the energy, moves the Dirichlet condition from $e_R$ to $e_Q$, and strictly increases the weighted mass by Lemma~\ref{lem:sign}.

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Equal lengths give equality by the isometry interchanging $Q$ and $R$. Assume $\ell_Q<\ell_R$.

\emph{Form domains.}
For $u=f\circ F$ the two-dimensional conformal change of variables gives
\[
 \int_T|\nabla f|^2\dd A=\int_\D|\nabla u|^2,\qquad
 \int_T f^2\dd A=\int_\D V u^2 .
\]
These identities hold first locally on interior subdomains by the Sobolev chain rule for smooth coordinate changes. Exhaustion gives the global identities, allowing infinite integrals initially. If $f\in H^1(T)$, the positive lower bound on $V$ in Lemma~\ref{lem:corners} gives $u\in L^2(\D)$ and the energy identity gives $u\in H^1(\D)$. Conversely, for $u\in H^1(\D)$,
\[
 \int_\D Vu^2\le \|V\|_{L^{\beta_0}(\D)}
       \|u\|_{L^{2\beta_0/(\beta_0-1)}(\D)}^2<\infty
\]
by the same lemma and Sobolev embedding. Thus $u\circ F^{-1}\in H^1(T)$. On compact subarcs of an open side the map extends as a smooth local diffeomorphism, so vanishing traces correspond there by the trace theorem and smooth approximation. Exhausting the open sides suffices since the endpoints have zero arclength measure.

\emph{Choice of ground state.}
Minimize with Dirichlet data on $E_0\cup e_R$. The triangle is a bounded Lipschitz domain in a smooth chart. Compactness in $L^2$ and weak closedness of the trace constraint give a minimizer $f$ of unit mass. Its energy is positive, since a constant with the prescribed zero trace must vanish. Replacing $f$ by $|f|$ preserves the quotient. The resulting nonnegative minimizer satisfies the weak mixed equation with eigenvalue $\lambda=\lambda(T;E_0\cup e_R)>0$. It is smooth and strictly positive in the interior by elliptic regularity and the strong minimum principle applied to $-\Delta_g f=\lambda f\ge0$.

At an open Neumann side, even reflection across the geodesic extends $f$ as a weak solution. Indeed reflection is an isometry, the two traces match, and a test across the side restricts after folding to the sum of the test and its reflection. This is an admissible local test on $T$. The extension is nonnegative, so interior regularity and the same principle give strict positivity on that open side. At an open Dirichlet side use odd reflection. The zero trace ensures gluing, and the difference of the two tests vanishes on the side. The extension is again a weak solution and gives continuity with value zero. Only neighborhoods disjoint from all vertices are used.

\emph{The exchanged traces.}
Put $u=f\circ F$, $\widetilde u=u\circ\sigma$ and define
\[
 u^*(z)=
 \begin{cases}
  \max\{u(z),\widetilde u(z)\},&z\in H,\\
  \min\{u(z),\widetilde u(z)\},&z\in \sigma H .
 \end{cases}
\]
The functions $u$ and $\widetilde u$ have the same trace on the diameter, so the two pieces agree there in trace. The Sobolev maximum and minimum glue into a function in $H^1(\D)$. On the open upper arc from $z_P$ to $z_Q$ the function $u$ vanishes because this arc represents $e_R$. At every point of the reflected open lower arc representing $e_Q$, the minimum is now zero since $u\ge0$ and $\widetilde u=0$. The arc for $e_P$ is invariant as a set under $\sigma$, so a zero condition there is preserved if imposed. On the other arcs no trace constraint is needed in the variational principle. Consequently $u^*\circ F^{-1}$ is admissible for $\lambda(T;E_0\cup e_Q)$.

\emph{The strict gain.}
On $H$ the functions $u^*$ and $u^*\circ\sigma$ are the maximum and the minimum of $u,\widetilde u$. Their two gradients agree with the original pair up to permutation almost everywhere, since $\nabla(u-\widetilde u)=0$ almost everywhere on the equality set. Changing variables by the Euclidean isometry $\sigma$ on the lower half gives
\[
 \int_\D|\nabla u^*|^2
 =\int_H\bigl(|\nabla u|^2+|\nabla\widetilde u|^2\bigr)
 =\int_\D|\nabla u|^2.
\]
Write $H_+=\{z\in H:\widetilde u(z)>u(z)\}$ and $\widetilde V=V\circ\sigma$. The same change of variables gives
\[
 \int_\D V(u^*)^2=\int_H\bigl(V\max\{u,\widetilde u\}^2+\widetilde V\min\{u,\widetilde u\}^2\bigr),\qquad
 \int_\D Vu^2=\int_H\bigl(Vu^2+\widetilde V\widetilde u^2\bigr).
\]
The two integrands agree off $H_+$, and on $H_+$ their difference is $(V-\widetilde V)(\widetilde u^2-u^2)$. Hence
\[
 \int_\D V\bigl((u^*)^2-u^2\bigr)
 =\int_{H_+} (V-\widetilde V)\bigl(\widetilde u^2-u^2\bigr)>0 .
\]
To see that $H_+$ has positive area, note that $u$ vanishes on the open upper arc from $z_P$ to $z_Q$, which represents the Dirichlet side $e_R$, whereas $\widetilde u$ is positive there, because the reflected arc represents $e_Q$, an open Neumann side on which $f>0$. Both functions are continuous up to this arc, so $\widetilde u>u$ on a neighborhood of each of its interior points in $H$. On $H_+$ the difference of squares is positive by nonnegativity, and the density difference is strictly positive by Lemma~\ref{lem:sign}. Since the common energy is positive, it follows that
\[
 \lambda(T;E_0\cup e_Q)
 \le\frac{\int_\D |\nabla u^*|^2}{\int_\D V(u^*)^2}
 <\frac{\int_\D |\nabla u|^2}{\int_\D V u^2}
 =\lambda(T;E_0\cup e_R).
 \qedhere
\]
\end{proof}

\section{Acute triangles in nonzero curvature}\label{sec:acute}

Take $K=1$ or $-1$ and let $T=ABC$ be a nondegenerate acute geodesic triangle. Spherical triangles use shorter arcs and lie in an open hemisphere. Let $A,B,C$ also denote the angles. Throughout the proof orient and label the triangle so that
\begin{equation}\label{order}
 a=|BC|>c=|AB|>b=|AC|,\qquad A>C>B.
\end{equation}
The orientation of the surface is chosen so that the positively oriented boundary follows $A,B,C$ in this order. Write $\mu=\mu_1(T)$ for the first positive Neumann eigenvalue, and $\la(G;D)$ for the first mixed eigenvalue on $G$ with Dirichlet condition on $D$ and Neumann condition elsewhere, defined by minimizing the Rayleigh quotient over $H^1(G)$ functions of zero trace on $D$. Write $\sg(r)=\sin r$ for $K=1$ and $\sg(r)=\sinh r$ for $K=-1$, and set $\co=\sg'$. Their usual rescalings are used at other curvatures, including $S_0(r)=r$.

\begin{theorem}\label{main}
Under \eqref{order}, the first positive Neumann eigenvalue of $T$ is simple.
\end{theorem}

In the plane, simplicity for nonequilateral triangles is due to Siudeja \cite[Theorem~1.2]{Siudeja}, and Chen, Gui and Yao described the first eigenfunction of an acute triangle \cite[Theorem~1.2]{CGY}. In nonzero curvature, Hatcher's Corollary~1.4 \cite{Hatcher} and the theorem of Seto, Wei and Xia \cite[Theorem~1.4]{SWX} concern nonacute triangles only, so Theorem~\ref{main} and Theorem~\ref{iso} below are the first simplicity statements for acute triangles of nonzero curvature.

The proof builds on the planar continuation and reflection arguments of Chen, Gui and Yao \cite[Theorems 1.2, 3.8, 5.1 and 6.1]{CGY}. The following inputs are needed.
\begin{enumerate}
\item For each edge $e$,
\begin{equation}\label{mixed}
 \mu\le\la(T;\partial T\setminus e)<\la(T;\partial T).
\end{equation}
The first inequality is Step~2 of Lemma~\ref{lem:trace}, following Hatcher \cite[Lemma~5.2]{Hatcher} in negative curvature and Seto, Wei and Xia \cite[Proposition~4.1]{SWX} on the sphere; on the sphere it applies because an acute triangle has diameter less than $\pi/2$, by the observation preceding Lemma~\ref{lem:radial}. Strictness in the second comparison follows since equality would make a full Dirichlet minimizer a mixed minimizer, whereas the positive mixed ground state is positive on the open Neumann edge by even reflection.

By Lemma~\ref{lem:trace} the first positive eigenspace has dimension at most two, and each nonzero real member has a single nodal arc with two distinct endpoints and no further boundary zeros. By Step~7 of that proof the two endpoints never lie on the same closed side, whether or not $\mu$ is simple. In particular a first eigenfunction cannot vanish at two vertices, since any two vertices lie on a common side.

\item On a triangle with one Dirichlet side whose opposite angle is at most $\pi/2$, the positive mixed ground state has strictly positive tangential derivatives on both open Neumann sides, directed from the Dirichlet endpoints toward the Neumann vertex. Indeed, by Hatcher \cite[Theorem 1.6]{Hatcher}, valid in every curvature, the ground state has no critical point other than the vertices, open sides included. On an open Neumann side the gradient equals the tangential derivative times the unit tangent, so the tangential derivative has no zero there and keeps one sign; since the ground state vanishes at the Dirichlet endpoint and is positive on the open side, the sign is positive. The hypothesis concerns only the angle at the Neumann vertex, and the angles at the Dirichlet endpoints may be obtuse. The single-side mixed eigenvalues increase strictly with the length of the Dirichlet side on the same triangle by Theorem~\ref{thm:order}.
\item A multiple $\mu$ must have multiplicity two by the dimension bound above. In that event the altitude $h_B$ from $B$ to $AC$ is strictly shorter than $b$ by Lemma~\ref{lem:radial}, with $b$ the shortest side. On the sphere both lengths are then below $\pi/2$. By strict increase of $\sg$ in the relevant range, the right-triangle sine law and the sine law for $T$ give
\[
 \sg(h_B)=\sg(a)\sin C<\sg(b),\qquad \sin A\sin C<\sin B.
\]
Consequently
\begin{equation}\label{range}
 \cos B<\sqrt{2}\cos C .
\end{equation}
Indeed, squaring $\sin A\sin C<\sin B$ gives $1-\cos^2B>(1-\cos^2A)(1-\cos^2C)$, that is, $\cos^2 B<\cos^2 C+\cos^2 A(1-\cos^2 C)$, and $\cos^2A(1-\cos^2C)<\cos^2 A\le\cos^2C$ because $A>C$ are acute. It therefore suffices to prove simplicity throughout \eqref{range}.
\end{enumerate}

The following variational fact is used freely: cutting a triangle into two pieces along a segment $E$ gives
\begin{equation}\label{split}
 \mu\le\max\{\la(G_1;E),\la(G_2;E)\}.
\end{equation}
Indeed, the positive ground states $\varphi_1,\varphi_2$ of the two pieces vanish on $E$, so their extensions by zero belong to $H^1$ of the triangle and have disjoint supports. A nonzero combination $c_1\varphi_1+c_2\varphi_2$ of zero mean has quotient $(c_1^2\la(G_1;E)\cM(\varphi_1)+c_2^2\la(G_2;E)\cM(\varphi_2))/(c_1^2\cM(\varphi_1)+c_2^2\cM(\varphi_2))$, which is at most the larger of the two values.

\paragraph{Boundary signs and equality in the variational bound.}
Write $\nu$ for the outward unit normal. Suppose $-\Delta w=\eta w$ with $\eta>0$, $w\in H^1(G)$, $w\ge0$ on $D$ and $\dn w\ge0$ on $N=\partial G\setminus D$. In the applications $D$ is nonempty and Green's formula holds for tests of zero trace on $D$. For $w^-=\max(-w,0)$ this gives
\[
 \big(\la(G;D)-\eta\big)\int_G(w^-)^2
 \le\int_G\big(|\grad w^-|^2-\eta(w^-)^2\big)
 =-\int_N w^-\dn w\le0 .
\]
Hence $w\ge0$ if $\eta<\la(G;D)$. Suppose $\eta=\la(G;D)$ and $w^-\ne0$. Then the display forces $\int_G|\nabla w^-|^2=\la(G;D)\int_G(w^-)^2$ and $\int_Nw^-\dn w=0$, so $w^-$ is a mixed ground state, positive in $G$ and on every open Neumann side; hence $w=-w^-<0$ in $G$, and $\dn w=0$ almost everywhere on $N$. This is impossible if $\dn w>0$ on an open part of $N$, or if $w>0$ on an open part of $D$. Under either condition, therefore, $w\ge0$ also when $\eta=\la(G;D)$. Once $w\ge0$, it is superharmonic. A nonzero solution is positive in the interior and has negative outward derivative at each smooth boundary zero by the strong minimum principle and the Hopf lemma. These facts are referred to below as the boundary sign principle.

Tests supported on a single connected component $F$ of $\{w>0\}$ or $\{w<0\}$ in $G$, for $w$ continuous on $\overline G$, are also used. The restriction $w_F$ equal to $w$ on $F$ and zero elsewhere belongs to $H^1(G)$, with $\grad w_F=\mathbf1_F\grad w$. Indeed, in the positive case extend $(w-\varepsilon)^+$ from $F$ by zero. This operation is locally Sobolev across the relative boundary of $F$ since the truncation vanishes in a neighborhood of each such point. Its gradient is $\mathbf1_{F\cap\{w>\varepsilon\}}\grad w$ and convergence in $H^1$ follows by dominated convergence. Apply this to $-w$ in the other case. At a boundary point of nonzero trace a small connected inward neighborhood has constant sign, so the trace of $w_F$ there is $w$ if that neighborhood belongs to $F$, and zero otherwise. Thus the energy difference of $w_F$ is the boundary integral of $w_F\dn w$ on the original sides whenever Green's formula applies. No smoothness of the boundary of $F$ is required. Extension through a cut with zero trace preserves the Sobolev class.

\subsection{Killing derivatives and a closed sign condition}

For any point $O$ let $L_O$ be the rotational Killing field $\partial_\theta$ in oriented geodesic polar coordinates about $O$. Its length is $\sg(r)$ and it is normal to geodesics through $O$. On any oriented geodesic with unit tangent $\mathbf t$ the tangential coefficient of a Killing field $\Upsilon$ is constant, since $\langle\nabla_{\mathbf t} \Upsilon,\mathbf t\rangle=0$. The sign of $\langle L_O,\mathbf t\rangle$ is positive for $O$ to the left of the oriented line and negative for $O$ to the right. This follows by taking the scalar product of the positive quarter-turn of the outward radial vector with $\mathbf t$, or by the oriented determinant in the ambient model. All uses on the sphere involve points at distances below $\pi$. Write $Z_{UV}$ for the Killing field generating unit-speed translation along the geodesic directed from $U$ to $V$ (rotation in its great circle on the sphere). It agrees with the unit tangent there. On that line $Z_{UV}u$ has zero normal derivative if $u$ does, since the isometry flow preserves the line and the normal.

All these derivatives solve the equation $-\Delta (\Upsilon u)=\mu \Upsilon u$ for a Neumann eigenfunction $u$. They belong to $H^1(T)$ and vanish at the vertices for acute angles. The regularity details needed here and for the continuation are recalled next. At an acute vertex with angle $\beta$, the Neumann expansion has constant mode $u(V)(1-\mu r^2/4+O(r^4))$ and angular modes in $\cos(m\pi\theta/\beta)$ of orders $m\pi/\beta$ for $m\ge1$. To check the differentiated estimates, use $x=\sg(r)/(1+\co(r))$. The radial factor for order $\alpha_m=m\pi/\beta$ is $x^\alpha_m v_m(x)$, with $v_m(0)=1$ and
\[
 (x^{2\alpha_m+1}v_m')'=-4\mu x^{2\alpha_m+1}(1+Kx^2)^{-2} v_m.
\]
The other branch is excluded by finite energy. Integrating twice gives $|v_m-1|\le Cx^2\sup_{[0,x]}|v_m|/(\alpha_m+1)$, hence $1/2\le v_m\le2$ on a common short interval. The equation then gives $|v_m'|\le Cx/(\alpha_m+1)$ and $|v_m''|\le C$. At a fixed small radius $x_0$ the angular Fourier coefficients of the trace are bounded. For derivative order $j\le2$ the nonconstant modes at $x\le x_0/2$ are bounded termwise by $C(1+\alpha_m)^2 x^{-j}(x/x_0)^\alpha_m$. Their sum is $O(x^{\pi/\beta-j})$. The estimates are uniform for bounded parameters with angles in a compact subinterval of $(0,\pi/2)$ and uniformly bounded traces at $x_0$. In particular both $u$ and its first derivatives are continuous up to the vertices. The gradient is $O(r)$, and along either side directed from $V$,
\begin{equation}\label{expansion}
 u_r=-\tfrac12\mu u(V)r+O(r^3)+O(r^{\pi/\beta-1}).
\end{equation}
In geodesic normal coordinates the Hessian tends to $-(\mu/2)u(V)$ times the metric at $V$. The remainder after removing the constant mode has second derivatives $O(r^{\pi/\beta-2})$. These estimates justify Green identities for $\Upsilon u$ by deleting small vertex disks, since the first derivatives of $\Upsilon u$ are bounded. For a bounded test the new boundary integrals are $O(\varepsilon)$ at radius $\varepsilon$. Equivalently one may first test with smooth functions and then use continuity of the side fluxes in $L^2$ and the trace theorem. No open side can have constant trace. Otherwise \eqref{expansion} forces the constant to be zero and both Cauchy data vanish, contradicting unique continuation across the side.

Mixed ground states are also differentiated. At a corner of angle $\beta$ where Dirichlet and Neumann conditions meet, separation gives the same radial equation with the eigenvalue of that problem and powers $\varpi_m=(m+1/2)\pi/\beta$ for $m=0,1,\ldots$. The angular factors are cosines measured from the Neumann ray. With $\varpi=\varpi_0$, the same summation gives bounds $O(r^{\varpi-j})$ at orders $j=0,1,2$. A general Killing derivative thus belongs to $H^1$ there if $\varpi>1$, since $\int_0^\delta r^{2\varpi-4}r\dd r<\infty$. At a right mixed corner, odd reflection across the Dirichlet side and even reflection across the Neumann side give a smooth solution. At any mixed angle the rotation about the corner itself has order $O(r^{\varpi})$ and gradient $O(r^{\varpi-1})$, hence belongs to $H^1$ even when $\varpi<1$. In comparisons with the full Dirichlet energy it suffices that this derivative solve the equation weakly in the interior and belong to $H^1$. Density extends the test identity to $H^1_0$ without a boundary flux at a corner.

Use the following weak sign condition on a nonzero real first eigenfunction,
\begin{equation}\label{sign}
 \partial_{A\to B}u\ge0\quad\text{on }AB,\qquad
 \partial_{C\to B}u\ge0\quad\text{on }CB .
\end{equation}
By analyticity on open sides and nonconstancy, $u$ is then strictly increasing toward $B$ along both sides, though its derivative could a priori vanish at isolated points. By \eqref{expansion}, $u(A),u(C)\le0$ and $u(B)\ge0$. The rotational derivative at a vertex has zero trace on the two incident sides and is a positive multiple of the positively oriented tangential derivative on the opposite side. On $BC$ the orientation is opposite to that used in \eqref{sign}, whereas on $AB$ the two agree. Hence $-L_Au$ and $L_Cu$ have nonnegative boundary values, strictly positive somewhere. Applying the preceding principle with the full boundary as $D$ and using $\mu<\la(T;\partial T)$ from \eqref{mixed} gives
\begin{equation}\label{rots}
 L_Au<0,\qquad L_Cu>0\quad\text{in }T .
\end{equation}

\subsection{Excluding stationary points on the two increasing sides}

This subsection proves that the weak sign condition \eqref{sign} implies strict monotonicity on the two sides that end at $B$. A mixed comparison used twice is recorded first. Let $VH$ be the altitude of an acute triangle $VUW$ of the type considered here, with $H$ in the open side $UW$ and $|UH|<|WH|$. Reflection in $VH$ sends $U$ to a point $U'$ in the open segment $HW$ and places $VUH$ in $VWH$. Then
\begin{equation}\label{cut}
 \la(VUH;VH)>\la(VWH;VH),\qquad \la(VUH;VH)\ge\mu_1(VUW).
\end{equation}
Indeed, let $g$ be the positive ground state on $VWH$ with $D=VH$ and value $\ell$. In polar coordinates centered at $V$ take the angular variable increasing from $VH$ to $VW$. On $VH$ the angular field points inward, so $g_\theta>0$ there by the Hopf lemma. Moreover $g_\theta=0$ on $VW$. On $HW$ the angular field has tangential coefficient toward $W$ equal to $\sg(|VH|)>0$, as seen at $H$. Thus $g_\theta>0$ on the open side $HW$ by mixed monotonicity, since the Neumann angle at $W$ is acute. The triangle is right at $H$ and acute at the two other vertices. By the corner estimates $g_\theta\in H^1$. As $\ell$ lies strictly below the first full Dirichlet value on $VWH$, it follows that $g_\theta>0$ in the interior.

On the open segment $VU'$ the outward normal of $VU'H$ points toward increasing angle, so $\dn g=g_\theta/\sg(r)>0$. The normal derivative on $HU'$ vanishes. For the positive ground state $\varphi$ on $VU'H$ with $D=VH$ and value $\ell'$, test its weak equation with $g$ restricted to that triangle and integrate by parts for $g$. This yields
\[
  (\ell'-\ell)\int_{VU'H}g\varphi
   =\int_{VU'H}(\langle\grad g,\grad\varphi\rangle-\ell g\varphi)
   =\int_{VU'}\varphi\,\dn g>0 .
\]
Here $\varphi$ is positive along the open Neumann side by reflection, and $\int_{VU'H}g\varphi>0$. Since $\ell'=\la(VUH;VH)$, this proves the first inequality in \eqref{cut}. The second follows from \eqref{split} for the cut $VH$ of $VUW$, because the larger of the two mixed values is $\la(VUH;VH)$.

\begin{lemma}\label{strict}
Condition \eqref{sign} implies strictly positive tangential derivatives on both open sides.
\end{lemma}
\begin{proof}
Write $U=A$, $V=C$, or interchange $A,C$. Let $H$ be the perpendicular foot from $V$ to $UB$. The distance from $V$ decreases initially from either endpoint along $UB$ by acuteness, and its interior minimum is unique. Indeed $\cosh d(V,\cdot)$ is strictly convex along the segment in negative curvature and $\cos d(V,\cdot)$ strictly concave on the sphere. Thus $H$ lies in the open side. The right-triangle identities
\[
 \co(|UV|)=\co(|VH|)\co(|UH|),\qquad
 \co(|BV|)=\co(|VH|)\co(|BH|)
\]
give $|UH|<|BH|$ because $|UV|<|BV|$ and the common factor is positive. Reflection $R$ in $VH$ embeds $UVH$ in $BVH$ as in \eqref{cut}. On $UVH$ the function $d=u\circ R-u$ vanishes on $VH$ and has zero normal derivative on $UH$. On $UV$ its outward derivative is strictly positive. Indeed the reflection takes the outward normal there to the normal on $VU'$ pointing toward $VB$, where $U'=R(U)$. Thus $\dn d$ is the rotational derivative at $V$ toward $VB$, divided by the radial factor at the reflected point. The required sign follows from \eqref{rots}, using $L_C$ if $V=C$ and $-L_A$ if $V=A$. Since $\mu\le\la(UVH;VH)$ by \eqref{cut}, the boundary sign principle on $UVH$ with $D=VH$, in its equality form because of the strict flux on $UV$, gives $d\ge0$; as $d\not\equiv0$ and $-\Delta d=\mu d\ge0$, the strong minimum principle gives $d>0$ inside $UVH$. On $VH$ with normal toward $B$, reflection gives $\dn d=-2\dn u$. The Hopf lemma therefore gives
\begin{equation}\label{ch}
 Z_{UB}u>0\quad\text{on the open segment }VH\text{ and at }H .
\end{equation}
Indeed $Z_{UB}$ on $VH$ is normal toward $B$ with length $\co(|Hx|)>0$, by the normal Jacobi equation and its initial data $1,0$ at $H$. At $H$ apply the Hopf lemma to $d$ after even reflection across $UB$. The reflected Dirichlet boundary is straight there because $VH$ is perpendicular to $UB$.

Put $z=Z_{UB}u$. On $UB$ it satisfies $\dn z=0$, while
\begin{equation}\label{fluxbase}
 \dn z<0\quad\text{on the open side }UV .
\end{equation}
To verify this, decompose $Z_{UB}=\cos U\,Z_{UV}+Y$, where $U$ in the cosine is the angle at $U$. Along $UV$ the field $Y$ is normal and points inward with coefficient $\sin U\,\co(s)$, $s=|Ux|$. In fact the coefficient satisfies the Jacobi equation $f''+Kf=0$ with data $f(0)=\sin U$, $f'(0)=0$ since the generator of translation along $UB$ has zero covariant derivative at $U$. Equivalently this follows by reflection in its axis and the Killing equation. With $l=|UV|$,
\[
 \co(s)=\frac{\sg(l-s)+\co(l)\sg(s)}{\sg(l)} .
\]
Denote the signed rotations about $V$ and $U$ that point inward on $UV$ by $J_V$ and $J_U$. These are $L_C$ and $-L_A$ in some order, and their inward coefficients are $\sg(l-s)$ and $\sg(s)$. The preceding identity gives
\[
 Y=\frac{\sin U}{\sg(l)}\big(J_V+\co(l)J_U\big)
\]
on $UV$, hence everywhere. In fact a Killing field vanishing on a segment has zero value and zero derivative in the tangent direction at an interior point of the segment. Its covariant derivative is skew, so in dimension two it vanishes in every direction there. The field now vanishes along each geodesic through the point by Jacobi uniqueness. Both scalar weights in the displayed identity are strictly positive, since $l<\pi/2$ on the unit sphere. By \eqref{rots}, $Yu>0$ in $T$, and $Yu=0$ on $UV$. The Hopf lemma gives \eqref{fluxbase}, since $\dn(Z_{UV}u)=0$ there.

On $VB$ the tangential coefficient of $Z_{UB}$ in the direction toward $B$ is constant and equals $\cos B>0$, as seen at $B$; by the Neumann condition $z=\cos B\,\partial_{V\to B}u\ge0$ there, by \eqref{sign}. By \eqref{ch}, $z^-$ on $BVH$ has zero trace on both $VH$ and $VB$. If nonzero, it would have quotient $\mu$ because $\dn z=0$ on $BH$. Its zero extension through $VH$ into $T$ would then be admissible for \eqref{mixed} with $e=UB$. This forces equality and makes the extension a mixed ground state, impossible as it vanishes throughout $UVH$. Thus $z\ge0$ on $BVH$. It is positive inside by \eqref{ch} and the strong minimum principle, and on the open segment $BH$ by even reflection.

Suppose $z(O_1)=0$ on the open segment $UH$. Reflect evenly across $UH$ and use conformal coordinates centered at $O_1$ with that side horizontal. The extension is analytic and nonzero, and its leading nonzero homogeneous term is harmonic by the equation. Evenness across the line and the nonnegative trace imply that this term is a positive multiple of $r^{2m}\cos(2m\theta)$ for $m\ge1$. In particular $z$ is positive along $UH$ on either side of $O_1$ close to $O_1$ and negative in an inward sector. Let $D_-$ be the negative component in $UVH$ containing a smaller such sector.

The restriction $z_{D_-}$ must have strictly negative trace on an open subinterval of $UV$. Otherwise its trace there is zero by continuity and the component description above. It has zero trace on $VH$ by \eqref{ch}, while $\dn z=0$ on $UH$. Its quotient on $UVH$ would therefore be $\mu$, contradicting \eqref{cut} even at equality since it vanishes on an open set where $z>0$.

Choose a point $O_2$ of that negative interval on $UV$. There is a simple arc from $O_1$ to $O_2$ with interior in $D_-$. Indeed one may start along a ray in the sector and end along a short inward normal at $O_2$. Join interior points of these short segments by a polygonal path in the open connected component in a projective chart and erase loops. This arc, together with the boundary segments $O_1U$ and $UO_2$, bounds a region whose closure misses $VH$. The positive trace on $UH$ just before $O_1$ on the $U$ side gives an interior positive component $D_+$ in this region. It cannot leave the region within $UVH$ because the separating arc is strictly negative in its interior. In particular $z_{D_+}$ has zero trace on $VH$. Testing with it gives
\[
 \int_{D_+}(|\grad z|^2-\mu z^2)
   =\int_{\partial D_+\cap UV}z\dn z\le0
\]
by \eqref{fluxbase}. Hence $\la(UVH;VH)\le\mu$, with equality again impossible since $z_{D_+}$ vanishes on $D_-$. This excludes all zeros on the open segment $UH$, and proves strictness on $UB$ for both choices of $U$.
\end{proof}

\subsection{Comparing the two lower vertex values}

The next lemma compares the values of $u$ at the two vertices $A$ and $C$ by reflection in the perpendicular bisector of $AC$; in particular it excludes a zero at $C$.

\begin{lemma}\label{orderu}
Assume \eqref{sign}. Then $u(C)\le u(A)$, and in particular $u(C)<0$.
\end{lemma}

\begin{proof}
Let $M$ be the midpoint of $AC$. The perpendicular bisector of $AC$ meets the open side $CB$ at a unique point $X$, since $|BA|<|BC|$ while $C$ is closer to itself than to $A$. Indeed the equality locus is the fixed geodesic of the reflection interchanging $A$ and $C$, as seen by taking the scalar product with $A-C$ in the spherical or hyperboloid model. Geodesic segments are straight in a projective chart. Thus the cut $MX$ separates $CMX$ from the quadrilateral $AMXB$, and reflection $R$ in $MX$ takes $CMX$ onto $AMX$. The remaining triangle $ABX$ has positive area. The main step is the inequality
\begin{equation}\label{cross}
 \la(CMX;MX)\ge\mu .
\end{equation}

Let $g$ be the positive ground state on $AMX$ with Dirichlet side $MX$ and eigenvalue $\ell=\la(CMX;MX)$, using the reflection. The triangle is right at $M$ with acute angles at $A$ and $X$. This follows from the right-triangle cosine laws since all of its spherical lengths are below $\pi/2$. Use polar coordinates about $A$ with $\theta=0$ on $AX$ and $\theta>0$ toward $AM$. The angular field is normal to both $AX$ and $AM$, so that $g_\theta$ vanishes there. Along $MX$, let $s$ be arclength from $M$ toward $X$, and take the outward unit normal of $AMX$. The normal coefficient of the angular field is
\[
 \langle\partial_\theta,\nu\rangle=\co(|AM|)\sg(s).
\]
In fact it vanishes at $M$ and has initial derivative $\co(|AM|)$ there. In polar coordinates, $\partial_s$ at $M$ equals $-\partial_\theta/\sg(|AM|)$, $\nu=\partial_r$, and $\nabla_{\partial_\theta}\partial_\theta=-\sg(r)\co(r)\partial_r$. The formula now follows from the Jacobi equation on $MX$. The factor is positive for $s>0$. Hence $g_\theta<0$ on the open side $MX$ by Hopf applied to $g$. As $\ell$ is below the full Dirichlet value, $g_\theta<0$ inside. On $AX$ the outward normal is $-\partial_\theta/\sg(r)$. Applying Hopf to $-g_\theta$ and using the polar equation for $g$ gives, for $f(r)=g|_{AX}(r)$,
\begin{equation}\label{ode}
 (\sg f')'+\ell\sg f=-g_{\theta\theta}/\sg
 =\dn(g_\theta)>0.
\end{equation}
Here the corner estimates give $g_\theta\in H^1$, with the right mixed corner $M$ handled by reflection. At the mixed corner $X$ put $\varpi=\pi/(2\angle AXM)>1$ and $r_X=|AX|$. Then $f^{(j)}(r)=O((r_X-r)^{\varpi-j})$ for $j=0,1,2$, so the integrations below hold up to $r_X$. At $A$ one has $f'=O(r)$. Also $f>0$, $f'<0$ on the open segment by mixed monotonicity from $X$ to $A$, and $f(r_X)=0$.

Extend $g$ to $ABX$ by the radial function $\tilde f(r)=f(r)$ for $r\le r_X$, zero beyond. This extension on $ABX$ is Lipschitz by the endpoint estimates, including across $r=r_X$. The traces match on $AX$, so the resulting function belongs to $H^1(AMXB)$ with zero trace on $MX$. A ray from $A$ in the angle $BAX$ meets $ABX$ in a single interval of radii $[0,R]$ by convexity. With $R_0=\min(R,r_X)$, integration by parts and \eqref{ode} give
\[
 \int_0^R(\tilde f'^2-\ell \tilde f^2)\sg\dd r
 = [\sg f'f]_0^{R_0}
   -\int_0^{R_0} f\big((\sg f')'+\ell\sg f\big)\dd r<0
\]
for $R>0$. Indeed the term at zero vanishes, the upper endpoint term is nonpositive and the subtracted integral is strictly positive. Since $\tilde f$ is radial, the displayed left side integrates in the angle to its exact energy difference on $ABX$ with polar measure $\sg(r)\dd r\dd\theta$. Add the zero energy difference of $g$ on $AMX$ to obtain $\la(AMXB;MX)<\ell$. Thus \eqref{split} for the cut $MX$ proves \eqref{cross}.

On $CMX$ the difference $u\circ R-u$ vanishes on $MX$ and has zero normal derivative on $CM$. Its outward derivative on $CX$ is strictly positive. In fact the corresponding outward direction from $AMX$ at $Rx\in AX$ points toward $ABX$ and equals $-L_A/\sg(d(A,Rx))$. Thus \eqref{rots} gives the asserted flux. By \eqref{cross} and the boundary sign principle on $CMX$ with $D=MX$, in its equality form because of the strict flux on $CX$, $u\circ R-u\ge0$. Evaluation at $C$ gives $u(A)\ge u(C)$. If $u(C)=0$ then $u(A)\le0$ forces both values to vanish, contradicting the two-vertex exclusion. Notice that this argument used only the strict side comparison $|BA|<|BC|$, acuteness and \eqref{sign}.
\end{proof}

\subsection{A zero at the remaining lower vertex}

Suppose now that $u(A)=0$ and \eqref{sign} holds. Then $u(C)<0$ and $u(B)>0$ by the weak signs and the two-vertex exclusion. The first step shows that $u$ decreases on $AC$ from $A$ to $C$. Let $z=Z_{AC}u$. The tangential coefficient of $Z_{AC}$ toward $B$ is $\cos A$ on $AB$, as seen at $A$, and $-\cos C$ on $CB$, as seen at $C$. Hence $z$ is strictly positive on the open side $AB$ and strictly negative on the open side $CB$ by Lemma~\ref{strict}. It satisfies the Neumann condition on $AC$.

\emph{Corner zeros.}
At $V=B,C$, in normal coordinates $x=r\omega$ at $V$, the Hessian estimate gives
\[
 z(\exp_V(r\omega))=-\frac{\mu}{2}u(V)r
             \langle Z_{AC}(V),\omega\rangle+o(r),
\]
with the remainder also $o(r)$ after one angular derivative. At $B$ the two boundary rays have strictly opposite signs in this linear term, by the nonzero tangential coefficients. Its only angular zero in the sector is simple. Hence exactly one arc issues into the triangle. At $C$ the inner product is strictly negative for every unit direction of the closed sector, since $Z_{AC}(C)$ points along the continuation of $AC$ past $C$ and the angle is acute. Thus $z(C)=0$ is isolated on the closed triangle.

At $A$ the leading term of $u$ is $d r^{\varpi}\cos(\varpi\theta)$, with $\varpi=\pi/A$, $d>0$, and $\theta$ measured from $AB$. Indeed the first nonzero angular index must be $m=1$ by the single nodal arc in Lemma~\ref{lem:trace}. A higher index has at least two simple angular zeros and would give at least two arcs. The trace on the open side $AB$ is positive. The leading term of $z$ is
\[
 d \varpi r^{\varpi-1}\cos\big((\varpi-1)\theta+A\big).
\]
To compute it, the unit vector at angle $A$ in the tangent plane has radial and angular components $\cos(A-\theta)$ and $\sin(A-\theta)$. Differentiation of $d r^{\varpi}\cos(\varpi\theta)$ gives the stated phase. The smooth coordinate field $Z_{AC}$ differs from its value at $A$ by $O(r)$, contributing $O(r^{\varpi})$ to $z$. More precisely, after division by $r^{\varpi-1}$ the convergence to the displayed profile is in $C^1$ in the angle, by the bounds through derivative order two and the smoothness of the field. The phase ranges from $A<\pi/2$ to $\pi$, so there is exactly one simple angular zero. For every sufficiently small $r$ there is precisely one zero near that direction by strict monotonicity there, and none elsewhere by compactness. The implicit function theorem for $r>0$ gives one arc issuing from $A$. The same reasoning justifies the arc count at $B$.

\emph{The graph of interior zeros.}
Take the closure of the interior zero set of $z$, thereby omitting the isolated zero at $C$. It is a finite graph. In the interior, the first nonzero Taylor term at a zero is a harmonic homogeneous polynomial in conformal coordinates, giving finitely many incident arcs and degree at least two. On the open side $AC$, even reflection gives the same local description in a half-disk. A zero of order $m$ there has a leading term proportional to $r^m\cos(m\theta)$ and has $m\ge1$ incident arcs in $T$. The trace is analytic and cannot vanish on an interval, since the Neumann data would then give zero Cauchy data. Together with the corner descriptions, every point of the closed triangle has a neighborhood in which the zero set of $z$ consists of finitely many arcs issuing from at most one point. Finitely many such neighborhoods cover the closed triangle, so the closure of the interior zero set is a finite graph. Degree-two vertices are inserted on closed smooth components.

A cycle would enclose a sign component with zero trace on the full boundary of $T$, up to isolated points. The test supported on that component would have quotient $\mu<\la(T;\partial T)$, impossible. Likewise there is no simple graph path between distinct points of the closed side $AC$ with all intermediate points inside $T$. Such a path and the intervening side segment bound a region whose only possible nonzero trace is on $AC$, where $\dn z=0$. A sign component inside this region gives a trial for \eqref{mixed} with $e=AC$ of quotient $\mu$, impossible since it vanishes on the open region across the path. If a path has several contacts with $AC$, apply this argument between consecutive contacts.

Every tree in the resulting forest has an edge and at least two leaves. Interior zeros have degree at least two and $z\ne0$ on the open sides $AB$, $CB$, so all leaves lie on the closed segment $AC$ or at $B$; there is exactly one leaf at $B$ and one at $A$, by the arc counts above. A tree cannot have two leaves on $AC$, so every tree has the leaf at $B$. Hence there is exactly one tree, and its leaves are $A$ and $B$. Having just two leaves it is a simple path. An additional contact with $AC$ would yield a forbidden subpath starting at $A$. The trace is negative near $C$ and therefore negative throughout the open side. Since $Z_{AC}$ is the unit tangent there, it follows that
\begin{equation}\label{third}
 \partial_{A\to C}u<0\quad\text{on the open side }AC.
\end{equation}

\begin{lemma}\label{nozero}
Under \eqref{range} and \eqref{sign}, $u(A)<0$.
\end{lemma}

\begin{proof}
Continue to assume $u(A)=0$. Let $AP$ bisect angle $A$, with $P\in BC$. Reflection $R$ in $AP$ takes $C$ to a point $C'$ in the open side $AB$ since $b<c$. Its image of $Q=ACP$ lies in $ABP$. The proof needs
\begin{equation}\label{two}
 \la(Q;AC)>\la(Q;AP)\ge\mu .
\end{equation}
For the second inequality, take the positive ground state $g$ on $ABP$ with Dirichlet condition on $AP$ and value $\ell$. Since the Neumann angle $B$ is acute, $g$ increases along $AB$ toward $B$. Use the angle $\theta$ about $P$ increasing from $PA$ to $PB$ within $ABP$. Then $g_\theta>0$ on $PA$ by Hopf and $g_\theta=0$ on $PB$. Its sign is positive on $AB$ because the angular field has constant tangential coefficient $\sg(|PA|)\sin(A/2)>0$ toward $B$, as seen at $A$.

Here $\beta=\angle APB$ is obtuse. Indeed the ray $PC'$ lies strictly between $PA$ and $PB$, and $\angle APC'=\angle APC=\pi-\beta$ by reflection. Thus $\pi-\beta<\beta$. The leading allowed mixed exponent at $P$ is $\varpi=\pi/(2\beta)>1/2$. Although a general first derivative could be singular there, rotation about $P$ preserves the order $O(r^{\varpi})$, so $g_\theta\in H^1$ at $P$. The mixed angle at $A$ is acute, and the Neumann angle at $B$ is acute as well. Consequently $g_\theta\in H^1(ABP)$, and comparison with the full Dirichlet value gives $g_\theta>0$ inside $ABP$.

On $PC'$ the outward normal for $APC'$ points toward increasing angle, so $\dn g>0$, whereas $\dn g=0$ on $AC'$. Let $\varphi$ be the positive ground state on $APC'$ with Dirichlet side $AP$. Exactly as for \eqref{cut},
\[
 \big(\la(Q;AP)-\ell\big)\int_{APC'}g\varphi
       =\int_{PC'}\varphi\,\dn g>0 .
\]
Indeed $\la(APC';AP)=\la(Q;AP)$ by reflection. With $\varpi'=\pi/(2(\pi-\beta))>1$, the bounds at $P$ are $O(r^{\varpi}),O(r^{\varpi'})$ for $g,\varphi$ and $O(r^{\varpi-1}),O(r^{\varpi'-1})$ for their gradients. Thus the boundary products on a deleted circle are $O(\varepsilon^{\varpi+\varpi'})$ after integration, and the side integral converges. This proves $\la(Q;AP)>\la(ABP;AP)$, whence $\la(Q;AP)\ge\mu$ by \eqref{split}.

For the first inequality of \eqref{two}, the angle $P_0=\angle APC$ satisfies
\begin{equation}\label{angle}
 \cos P_0=\frac{\cos B-\cos C}{2\cos(A/2)} .
\end{equation}
Indeed the two cosine laws for the side $AC$ give
\[
 \frac{\cos B+\cos A\cos C}{\sin A\sin C}
   =\co(b)=\frac{\cos P_0+\cos(A/2)\cos C}{\sin(A/2)\sin C}.
\]
Since $B<C$, \eqref{range} gives
\[
 0<\cos P_0<\frac{\sqrt2-1}{2\cos(A/2)}\cos C < \cos C .
\]
Thus $C<P_0<\pi/2$. These are the angles opposite $AP$ and $AC$ in $Q$. Its sine law gives $\sg(|AP|)<\sg(|AC|)$, hence $|AP|<|AC|$ since the spherical lengths are below $\pi/2$. Now the single-side ordering Theorem~\ref{thm:order} on $Q$ gives the first inequality of \eqref{two}.

Put $w=u+u\circ R$ on $Q$. Both summands solve the equation at $\mu$. On $AC$ their normal derivatives vanish since $R(AC)=AC'\subset AB$. On $AP$ the two normal derivatives cancel. The claim is that
\begin{equation}\label{positiveflux}
 \dn w>0\quad\text{on the open side }CP .
\end{equation}
Take a point $O$ on the continuation of $C'P$ just beyond $P$. This segment crosses $BC$ transversely at an interior point of that side, so $O$ lies on the exterior side of $BC$ and the interior sides of $AB$ and $CA$. On the sphere choose $O$ sufficiently close to $P$ that all its distances to $T$ are below $\pi$. Along the positively oriented sides $AB,BC,CA$ the tangential coefficients of $L_O$ have signs $+,-,+$, respectively. The tangential derivatives of $u$ have those same signs by Lemma~\ref{strict} and \eqref{third}. Hence $L_Ou>0$ on each open side by the Neumann condition, and $L_Ou>0$ in $T$ by the full Dirichlet comparison in \eqref{mixed}.

The field $L_O$ is normal to $C'P$ and nonzero on the closed segment. To identify its direction at $C'$, the tangent along $AB$ toward $B$ points across $C'P$ out of $AC'P$. Its scalar product with $L_O$ is positive. Thus $L_O$ points out of $AC'P$ on all of $C'P$. Writing $x'=Rx$, reflection of the outward normal and the Neumann condition on $CP$ give
\[
 \dn w(x)=\frac{L_Ou(x')}{\sg(d(O,x'))}>0
 \qquad (x\in CP\text{ away from the endpoints}).
\]
The right side extends with strictly positive values at both ends since $C',P$ lie in the open sides $AB,BC$ where the strict signs hold.

\emph{A separating zero arc.}
By assumption $w(A)=0$, and \eqref{positiveflux} excludes $w\equiv0$. In the Neumann sector of opening $A/2$, the constant mode is absent. The first nonzero mode is therefore a nonzero multiple of $r^{2m\pi/A}\cos(2m\pi\theta/A)$ to leading order, for some $m\ge1$ and angle measured from $AC$. Thus $w$ has both signs near $A$, and at least one interior zero arc issues from $A$.

Such an arc can be followed to the boundary, for the following reasons. At interior zeros and zeros on the open Neumann sides, the local description used for $z$ applies, including the exclusion of any identically zero Neumann trace. At $C,P$, $w$ has a continuous limiting gradient. This follows at $C$ from $\grad u(C)=0$ and smoothness near $C'$, and at $P$ from even reflection through $BC$ before applying $R$ to the second summand. The limiting gradients are nonzero by the limiting flux above. They are parallel to $CA$ and $PA$, respectively, by the Neumann data on $AC$ and $AP$. Both sector angles $C,P_0$ are acute. If an endpoint value were zero, the first order term there would consequently have one strict sign in all unit directions in the closed sector. Thus no interior zero arcs approach these endpoints, and the trace on $CP$ has nonzero one-sided derivative at each of them.

On the open segment $CP$ both summands extend analytically. The trace cannot vanish identically by the preceding endpoint derivatives, so there are only finitely many trace zeros, with no accumulation at either end. At each such zero \eqref{positiveflux} gives a gradient with nonzero normal component, so the zero set near it is a single analytic arc transversal to $CP$. Hence the closure of the interior zeros is a finite graph, with no interior leaves.

There can be no cycle, since a sign component inside it would give a full Dirichlet trial on $T$ of quotient $\mu$ by zero extension, contradicting \eqref{mixed}. Start on one arc at $A$ and at each interior junction continue along an unused edge. Finiteness, absence of cycles and absence of interior leaves force a first return to the boundary, with the path up to that point simple; the return point differs from $A$, since otherwise the path would close a cycle through $A$, and it differs from $C$ and $P$, which no zero arc approaches. A return to $AC$ cuts off a region between the path and $AC$. A sign component there has possible nonzero boundary trace only on $AC$, with zero normal derivative, giving an impossible trial for \eqref{mixed} with $e=AC$ since it vanishes on an open set. A return to $AP$ cuts off a region with possible nonzero boundary trace only on $AP$. The restriction to a sign component in that region, extended by zero in $Q$, has quotient $\mu$. Reflect this trial evenly to $RQ$. The traces match along $AP$, and both mass and energy double. All outside traces of $Q\cup RQ$ vanish, so further zero extension gives a full Dirichlet trial on $T$, also impossible. The remaining possibility is a simple arc from $A$ to the open side $CP$, otherwise interior to $Q$.

\emph{The negative component.}
The arc separates $Q$ into two regions, one adjacent to the open side $AC$ and the other to the open side $AP$. Let $F$ be any negative component of $w$. It lies entirely in one of these regions. Hence $w_F$ has zero trace on at least one of the sides $AC,AP$; call it $D$. Since $\dn w=0$ on $AC$ and on $AP$, testing the equation gives
\[
  \int_Q\big(|\grad w_F|^2-\mu w_F^2\big)
       =\int_{CP}w_F\,\dn w\le0
\]
by \eqref{positiveflux}. Thus $\la(Q;D)\le\mu$, whereas \eqref{two} gives $\la(Q;D)\ge\mu$. Equality is impossible because $w_F$ vanishes on an open positive set. This contradiction excludes $u(A)=0$.
\end{proof}

\subsection{Continuation from a flat triangle}

The three lemmas above hold on every acute triangle of nonzero curvature that satisfies \eqref{order} and \eqref{range}. The proof of Theorem~\ref{main} continues the sign condition \eqref{sign} from a flat triangle along a path that preserves these hypotheses.

\begin{proof}[Proof of Theorem~\ref{main}]
It suffices to consider a target satisfying \eqref{range}. Write $\chi_A=\cos A$, $\chi_B=\cos B$, $\chi_C=\cos C$. Set
\[
 A_k=\arccos(k\chi_A),\qquad B_k=\arccos(k\chi_B),\qquad
 C_k=\arccos(k\chi_C),\qquad 0<k<1/\chi_B .
\]
The angle sum decreases strictly from $3\pi/2$ to a limit below $\pi$. The latter follows because $B_k\to0$ and the other two limits are strictly below $\pi/2$. It equals $\pi$ at exactly one $k_0$. As $k$ runs from $k_0$ to $1$, the order of the acute angles is fixed and \eqref{range} is preserved. Except at $k_0$ the sum is on the required side of $\pi$ for the fixed sign of the curvature.

For clarity about the resulting path of domains, the cosine laws for angles give
\[
 d_a(k)=\frac{\cos A_k+\cos B_k\cos C_k}{\sin B_k\sin C_k}
       = C_K(a_k),
\]
and cyclically. Each expression is positive. Subtracting one from the first expression gives numerator $\cos A_k+\cos(B_k+C_k)$ over the same denominator. It is positive when the angle sum is below $\pi$, negative above it, and vanishes at $k_0$. Thus the sides are given by $\operatorname{arcosh}$ in negative curvature or $\arccos$ in positive curvature with lengths below $\pi/2$ there. These triples exist by the angle criterion for hyperbolic triangles and the spherical polar triangle criterion. In the latter, the three lengths $\pi-A_k,\pi-B_k,\pi-C_k$ satisfy strict triangle inequalities since each exceeds $\pi/2$ and is below $\pi$, and their perimeter is below $2\pi$. Taking the polar gives the prescribed triangle.

Rescale each metric by $a_k^{-2}$, giving longest side one and curvature $\kappa_k=K a_k^2$. All unscaled sides tend to zero at $k_0$, so the sine law gives
\[
 b_k/a_k\longrightarrow\sin B_{k_0}/\sin A_{k_0},\qquad
 c_k/a_k\longrightarrow\sin C_{k_0}/\sin A_{k_0}.
\]
Attach the Euclidean triangle with those sides and longest side one. Denote the resulting triangles by $T_k$. Rescaling preserves the eigenvalue multiplicities and all the signs considered above.

Here are the continuity facts for this path. Use central projective coordinates centered at the vertex $A_k$, with $A_kB_k$ on a fixed ray. Send the polar radius $r$ to $\rho=S_{\kappa_k}(r)/C_{\kappa_k}(r)$ and denote the resulting Cartesian position by $y$. These coordinates are valid on a neighborhood of each closed triangle and agree with ordinary Euclidean coordinates in the flat limit. In fact $\dd\rho/\dd r=1+\kappa_k\rho^2$, so that
\[
  g_{\kappa_k}
   =\frac{(1+\kappa_k|y|^2)|\dd y|^2-\kappa_k(y\cdot\dd y)^2}
          {(1+\kappa_k|y|^2)^2}.
\]
The denominators are locally bounded away from zero on the moving closed triangles. The triangles have straight edges with vertices varying continuously. Local affine identification with a fixed reference triangle therefore gives uniformly converging coefficients of the energy and mass forms, with uniform ellipticity and positive mass density. In particular the two forms are each between $1-o(1)$ and $1+o(1)$ times their respective limiting forms, so min--max gives continuity of each eigenvalue, with multiplicity.

For normalized real first eigenfunctions the pulled-back $H^1$ norms are locally bounded. Weak $H^1$ compactness and strong $L^2$ compactness give a subsequence limiting to a normalized mean-zero first eigenfunction by passage to the weak equation. Interior elliptic estimates and even reflection on moving geodesic edges give $C^1$ convergence on compact subsets away from vertices, including closed subsegments of open edges. Locally the moving edges can be placed along a fixed line by choosing geodesic normal coordinates based on the edge with one axis tangent to it. Reflection in that line is an isometry, and the reflected equations have smooth uniformly elliptic metrics with locally uniformly bounded derivatives. Interior estimates on a smaller disk yield the asserted convergence, since the coordinate changes converge smoothly there.

For each vertex use the expansion leading to \eqref{expansion} in the rescaled metric. On a fixed small arc $x=x_0$ the traces converge uniformly after rescaling the angular interval to $[0,1]$ by the preceding interior and edge estimates. The constant Fourier coefficient there is the vertex value times the radial factor $v_0(x_0)$, bounded away from zero and continuous in the parameters by its integral equation. Thus the vertex values converge as well. The bounds for the differentiated remainders are uniform. In particular, if the limit vertex values are nonzero, the signs of all outgoing derivatives near the vertices persist for nearby members of the sequence, by \eqref{expansion} and the strict angle bound. Indeed, after dividing the remainder by $r$, its bound is $C(r^2+r^\delta)$ for a common $\delta>0$ with $\pi/\beta-2\ge\delta$ at nearby angles. The coefficient of $r$ in the leading term stays bounded away from zero.

Let $\mathcal E_k$ be the real first eigenspace of the rescaled triangle and $\mathcal U_k$ its unit sphere in $L^2$. Let $\mathcal P_k\subset\mathcal U_k$ be the set satisfying \eqref{sign}. On every nonflat member of the path the preceding lemmas show that each $u\in\mathcal P_k$ has strictly positive derivatives on the two open sides and
\[
 u(C)<0,\qquad u(A)<0,\qquad u(B)>0 .
\]
For the last assertion, a zero at $B$ would have opposite signs on the two incident sides by the first nonzero angular mode in Lemma~\ref{lem:trace}, whereas both sides increase to the value zero. At the flat endpoint, Chen, Gui and Yao \cite[Theorem 1.2]{CGY} give simplicity, a single nonvertex critical point, located on the shortest side, a nodal line joining interior points of the two longer sides, and extrema only at the endpoints of the longest side. In particular no vertex value vanishes (see also \cite[Theorem~6.1]{CGY}). Choosing the sign positive at $B$ gives the same strict signs and derivatives and hence $\mathcal P_{k_0}\ne\varnothing$.

For fixed $k$, the set $\mathcal P_k$ is closed in $\mathcal U_k$ by the weak inequalities and compact-subsegment convergence. It is also open: for $u\in\mathcal P_k$ the derivatives are strictly positive on the open sides and the vertex values are nonzero, so for $v\in\mathcal U_k$ close to $u$ the uniform version of \eqref{expansion} gives the signs near the vertices and $C^1$ closeness on the finite-dimensional space $\mathcal E_k$ gives them on the rest of the sides. If $u\in\mathcal P_k$ then $-u\notin\mathcal P_k$, since otherwise the trace of $u$ on $AB$ would be constant. Thus, if $\dim \mathcal E_k\ge2$, the connected sphere $\mathcal U_k$ would contain the nonempty, open, closed and proper subset $\mathcal P_k$. Therefore
\[
 \mathcal P_k\ne\varnothing\quad\Longrightarrow\quad \dim \mathcal E_k=1 .
\]
This step rules out a first multiple eigenvalue even if the limiting eigenfunction from the simple branch retains all the strict signs.

Finally the set of parameters with $\mathcal P_k\ne\varnothing$ is closed by subsequential compactness and the weak inequalities. To see openness, fix such a parameter $k$ and $u\in\mathcal P_k$. For any $k_j\to k$ take normalized first eigenfunctions $u_j$ and choose their signs so that after pullback $\langle u_j,u\rangle_{L^2(T_k)}\ge0$, using the limiting mass measure. At this point simplicity is known at $k$ alone. Every convergent subsequence in the compactness argument must limit to $u$ since the only other candidate is $-u$. If infinitely many $u_j$ violated \eqref{sign}, extract such a convergent subsequence from those indices. Strict inequalities on compact subsegments and \eqref{expansion} near the vertices give \eqref{sign} eventually on this subsequence, a contradiction. This proves openness without choosing an eigenfunction branch through a possible multiplicity. The parameter interval is connected and contains the flat endpoint where the set is nonempty. Consequently it contains the target, proving simplicity there. Since a multiple first eigenvalue would have forced \eqref{range}, the proof covers every acute scalene triangle.
\end{proof}

\subsection{The two acute isosceles families}\label{app:iso}

This subsection proves an additional result, for isosceles triangles, using the local arguments above. It does not require Theorem~\ref{main} or its deformation through different triangles. Conversely the proof of Theorem~\ref{main} uses no claim about a multiple eigenvalue on an isosceles triangle. The angle and side labels in this subsection allow equality in \eqref{order}.

\begin{theorem}\label{iso}
An acute isosceles geodesic triangle in curvature $1$ or $-1$ with unequal base and leg has simple first positive Neumann eigenvalue.
\end{theorem}

\begin{proof}
Reflection in the symmetry median commutes with the Neumann problem. Even and odd parts are orthogonal for both mass and energy. Restricting to a half-triangle $G$ identifies the even form domain with $H^1(G)$ and the odd one with the subspace of zero trace on the median $E$. Indeed, even and odd extensions double both mass and energy, and the traces of the odd extension match precisely when the original trace on $E$ vanishes. Odd functions have zero mean automatically and an even function has zero mean precisely when its restriction does. Thus
\[
 \mu=\min\{\mu_1(G),\la(G;E)\}.
\]
The half-triangle $G$ is right, with two acute angles, and in the spherical case its diameter is below $\pi/2$; in particular it is not birectangular. Its first positive Neumann eigenvalue is simple, its first eigenfunction has no nonvertex critical points, and its global extrema are attained only at the two endpoints of its longest side, which is the side joining the two acute vertices by the right-triangle cosine law. For $K=-1$ this is Hatcher's theorem for nonacute triangles \cite[Theorem 1.1, Remark 1.2 and Corollary 1.4]{Hatcher}; for $K=1$ it is the theorem of Seto, Wei and Xia \cite[Theorem 1.4]{SWX}, which applies to nonacute, non-birectangular spherical triangles of diameter at most $\pi/2$. The open-side trace on it is strictly monotone with nonzero derivative, since the normal derivative is zero. The mixed ground value is also simple by positivity. If the two displayed values differed, only the minimizing parity could occur in the first eigenspace and that eigenspace would be simple. Hence at a multiple first positive eigenvalue both values equal $\mu$. Write $\psi$ for the even eigenfunction and $v$ for the odd one at this common value.

\paragraph{Base shorter than the legs, $a=c>b$.}
Here $B$ is the apex. Each leg is the hypotenuse of a right half. The mean-zero condition on a half forces its extreme values to have opposite signs. Choose the sign of $\psi$ so that $\psi(B)>0$ and $\psi(A)=\psi(C)<0$. Consequently $\psi$ satisfies \eqref{sign} strictly on both open legs.

At a putative multiple eigenvalue, \eqref{range} still holds by the same radial argument because $A=C$ gives
$\cos^2 B<2\cos^2 C-\cos^4 C<2\cos^2 C$.
For any nonzero real first eigenfunction $u$ satisfying \eqref{sign}, Lemma~\ref{strict} applies unchanged. Indeed both choices of $U,V$ there have $|UV|=b<|BV|$. Lemma~\ref{orderu}, which uses a strict comparison between the legs, is not invoked. If $u(A)=0$, then $u(C)<0$ and $u(B)>0$ by the weak signs and the two-vertex exclusion. These are all the sign data needed in the proof of \eqref{third}. In Lemma~\ref{nozero} the strict inclusion of the reflected half requires only $b<c$, and \eqref{angle} gives the strict mixed ordering as before since $B<C$ and \eqref{range} holds. Hence $u(A)=0$ is impossible. Interchanging $A$ and $C$ and choosing the corresponding orientation proves $u(C)<0$. A zero at $B$ is ruled out by the opposite signs on the incident sides at a vertex zero.

The normalized eigenfunctions satisfying \eqref{sign} therefore form a nonempty open and closed subset of the unit sphere in the first eigenspace, by the same fixed-triangle argument using \eqref{expansion}. They do not contain $-\psi/\|\psi\|_2$, but this sphere is connected at multiplicity. This is a contradiction.

\paragraph{Base longer than the legs, $a>c=b$.}
Now $A$ is the apex and $H$ is the midpoint of $CB$. Choose signs so that
\[
 \psi(A)<0,\quad \psi(B)=\psi(C)>0,\qquad
 v>0\text{ in }ABH,\quad v(B)=-v(C)>0 .
\]
The last strict vertex value follows from the mixed theorem in \cite[Theorem 1.6]{Hatcher}. Along $AB$ both $\psi$ and $v$ have strictly positive derivatives toward $B$, by the Neumann and mixed results on the right half. On $CB$, $v$ has strictly positive derivative toward $B$ on the two open halves by mixed monotonicity and odd symmetry. It also has positive derivative at $H$ by the Hopf lemma at the Dirichlet line after even reflection across the base. For
\[
 u_t=v+t \psi,\qquad 0\le t\le t_*:=v(B)/\psi(B),
\]
one has $u_t(B)>0$, $u_t(A)=t \psi(A)$ since $v(A)=0$, and $u_t(C)=-v(B)+t \psi(B)<0$ for $t<t_*$ with $u_{t_*}(C)=0$. The derivative on $AB$ remains strictly positive throughout $0\le t\le t_*$, since it is the sum of a strictly positive derivative and a nonnegative multiple of another such derivative. This handles the vanishing value at $A$ when $t=0$.

Next, a weakly increasing trace of $u_t$ on $CB$ always has strictly positive derivative on the open segment. In the proof of Lemma~\ref{strict} take $U=C$ and $V=A$. The perpendicular $VH$ is now the symmetry median. The strict embedding used for \eqref{cut} is unavailable, but the two facts needed in its place follow directly. First,
\[
 \la(CAH;AH)=\la(BAH;AH)=\mu
\]
by equality of the two parity values. Second, for the reflection $R$ in $AH$ one has $u_t\circ R-u_t=-2v>0$ on the interior of $CAH$. Thus \eqref{ch} holds by the Hopf lemma, again including the endpoint $H$ by reflection across $CB$. Formula \eqref{fluxbase} uses only acuteness and \eqref{sign} and is unchanged. In $BAH$ the negative part of $Z_{CB}u_t$ vanishes on $AH$ and $AB$. Its zero extension to the full triangle would contradict \eqref{mixed} with $e=CB$, exactly as in Lemma~\ref{strict}. This gives positivity in $BAH$ and along the open side $BH$. On $CH$ a stationary point would create a negative component reaching $CA$, since otherwise its restriction by zero in $CAH$ would be a mixed ground state vanishing on an open set. The separating arc in the proof of Lemma~\ref{strict} then gives a positive component with quotient at most $\mu$ supported away from $AH$, again impossible at equality. This establishes strictness on the whole open side $CB$.

It follows that $\{t\in[0,t_*):u_t\text{ satisfies }\eqref{sign}\}$ is relatively open and closed. Closedness follows directly from the inequalities. For openness only the side $CB$ needs checking, and its endpoint values are nonzero throughout this half-open interval, so \eqref{expansion} and strictness on compact subsegments suffice. Since $0$ belongs to the set, $u_t$ satisfies \eqref{sign} up to and including $t_*$ by continuity. But Lemma~\ref{orderu} applies here. Its only side-length inequality is $|BA|<|BC|$, which is strict. It yields
\[
 0=u_{t_*}(C)\le u_{t_*}(A)=t_*\psi(A)<0,
\]
a contradiction. This case requires neither the radial condition \eqref{range} nor the single-side mixed ordering.
\end{proof}

\section{A weighted disk and strict vertex bounds in the long spherical chamber}
\label{sec:sheets}

This section shows that, for spherical triangles with three obtuse angles and three sides longer than $\pi/2$, a double first positive eigenvalue forces strict restrictions at the vertices and on the radial critical distance. The vector problem of Appendix~\ref{app:obtuse} is realized as a scalar problem on a disk glued from four copies of the triangle, and the topology of the disk controls the signs of its first eigenfunctions.

Let $T$ be a nondegenerate geodesic triangle on the unit sphere, with $e_i$ the side opposite $V_i$, $A_i$ the angle at $V_i$ and $s_i$ the length of $e_i$. All eigenfunctions and bases are real. Proposition~\ref{prop:vector}, which has no restriction on the side lengths beyond the standing hypotheses, is used throughout.

Recall from Step~5 of the proof of Lemma~\ref{lem:trace} that, for a basis $u_1,u_2$ of a double first positive Neumann eigenspace, the trace vector $G=(u_1,u_2)$ never vanishes on $\partial T$, and that $\partial T$ can be oriented so that $G/|G|$ winds once with strictly increasing argument. The trace test is the one defined in Section~\ref{sec:trace}.
\begin{theorem}\label{thm:sheets}
Suppose that a spherical triangle in an open hemisphere has three obtuse angles, all three sides longer than $\pi/2$, and double first positive Neumann eigenvalue $\mu=p(p+1)$, where $1<p<2$. Then
\begin{enumerate}
 \item All three boundary phase increments of Lemma~\ref{lem:trace} are strictly less than $\pi$. In particular all three sides satisfy the trace test.
 \item For each $i$ one has $p<\pi/A_i$.
 \item If $u(V_i)=0$ and $u(V_j)>0$ for a first eigenfunction $u$, parametrize $V_iV_j$ by distance $s$ from $V_i$, with $L=d(V_i,V_j)$. Then
 \[
  \left(\frac{u(s)}{\sin^p s}\right)'>0,\qquad
  0<u(s)<u(V_j)\left(\frac{\sin s}{\sin L}\right)^p
  \qquad (0<s<L).
 \]
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The four copies.}
Let $n_i$ be the outward unit normal to the plane of $e_i$ and put
$r_i=-\cos A_i$. For distinct $i,j,k$ the angle between $n_j$ and $n_k$
is $\pi-A_i$, so $n_j\cdot n_k=r_i>0$. The angle cosine law gives
\[
 \cos s_i=\frac{-r_i+r_jr_k}{\sin A_j\sin A_k}<0.
\]
In particular $0<\delta_i:=r_jr_k/r_i<1$. Set
$t_i=\sqrt{\delta_i/(1-\delta_i)}$. For an orthonormal basis
$b_0,b_1,b_2,b_3$ of $\R^4$ the vectors
\[
 \sqrt{1-\delta_i}\,b_i+\sqrt{\delta_i}\,b_0,\qquad i=1,2,3,
\]
are independent and have the Gram matrix of the $n_i$, since
$\delta_j\delta_k=r_i^2$. Identify the original ambient three-space
isometrically with their span $P$ by sending each $n_i$ to its displayed
vector. Writing $X_a=X\cdot b_a$, one has
\[
 P=\left\{X:X_0=\sum_{i=1}^3 t_i X_i\right\},
 \qquad P^\perp=\R\left(-b_0+\sum_{i=1}^3 t_i b_i\right).
\]

Use four copies of the closed triangle $\overline T$, with Sobolev spaces taken on their interiors. Glue the copy $T_i$ to the central copy $T_0$ along $e_i$ by the
identity, for $i=1,2,3$. Make only the identifications forced by these
gluings. The resulting space $D$ is a closed topological disk.
Indeed one can map the copies homeomorphically to the four subtriangles
of a Euclidean equilateral triangle cut by its midsegments, using the
same normalized side parameters on matching edges. The prescribed
boundary maps extend over the triangles by radial interpolation in
planar charts. The open seams lie in $D^\circ$. All vertices lie on
$\partial D$, including the three vertices of $T_0$.

Keep the spherical metric on each copy. With $w_0=1$ and $w_i=t_i^2$,
define the form domain and the energy and mass by
\begin{align*}
 \mathcal D&=\{W\in H^1(T)^4:W_i=W_0\text{ in trace on }e_i,
                   \ i=1,2,3\},\\
 q(W)&=\sum_{a=0}^3 w_a\int_T |\nabla W_a|^2,\qquad
 m(W)=\sum_{a=0}^3 w_a\int_T W_a^2 .
\end{align*}
Here and below each copy is identified with $T$ when integrating.
The domain is closed in $H^1(T)^4$ by continuity of traces, is dense
in the weighted $L^2$ space by tests supported in the open copies,
and embeds compactly there. A field of zero energy is constant on
each copy, and the trace constraints make those constants equal.

The pointwise invertible map
\[
 W\longmapsto \mathcal F=-W_0 b_0+\sum_{i=1}^3 t_i W_i b_i
\]
preserves both forms when the target uses the ordinary Euclidean inner
product. Since $\mathcal F\cdot n_i=\sqrt{\delta_i}(W_i-W_0)$, the
constraints on $\mathcal F$ are precisely
$\mathcal F\cdot n_i=0$ on $e_i$. Projection onto $P$ preserves these
constraints and the $P^\perp$ component is unrestricted. The projections
are constant matrices, so the two summands are orthogonal for both
forms. Thus the problem is the direct sum of the vector problem of
Appendix~\ref{app:obtuse} on $P$ and an ordinary scalar Neumann problem on $T$.

Write $p_j(p_j+1)$, $p_j>0$, for the positive scalar Neumann eigenvalues
on $T$ in increasing order with multiplicity. The vector spectrum in
that section consists of $2$, the two branches $p_j(p_j-1)$ and
$(p_j+1)(p_j+2)$, and the scalar Dirichlet eigenvalues. The Dirichlet
ground value exceeds $2$ by strict domain comparison with a containing
hemisphere. Indeed its positive ground state there is the height
function of eigenvalue $2$, and equality would make the zero extension
from $T$ a ground state vanishing on an open set. Since $p_j\ge p>1$,
the lower branch has minimum $\gamma=p(p-1)$, and
$0<\gamma<2<\mu$. Consequently $\gamma$ is the first positive
eigenvalue on $D$.

For any nonzero eigenfunction $u$ of $\mu$ on $T$, let $X$ be the
position vector, write $F_a=F\cdot b_a$ for vector components and set
\[
 F=\nabla_{\Sph}u+pXu,\qquad U_0=-F_0,\qquad U_i=F_i/t_i .
\]
The eigenfield construction in Appendix~\ref{app:obtuse} gives
$F\in H^1(T;P)$ with vector eigenvalue $\gamma$. It is nonzero since
$X\cdot F=pu$. Thus $U$ is a first positive eigenfunction on $D$.
In particular its weighted integral vanishes, as is also clear from
$U_0+\sum_{i=1}^3 t_i^2 U_i=0$ pointwise. Each component solves
$-\Delta U_a=\gamma U_a$ inside its copy. On the two open outer edges
of $T_i$, arbitrary tests supported near the edge are allowed in that
copy alone, giving the Neumann condition. Even reflection across the
great circle gives smoothness up to such an edge.

\emph{Local expansions.}
The precision needed at the corners is the following. For a finite-energy
Neumann solution $v$ of $-\Delta v=\lambda v$ in a spherical sector
of opening $\beta\le\pi$, write $s$ for distance to its vertex and
$0\le\theta\le\beta$ for angle. In $z=\tan(s/2)$ the regular separated
terms have the form
\[
 z^{\alpha_m}v_m(z)\cos(\alpha_m\theta),\qquad
 \alpha_m=m\pi/\beta,\qquad m=0,1,\ldots .
\]
The finite-energy condition excludes the singular radial solutions.
As in Appendix~\ref{app:obtuse}, the regular factors satisfy
\[
 (z^{2\alpha_m+1}v_m')'
   =-\frac{4\lambda z^{2\alpha_m+1}}{(1+z^2)^2}v_m,
 \qquad v_m(0)=1 .
\]
Integration twice gives $v_m=1+O(z^2)$ and
$v_m'=O(z/(1+\alpha_m))$ uniformly in $m$ for small $z$.
Indeed the supremum of $|v_m-1|$ up to $z$ is at most
$\lambda z^2\sup|v_m|/(1+\alpha_m)$ for the nonnegative eigenvalues
used here. At a fixed sufficiently small radius $z_0$ the angular
Fourier coefficients are bounded. Dividing by
$z_0^{\alpha_m}v_m(z_0)$ then bounds each term and its derivatives
under $z\partial_z$ and $\partial_\theta$ by
$C(1+\alpha_m)(z/z_0)^{\alpha_m}$. For $z\le z_0/2$ the tail following
any given index is of strictly higher order, uniformly up to both
sides. In particular the zeroth coefficient gives the vertex value,
and if $v$ vanishes at the vertex and has first nonzero index $m$, then
\begin{align*}
 v&=a s^{\alpha_m}\cos(\alpha_m\theta)+o(s^{\alpha_m}),\\
 v_s&=a\alpha_m s^{\alpha_m-1}\cos(\alpha_m\theta)
             +o(s^{\alpha_m-1}),\qquad a\ne0 .
\end{align*}
If all coefficients vanish, $v$ vanishes on an open sector.

For the original $u$, each $\beta=A_i<\pi$. The zeroth term has radial
derivative $O(s)$, and all higher terms together have gradient
$O(s^{\pi/A_i-1})$. Thus $\nabla u\to0$ at every vertex. Smoothness on
the open sides follows by even reflection. Hence the components of
$U$ are continuous on the closed copies, and the matching traces give
pointwise equality on the closed seams. This defines a continuous
function on $D$.

\emph{Propagation of vanishing.}
Any eigenfunction $Z$ of the weighted problem at $\gamma$ which
vanishes on a nonempty open subset of one copy vanishes throughout
$D$. First, unique continuation applies on the open copy. For example,
a weak spherical solution $v$ at $\gamma$ lifts on the corresponding
open cone to the harmonic function $r^{p-1}v(X)$ in Euclidean polar
coordinates, since $(p-1)p=\gamma$. The polar Laplacian identity holds
in distributions there, and harmonic functions are analytic.

Now take a small round neighborhood across an open seam incident to
the vanishing copy, reflecting the adjacent copy across the great
circle to obtain the opposite half of the neighborhood. The adjacent
solution has zero trace along the seam, so extending it by zero into
the vanishing half gives an $H^1$ function. Any smooth test compactly
supported in the neighborhood restricts to a pair of admissible tests
with matching traces, zero on the remaining copies. The contribution
from the vanishing half is zero. Dividing the weak equation by the
positive weight of the adjacent copy shows that the extension solves
$-\Delta v=\gamma v$ weakly on the full neighborhood. Unique
continuation again gives vanishing throughout the adjacent copy.
Every copy is reachable through the central one. This argument also
shows that each $U_a$ is nontrivial.

\emph{Connectedness of the two sign sets.}
Both signs occur in $D^\circ$ by the weighted mean and continuity.
For a component $\mathcal C$ of $\{U>0\}\cap D^\circ$, let $U_{\mathcal C}$ equal $U$
on $\mathcal C$ and zero on the rest of $D^\circ$. To see that
$U_{\mathcal C}\in\mathcal D$, first use $(U-\epsilon)_+$ on $\mathcal C$ and zero elsewhere
for $\epsilon>0$. At any interior point of any copy this function is
locally either zero or $(U-\epsilon)_+$. Indeed a point with $U>0$
has a connected positive neighborhood, and near $U\le0$ the truncation
vanishes. Thus its weak gradient on each open copy is
$\mathbf 1_{\mathcal C\cap\{U>\epsilon\}}\nabla U$, which is square integrable.
These local weak derivatives suffice on the entire open copy by tests
of compact support there. The same local description across each open
seam gives matching traces. The endpoints have zero side measure.
Passing to the limit in $H^1$ on each copy by dominated convergence
gives the asserted membership and $\nabla U_{\mathcal C}=\mathbf 1_{\mathcal C}\nabla U$.
Apply the same argument to $-U$ for a negative component, retaining
the original sign in $U_{\mathcal C}$.

Testing the eigenvalue equation with $U_{\mathcal C}$ gives
$q(U_{\mathcal C})=\gamma m(U_{\mathcal C})$. Distinct restrictions are orthogonal for both
forms by the gradient formula. If there were at least three components
in total, a nonzero linear combination of two restrictions with zero
weighted integral would therefore minimize the quotient on the
orthogonal complement of the constants. It is an eigenfunction on
$D$, since the weak equation also holds against constants. It vanishes
on the open third component, which meets the interior of some copy.
Propagation of vanishing gives a contradiction. Thus each sign set
in $D^\circ$ is connected.

\emph{Two consequences of planarity.}
First, four boundary values cannot have signs $+,-,+,-$ in cyclic
order. In a planar disk model, join the two positive points by a
simple arc whose interior lies in the interior positive set. Such an
arc exists because continuity gives short inward segments at the
endpoints and an open connected planar set admits polygonal paths,
from which loops can be removed. The arc separates the disk into two
parts incident to the complementary boundary arcs, by the Jordan curve
theorem. A corresponding negative arc would have to cross it. In
particular there cannot be three distinct boundary zeros with opposite
strict signs on the two sides of each zero. Choosing two flanking
points in each of three disjoint small boundary intervals would give at
least three changes in a cyclic list of signs. Their number is even,
so four alternating values could be selected.

Second, consider a boundary zero $Z_0$ in a sector chart. Suppose three
ordered rays in the sector interior have alternating strict signs on
short segments issuing from $Z_0$, and the middle sign occurs at another
boundary point $Z_1$. Join points of the first and third segments by a
simple arc in their common interior sign set. Keep the part of the arc
from its last contact with the first closed segment to its first
subsequent contact with the third. These contacts exist by compactness,
and the arc avoids $Z_0$. Add the two radial pieces from the contacts
to $Z_0$. This is a Jordan curve meeting $\partial D$ only at $Z_0$.
Near $Z_0$ the connecting arc is absent, so the two radial pieces bound
one sector inside the curve and one outside. The sector through the
exterior of the disk is outside, since that exterior is connected to
infinity without meeting the curve. Hence the middle ray starts
inside the curve. The point $Z_1$ lies outside, as do nearby interior
points of its sign. Connectedness of that interior sign set now
contradicts the Jordan curve theorem. This argument is used only
at tips of outer copies and on their open outer edges.

\emph{Six marked boundary points.}
Write $S_i$ for the vertex of $T_0$ corresponding to $V_i$, shared
by $T_j,T_k$, and $Q_i$ for the tip of $T_i$ corresponding to $V_i$.
One cyclic order is
\[
 S_1,\ Q_3,\ S_2,\ Q_1,\ S_3,\ Q_2 .
\]
At $V_i$, orthogonality to $n_j$ for $j\ne i$ gives
$(V_i)_j=-t_j(V_i)_0$. Since $V_i\in P$,
\[
 (V_i)_i=\frac{1+\sum_{j\ne i}t_j^2}{t_i}(V_i)_0.
\]
The two coordinates have the same sign and $n_i\cdot V_i<0$, so
both are strictly negative. The gradient of $u$ vanishes at $V_i$,
hence
\[
 U(S_i)=-p(V_i)_0u(V_i),\qquad
 U(Q_i)=p(V_i)_i u(V_i)/t_i .
\]
The first multiplier is positive, the second negative. Three nonzero
vertex values of $u$ of the same sign would therefore give six
alternating values on $\partial D$, which is impossible.

The projection of $b_i/t_i$ onto $P$ is $-c_i V_i$ for some $c_i>0$.
Indeed this projection is orthogonal to $n_j,n_k$ and has positive
product with $n_i$, whereas $V_i\cdot n_i<0$. In polar coordinates
about $V_i$, the identity $V_i=\cos s\,X-\sin s\,\partial_s X$
therefore gives
\begin{equation}\label{eq:sheet-radial}
 U_i=-c_i F\cdot V_i=c_i(\sin s\,u_s-p\cos s\,u).
\end{equation}

\emph{A vanishing original vertex.}
Assume $u(V_i)=0$. Steps~1 and~4 of the proof of Lemma~\ref{lem:trace}
give a nonzero first angular coefficient of $u$ at $V_i$. Put
$\kappa=\pi/A_i$ and measure angle from $V_iV_j$. The expansions along
$V_iV_j$ and $V_iV_k$, with $s$ increasing away from $V_i$, are
\[
 u=a_\ell s^\kappa+o(s^\kappa),\qquad
 u_s=\kappa a_\ell s^{\kappa-1}+o(s^{\kappa-1}),\qquad
 a_j=-a_k\ne0,\quad \ell=j,k .
\]
The outer edges at $S_i$ are precisely $V_iV_\ell$ in $T_\ell$
for $\ell=j,k$. Let $L_\ell=d(V_i,V_\ell)$. Along such an edge the
Neumann condition on $u$ gives $\nabla u=u_s\partial_s X$ and
$V_\ell=\cos(L_\ell-s)X+\sin(L_\ell-s)\partial_s X$. Hence
\begin{align*}
 U_\ell
  &=-c_\ell\bigl(\sin(L_\ell-s)u_s+p\cos(L_\ell-s)u\bigr)\\
  &=-c_\ell\kappa a_\ell\sin L_\ell\,s^{\kappa-1}+o(s^{\kappa-1}) .
\end{align*}
Both lengths lie in $(0,\pi)$. The two leading signs are opposite,
so $S_i$ is a sign-changing boundary zero.

At $Q_i$ the function $U_i$ vanishes and satisfies the Neumann
condition on both adjacent sides. Its zeroth angular coefficient is
zero by its vertex value. A first nonzero index $m\ge1$ exists,
since otherwise $U_i$ would vanish on an open sector and thus $U$
would vanish on $D$. If $m\ge2$, choose one interior ray in each of
the first three sign intervals of $\cos(m\pi\theta/A_i)$.
The expansion gives alternating strict signs near $Q_i$. Both signs
occur at boundary points near $S_i$, so the second planarity argument
rules this out. Thus $m=1$, and $Q_i$ also has opposite strict signs
on its two adjacent boundary edges near the zero.

If the same $u$ vanished at two original vertices, their two points
$S_i$ and two points $Q_i$ would give four distinct sign-changing
boundary zeros, contradicting the first planarity argument. This
also settles the increments of the boundary phase on $T$. Indeed an
increment $\pi$ would make the two endpoint vectors of $G$ antiparallel.
A linear functional annihilating them would give a nonzero eigenfunction
vanishing at both endpoints. For an increment greater than $\pi$, the
complementary closed boundary arc, which contains all three vertices,
would have phase length less than $\pi$. Taking the scalar product
of $G$ with the unit vector in its middle direction would give three
strictly positive vertex values. The six marked points exclude this
possibility.

Every increment thus lies in $(0,\pi)$. On any closed side one can
choose a combination strictly positive throughout by the same middle
direction argument. At any interior point of the side a combination
orthogonal to the trace vector there changes sign there and has no
other zero on the side, since the phase increases strictly through
an interval shorter than $\pi$. A continuous weight with finitely
many zeros and at most one sign change therefore has nonzero integral
against one of these combinations, choosing the change point when
there is one. This proves the trace test.

\emph{Strict inequalities.}
For each $i$ the functional of evaluation at $V_i$ is nonzero on
the two-dimensional eigenspace. Its kernel is a line, and a nonzero
mode $u$ in that line does not vanish at $V_j$ or $V_k$. Choose its
sign so $u(V_j)>0$. Neither side issuing from $V_i$ can contain a
further zero, since the phase would have to reach the antipode of
$G(V_i)/|G(V_i)|$ or return to that same direction. Thus $u>0$
along the open side $V_iV_j$, and the opposite leading signs at
$V_i$ give $u(V_k)<0$.

Consider the copy of $V_iV_j$ on $\partial D$ from $Q_i$ to $S_j$.
An interior zero of $U_i$ with nonzero tangential derivative would
give a third sign-changing boundary zero in addition to $S_i,Q_i$.
At a zero with vanishing tangential derivative, use the local Neumann
expansion with $\beta=\pi$. Index one would have a nonzero linear term
along the side, contradicting this derivative. Some index must be
nonzero by propagation of vanishing. An index at least two again
gives three alternating interior rays, impossible since both signs
occur near $S_i$. Thus there is no interior zero. The endpoint value
$U(S_j)>0$ fixes the sign on the entire open edge. By
\eqref{eq:sheet-radial},
\[
 0<U_i=c_i\sin^{p+1}s\left(\frac{u}{\sin^p s}\right)' .
\]
The ratio is strictly increasing on $(0,L)$ and tends to
$u(V_j)/\sin^p L$ at $L=d(V_i,V_j)<\pi$, proving the upper bound.

Finally $a_j>0$ because $u$ is positive along this edge. Substitution
of the differentiated expansion at $V_i$ into \eqref{eq:sheet-radial}
yields
\[
 \lim_{s\downarrow0}\frac{U_i(s)}{s^\kappa}=c_i a_j(\kappa-p) .
\]
The limit is nonzero because the first angular index of $U_i$ at
$Q_i$ is one and its cosine equals $1$ at the chosen edge. Positivity
of $U_i$ makes the limit strictly positive. Hence $p<\pi/A_i$ for
each vertex.
\end{proof}

\begin{corollary}\label{cor:critical}
For any basis of the original eigenspace let $G$ be its vector of two traces on the arc from $V_i$ to $V_j$. Write $G(s)=a(s)G(0)+b(s)G(L)$ using the independent endpoint vectors. Then for $0<s<L$,
\[
 0<a(s)<\left(\frac{\sin(L-s)}{\sin L}\right)^p,\qquad
 0<b(s)<\left(\frac{\sin s}{\sin L}\right)^p .
\]
Also, if $h_i=\max_{X\in e_i}d(V_i,X)$ and $r_*$ is the critical radius of Lemma~\ref{lem:radial}, then
\[
 \max_i s_i<r_*<\min_i h_i.
\]
\end{corollary}
\begin{proof}
The phase increment along $V_iV_j$ lies in $(0,\pi)$ in the positive
orientation, so the two endpoint vectors are independent. The two
linear functionals dual to them give $a(s)$ and $b(s)$ as traces of
eigenfunctions with endpoint data $(1,0)$ and $(0,1)$ respectively.
Apply Theorem~\ref{thm:sheets} from the vanishing endpoint in each
case.

Parametrize $e_i$ by unit speed $X(\sigma)$ from $V_j$ to $V_k$ and
write $\rho_i(\sigma)=d(V_i,X(\sigma))$. Distances lie in $(0,\pi)$
by nondegeneracy and hemisphere containment. By first variation,
\[
 \rho_i'(0)=-\cos A_j>0,\qquad
 \rho_i'(s_i)=\cos A_k<0 .
\]
In particular $\rho_i$ is nonconstant. The function
$\cos\rho_i=V_i\cdot X(\sigma)$ is a nonconstant sinusoid of frequency
one. Its derivative has at most one zero on an interval of length
$s_i<\pi$. Thus $\rho_i$ is strictly increasing up to its unique
interior maximum $h_i$ and strictly decreasing thereafter.
All three sides satisfy the trace test, so Lemma~\ref{lem:radial} supplies
a common level $r_*$ crossed twice in each open side. The two crossings
lie on distinct monotone pieces, giving
\[
 \max(s_j,s_k)=\max\{\rho_i(0),\rho_i(s_i)\}<r_*<h_i .
\]
Taking all three indices proves the assertion.
\end{proof}

\subsection{The extreme radial distances}
This subsection expresses the largest admissible critical radius through the vertex Gram matrix and collects the necessary conditions obtained so far. Keep the hypotheses of Theorem~\ref{thm:sheets}. Put
$s_{\max}=\max_i s_i$, $A_{\max}=\max_i A_i$ and let $\Gamma=(V_i\cdot V_j)_{ij}$
be the vertex Gram matrix. Then
\[
 H:=\min_i h_i=\pi-\arcsin\frac{\sqrt{\det \Gamma}}{\sin s_{\max}}.
\]
Indeed, if $Y_i$ is the orthogonal projection of $V_i$ onto the plane
of $e_i$, then the scalar triple product gives
\[
 |V_i-Y_i|
   =\frac{|V_i\cdot(V_j\times V_k)|}{|V_j\times V_k|}
   =\frac{\sqrt{\det \Gamma}}{\sin s_i} .
\]
This number lies strictly between zero and one since the vertices
are independent and $V_i\cdot V_j<0$. The unique interior maximum
of distance is the minimum of $Y_i\cdot X(\sigma)$, attained at
$-Y_i/|Y_i|$ because the great-circle sinusoid has its minimum there.
Consequently $\cos h_i=-|Y_i|<0$ and $\sin h_i=|V_i-Y_i|$. Taking
the obtuse branch gives
$h_i=\pi-\arcsin(\sqrt{\det \Gamma}/\sin s_i)$. The sine decreases
strictly on $(\pi/2,\pi)$, so the longest side gives the smallest
$h_i$.

Recall that $\nu_+(R)$ is the first positive radial Neumann eigenvalue on
the spherical disk of radius $R$. The radial comparison in Lemma~\ref{lem:radial} gives $\mu=\nu_+(r_*)$ and strict decrease of $\nu_+$.
The corollary gives $s_{\max}<r_*<H$, and $p<\pi/A_{\max}$ follows by choosing a
vertex of largest angle. Since $p\mapsto p(p+1)$ is increasing for
$p>0$, the necessary conditions are
\[
 s_{\max}<H,\qquad
 \nu_+(H)<\mu<\min\{\nu_+(s_{\max}),(\pi/A_{\max})(1+\pi/A_{\max})\}.
\]

\section{The differential of a double eigenvalue}\label{sec:rank}
This section and the next two prove that the matrix of a double first positive pair has invertible differential with respect to the side lengths when all sides are longer than $\pi/2$. The setting is a spherical triangle $\Omega$ with vertices $V_i$, side lengths $s_i$, angles $A_i$ and exterior unit normals $n_i$ as in Section~\ref{sec:sheets}. In this section $T$ denotes a symmetric deformation matrix. Write $\Sym(k)$ for the real symmetric matrices of order $k$, $\tr$ for trace, $X$ for the position vector and $\Area$ for the area of $\Omega$. For distinct indices $i,j,k$ put $r_i=n_j\cdot n_k=-\cos A_i$ and
\begin{equation}\label{eq:Bi}
 B_i=\frac{r_i(n_jn_j\T+n_kn_k\T)-n_jn_k\T-n_kn_j\T}{\sin A_i}.
\end{equation}
An assertion about the entire two-dimensional spectral subspace is needed. The main local claim is the following.
\begin{theorem}[Full rank on the long-sided region]\label{thm:rank}
Suppose $\mu_1(\Omega)=\mu_2(\Omega)$ and $s_i>\pi/2$ for $i=1,2,3$. In an analytic orthonormal frame the matrix $M$ of the first positive spectral pair has invertible differential
\[
 \mathrm dM(s^0)\colon\R^3\longrightarrow\Sym(2)
\]
at the given labelled triple $s^0$. This includes triples with equal sides.
\end{theorem}
The construction of $M$ is given next. The theorem is proved by contradiction in Sections~\ref{sec:rank}--\ref{sec:scalar}. Neither a maximizing property nor simplicity elsewhere is assumed for this local assertion.

\subsection{The first positive pair in labelled side coordinates}

The construction in this subsection and the shape formula in the next hold at \emph{any} nondegenerate spherical triangle in an open hemisphere with $\mu_1=\mu_2=\mu$. In particular they hold at the regular octant. Here $s^0$ denotes the labelled triple at the given triangle and $\mathcal E$ its real first positive eigenspace with the $L^2(\Omega)$ inner product. By Lemma~\ref{lem:trace}, $\dim\mathcal E=2$, so $0<\mu<\mu_3$.

\begin{lemma}\label{lem:rank}
On an open neighborhood of $s^0$ in $\R^3$, the first positive pair is the spectrum of a real analytic symmetric matrix $M(s)$ of order two in a local analytic orthonormal frame. At $s^0$ the differential, viewed as a quadratic form on $\mathcal E$ for each side variation, is the derivative of the energy form minus $\mu$ times the derivative of the mass form on a fixed domain. Its rank is independent of the moving orthonormal frame.
\end{lemma}

\begin{proof}
\emph{A fixed domain.}
The matrix $G(s)$ with diagonal entries $1$ and entries $G_{jk}(s)=\cos s_i$ for $j\ne k$ is positive definite at $s^0$ since the three vertex vectors are independent. Positive definiteness and the strict bounds $0<s_i<\pi$ persist in an open ball. A Cholesky factor provides a real analytic vertex matrix $P(s)$ with $P(s)\T P(s)=G(s)$, after a fixed orthogonal transformation chosen so that $P(s^0)$ has the original vertices as columns. Thus arbitrary nearby labelled triples are realized, with no sorting. A pole having strictly positive product with each initial vertex has the same property throughout a smaller ball, and hence the closed triangles lie in one open hemisphere.

Gnomonic projection from this hemisphere maps the edges to straight segments. In the projected plane use the unique affine map taking the three initial vertices to the three moving vertices, then invert the projection. This defines diffeomorphisms $\Phi_s$ from the fixed closed triangle to the moving ones, with $\Phi_{s^0}$ the identity. The maps extend smoothly across the sides and vertices. The pulled-back metric $g_s$ and its inverse and volume density depend real analytically on $s$ in the uniform norm. Indeed the coordinate formulas use the analytic affine coefficients and the inverse gnomonic map $x\mapsto(o+x)/\sqrt{1+|x|^2}$ for a fixed unit pole $o$ and $x\in o^\perp$. The denominators and metric determinants are bounded away from zero on the fixed compact triangle in a smaller ball. The operations of inversion and positive square root therefore admit locally uniformly convergent power series there.

\emph{An isolated spectral subspace.}
Write $q_s,m_s$ for energy and mass for $g_s$ on $H^1(\Omega)$. Their coefficients give real analytic maps into the bounded forms, and $q_s+m_s$ is uniformly coercive locally. The eigenvalues $\mu_j(s)$ are continuous by the min--max principle. In fact, near the center both $q_s$ and $m_s$ are bounded above and below by $1\pm o(1)$ times their corresponding central forms, by uniform comparison of the metric and density. Thus the pair remains separated from $0$ and $\mu_3(s)$.

Consider on $H^1(\Omega)$ the operators
\[
 \mathcal L_s=(q_s+m_s)^{-1}m_s,
\]
where each form first defines a map to the dual. The mass map is compact by the compact inclusion into $L^2$, and the inverse is analytic locally by the Neumann series. For each real $s$, $\mathcal L_s$ is self-adjoint in the equivalent inner product $q_s+m_s$ and its nonzero eigenvalues are $(1+\mu_j(s))^{-1}$ with the same eigenfunctions. In particular the eigenvalue $(1+\mu)^{-1}$ of $\mathcal L_{s^0}$ is isolated and semisimple of multiplicity two.

On the complexification take a positively oriented circle $\Gamma$ centered at this value enclosing no other spectral value, with $0$ outside. For nearby $s$ the projection
\[
 \Pi_s=\frac1{2\pi\mathrm i}\int_\Gamma(\zeta I-\mathcal L_s)^{-1}\dd\zeta
\]
is analytic by the resolvent Neumann series uniformly on $\Gamma$. It preserves real functions by complex conjugation symmetry. Its rank stays two because projections whose difference has norm less than one restrict injectively to one another's ranges. By the separation already proved, the range is exactly the space spanned by the first positive pair.

\emph{The matrix and its differential.}
Project a fixed real $m_{s^0}$-orthonormal basis of $\mathcal E$ by $\Pi_s$. The resulting two vectors have an $m_s$ Gram matrix equal to $I$ at $s^0$. Multiplication on the right by its inverse square root gives an analytic $m_s$-orthonormal frame $\mathsf w_1(s),\mathsf w_2(s)$ by the power series at $I$. In that frame
\[
 M_{ab}(s)=q_s(\mathsf w_a(s),\mathsf w_b(s))
\]
has the claimed spectrum, since the frame is related to an $m_s$-orthonormal eigenbasis of the pair by an orthogonal matrix at each $s$.

For a fixed real column $\xi$, put $\mathsf w(s)=\sum_a\xi_a \mathsf w_a(s)$ and $u=\mathsf w(s^0)$. Dots denote directional derivatives at $s^0$; in $\dot q$ and $\dot m$ the functions are held fixed. Differentiating $m_s(\mathsf w(s),\mathsf w(s))=|\xi|^2$ gives $\dot m(u,u)+2m_{s^0}(u,\dot{\mathsf w})=0$, and differentiating $\xi\T M(s)\xi=q_s(\mathsf w(s),\mathsf w(s))$ and using $q_{s^0}(u,\cdot)=\mu m_{s^0}(u,\cdot)$ gives
\[
 \xi\T\dot M\,\xi=\dot q(u,u)+2\mu m_{s^0}(u,\dot{\mathsf w})=\dot q(u,u)-\mu\dot m(u,u).
\] Under a differentiable orthogonal change of frame $Q(s)$ the matrix becomes $Q(s)\T M(s)Q(s)$. As $M(s^0)=\mu I$, the derivative of $Q\T MQ$ at $s^0$ is $\mu(\dot Q\T Q+Q\T\dot Q)+Q\T\dot MQ=Q(s^0)\T\dot MQ(s^0)$, because $Q\T Q=I$. This proves the rank assertion. The boundary computation below also identifies the same quadratic form for other smooth motions realizing the same side variation.
\end{proof}

\subsection{Shape derivative in ambient coordinates}

For $T\in\Sym(3)$ consider the deformation of the sphere
\[
 \Psi_\epsilon(X)=\frac{(I+\epsilon T)X}{|(I+\epsilon T)X|}.
\]
For sufficiently small $|\epsilon|$ this is a diffeomorphism. It maps normalized positive combinations of two vertices to normalized positive combinations of their images, hence takes each edge to the shorter arc between the moving endpoints. Denote the resulting labelled side lengths by $s(\epsilon)$, a smooth curve through $s^0$. The velocity is $TX-(X\T TX)X$. On an edge with exterior unit conormal $n$ its normal component is $w=n\cdot TX$. In arc length, $X''=-X$ and $w''=-w$. The moving normal is obtained by applying $(I+\epsilon T)^{-\mathsf T}$ and normalizing, so
\[
 \dot n_i=-Tn_i+(n_i\T Tn_i)n_i,\qquad
 \dot A_i=\frac{\dot n_j\cdot n_k+n_j\cdot\dot n_k}{\sin A_i}
          =\tr(B_i T).
\]
Here \eqref{eq:Bi} still defines $B_i$ with $r_i=-\cos A_i$ for arbitrary $0<A_i<\pi$.

For $u\in\mathcal E$ with coordinate column $\xi$ in the frame at $s^0$ set
\[
 \mathfrak M_u(T)=\xi\T \mathrm dM(s^0)[s'(0)]\xi.
\]
The map $T\mapsto s'(0)$ is linear by differentiation. Its surjectivity is unnecessary. Any functional annihilating the entire image of $\mathrm dM(s^0)$ also annihilates the image of this composition.

Write $\mu=p(p+1)$ with $p>0$ and put $\gamma=p(p-1)$. Form
\[
 F=F[u]=\nabla_{\Sph}u+pXu,\qquad
 E_u=\int_\Omega\left(\big[\langle\nabla F_a,\nabla F_b\rangle\big]_{a,b=1}^3
                   -\gamma FF\T\right)\dd A.
\]
All derivatives of the scalar components $F_a$ in this definition are spherical derivatives. For the ambient harmonic function $U(X)=|X|^p u(X/|X|)$ on the cone, $F$ is the restriction of $\nabla_{\R^3}U$. Its components are harmonic homogeneous functions of degree $p-1$ before restriction and hence $-\Delta_{\Sph}F=\gamma F$. On an open edge of normal $n$ one has $F\cdot n=0$ and $\partial_\nu F=\mathcal H n$, with
\[
 \mathcal H=-u''-p^2u.
\]
Indeed, $\partial_\nu u=0$ on the edge, so the even reflection of $U$ across the plane $n^\perp$ is harmonic across that plane. Hence the components of $\nabla U$ along $n^\perp$ are even and the component along $n$ is odd under the reflection. The odd component vanishes on the plane, which is $F\cdot n=0$, and the even components have vanishing normal derivative there, so $\partial_\nu F$ is parallel to $n$. Its coefficient is $n\cdot\partial_\nu F=\partial_\nu^2u+pu$, because $\partial_\nu X=n$ and $\partial_\nu u=0$. As the edge is a geodesic, $\Delta_{\Sph}u=\partial_\nu^2u+u''$, so $\partial_\nu^2u=-u''-\mu u$ and the coefficient is $-u''-(\mu-p)u=\mathcal H$.

\begin{lemma}\label{lem:shape}
For every $u\in\mathcal E$ and every real symmetric $T$,
\begin{equation}\label{eq:shape}
 (2p-1)\mathfrak M_u(T)=
 2\tr(E_u T)-\gamma\sum_i u(V_i)^2\tr(B_i T).
\end{equation}
Also $\tr(E_u)=0$.
\end{lemma}
\begin{proof}
\emph{Control of the corner terms.}
The estimates of Appendix~\ref{app:obtuse} give $\nabla u\to0$ at each vertex and
\[
 |\nabla^2 u|+|\nabla F|=O(1+\rho^{\pi/A_i-2})
\]
at distance $\rho$ from $V_i$. In particular $u,\nabla u,F$ are bounded. Since $\pi/A_i>1$, the displayed bound is square integrable against area and integrable along each closed edge. Thus $F\in H^1$, and on a circular cut about a vertex the integral of $|F||\nabla F|$ is $O(\rho+\rho^{\pi/A_i-1})=o(1)$. All subsequent integrations by parts may be performed first off these cuts. The edge derivative $u'$ extends continuously with endpoint values zero, and $u''$ is integrable there.

\emph{The boundary form.}
For a smooth tangent velocity field $W$ from a domain motion, the interior integrand in $\dot q(u,u)-\mu\dot m(u,u)$ equals
\begin{align*}
 &(|\nabla u|^2-\mu u^2)\operatorname{div} W
       -2\langle\nabla_{\nabla u}W,\nabla u\rangle\\
 &=\operatorname{div}\big((|\nabla u|^2-\mu u^2)W
                       -2(W\cdot\nabla u)\nabla u\big).
\end{align*}
The first line is the derivative of the pulled-back volume density, $\operatorname{div}W$, and of the pulled-back inverse metric, $-(\nabla W+\nabla W\T)$, at fixed $u$. The second equality follows by expanding the divergence and using $\Delta u=-\mu u$. Integrate over the triangle with the vertex disks of radius $\rho$ removed. The integrals over the circular cuts are $O(\rho)$ because $u,\nabla u,W$ are bounded, and they vanish as $\rho\to0$. On the open edges $\partial_\nu u=0$ and $|\nabla u|^2=u'^2$. The divergence theorem therefore gives
\[
 \dot q(u,u)-\mu\dot m(u,u)=\sum_e\int_e(u'^2-\mu u^2)\,W\cdot\nu\dd s ,
\]
so the derivative at fixed $u$ depends only on the conormal velocity $W\cdot\nu$ on the open edges.

To compare the two motions explicitly, write $\widehat P(\epsilon)$ for the vertex columns of $\Psi_\epsilon(\Omega)$. Then $\widehat P(\epsilon)P(s(\epsilon))^{-1}$ is orthogonal, because both vertex matrices have Gram matrix $G(s(\epsilon))$, and equals the identity at zero. Postcomposing $\Phi_{s(\epsilon)}$ with this rotation leaves the pulled-back forms unchanged. The resulting motion and $\Psi_\epsilon$ now have exactly the same moving edges. On each edge any such motion satisfies $n(\epsilon)\cdot X(\epsilon)=0$ for the image $X(\epsilon)$ of a point of the edge. Differentiation at zero gives the conormal velocity $n\cdot\dot X=-\dot n\cdot X$, which depends only on the moving edge and not on the parametrization. For $\Psi_\epsilon$ the formula for $\dot n$ and $n\cdot X=0$ give $-\dot n\cdot X=n\cdot TX=w$. By Lemma~\ref{lem:rank} and the rotation invariance just noted, this gives
\[
 \mathfrak M_u(T)=\sum_e\int_e w(u'^2-\mu u^2)\dd s.
\]

\emph{The homogeneous gradient.}
On an edge $F=u'X'+puX$, since $\partial_\nu u=0$, and $w'=n\cdot TX'$. Green's formula for each component, with $-\Delta_{\Sph}F_b=\gamma F_b$ and $\partial_\nu F=\mathcal Hn$, gives $\int_\Omega\langle\nabla F_a,\nabla F_b\rangle\dd A=\gamma\int_\Omega F_aF_b\dd A+\int_{\partial\Omega}F_a\,\mathcal H\,n_b\dd s$, the cut integrals vanishing by the first paragraph. Multiplying by $T_{ab}$ and summing,
\[
 \tr(E_u T)=\sum_e\int_e \mathcal H\,n\cdot TF\dd s
     =\sum_e\int_e \mathcal H(pwu+w'u')\dd s.
\]
In particular $T=I$ gives $\tr(E_u)=0$, because $n\cdot F=0$ on the edges. On a side $e$, parametrized by arc length $s\in[0,|e|]$, the one-dimensional identity is
\begin{align*}
 2\int_0^{|e|} \mathcal H(pwu+w'u')\dd s
 &=(2p-1)\int_0^{|e|} w(u'^2-\mu u^2)\dd s\\
 &\quad-[2p w u u'+w'u'^2+\gamma w'u^2]_0^{|e|} .
\end{align*}
In fact, using $w''=-w$ and integrating the terms involving $u''$ once gives the endpoint terms $-[2p wuu'+w'u'^2]$, the squared derivative coefficient $(2p-1)w$, and the remaining integrand $-2\gamma w'uu'-2p^3wu^2$. Integrating the mixed term once more gives $-[\gamma w'u^2]$ and the coefficient $-(2p^3+\gamma)w=-(2p-1)\mu w$.

\emph{The endpoint signs.}
Since $u'$ vanishes at both endpoints, only the $\gamma w'u^2$ terms survive there. The negative bracket contributes $+\gamma w'(0)u(0)^2$ at the start and $-\gamma w'(|e|)u(|e|)^2$ at the end. In both cases the derivative is thus taken \emph{from the vertex into the edge}. At $V_i$ these unit tangents along $e_j,e_k$ are
\[
 \tau_{ij}=\frac{r_i n_j-n_k}{\sin A_i},\qquad
 \tau_{ik}=\frac{r_i n_k-n_j}{\sin A_i}.
\]
Indeed $n_j,n_k\perp V_i$ because $V_i$ lies on $e_j$ and $e_k$; moreover $n_j\cdot(r_in_j-n_k)=r_i-r_i=0$, $|r_in_j-n_k|^2=1-r_i^2=\sin^2A_i$, and $n_k\cdot\tau_{ij}=(r_i^2-1)/\sin A_i<0$, so $\tau_{ij}$ is the unit tangent of $e_j$ at $V_i$ pointing into the triangle. The other tangent follows by interchanging $j,k$. Expanding with \eqref{eq:Bi} gives \[
 n_j\cdot T\tau_{ij}+n_k\cdot T\tau_{ik}=\tr(B_iT).
\]
which is the sum at $V_i$ of the derivatives of the normal velocities into the two incident edges. Summing the one-dimensional identity over the three edges, $2\tr(E_u T)$ equals $(2p-1)\mathfrak M_u(T)$ plus $\gamma\sum_i u(V_i)^2\tr(B_i T)$. Rearrangement gives \eqref{eq:shape}.
\end{proof}

\subsection{A definite variation}
This subsection finds a positive definite form in the image of $\mathrm dM(s^0)$ and deduces, under a rank defect, an equality of two quadratic forms. After relabelling at the center, assume
\begin{equation}\label{eq:long}
 \pi/2<s_1\le s_2\le s_3<\pi,\qquad
 \pi/2<A_1\le A_2\le A_3<\pi .
\end{equation}
The angle inequalities follow from the cosine law and the order of opposite sides and angles proved in Section~\ref{sec:order}. Thus $2<\mu<6$ by Proposition~\ref{prop:angle-classes}. The ordering is never imposed on the neighborhood where the differential is taken.

In particular $1<p<2$ and $0<\gamma<2$. A positive definite quadratic form on $\mathcal E$ in the image of $\mathrm dM(s^0)$ is exhibited first; it determines the signs in a linear relation among the entries of that image.

\begin{lemma}\label{lem:definite}
For any one of the normals $n_i$, $\mathfrak M_u(n_i n_i\T)>0$ for every nonzero $u\in\mathcal E$. If $\mathrm dM(s^0)$ has rank less than three, there exist linearly independent real $u,v\in\mathcal E$ with
\begin{equation}\label{eq:pencil}
 \mathfrak M_u(T)=\mathfrak M_v(T)\qquad (T\in\Sym(3)).
\end{equation}
\end{lemma}
\begin{proof}
Recall from Appendix~\ref{app:obtuse} the vector form on $H^1(\Omega;\R^3)$ subject to $Z\cdot n_j=0$ on $e_j$ for all $j$. Its lowest eigenvalue is $\gamma$. Indeed Proposition~\ref{prop:vector} gives the value $2$, both branches $p_\ell(p_\ell-1)$ and $(p_\ell+1)(p_\ell+2)$ of the positive Neumann spectrum, and the Dirichlet eigenvalues. All $p_\ell\ge p>1$, the first branch is increasing on this range, and the first Dirichlet eigenvalue is above $2$ by strict inclusion in a hemisphere. Hence the minimum is $p(p-1)<2$. Only the vector decomposition is used here.

For each $i$ the field $Z=(F\cdot n_i)V_i$ satisfies the vector trace constraints. It vanishes on $e_i$, and $V_i$ is orthogonal to the other two normals. Since $V_i$ is a constant unit vector, the vector Rayleigh bound gives
\[
 n_i\T E_u n_i
 =\int_\Omega\big(|\nabla(F\cdot n_i)|^2-\gamma|F\cdot n_i|^2\big)\dd A
 =\int_\Omega\big(|\nabla Z|^2-\gamma|Z|^2\big)\dd A\ge0.
\] On the other hand, putting $T=n_i n_i\T$ in \eqref{eq:Bi} gives
\[
 \tr(B_jT)=-r_j\sin A_j<0\quad(j\ne i),\qquad
 \tr(B_iT)=\frac{r_i(r_j^2+r_k^2)-2r_j r_k}{\sin A_i}<0.
\]
For the latter inequality, the spherical cosine law
$\cos s_k=(-r_k+r_i r_j)/(\sin A_i\sin A_j)<0$
gives $r_i r_j<r_k$ and likewise $r_i r_k<r_j$. Multiply by $r_j$ and $r_k$ respectively and add. A nonzero first eigenfunction cannot vanish at all three vertices by the two boundary zeros of Lemma~\ref{lem:trace}. Hence, in \eqref{eq:shape} with $T=n_in_i\T$, the first term on the right is nonnegative, the sum $-\gamma\sum_j u(V_j)^2\tr(B_jT)$ is strictly positive because $\gamma>0$, and $2p-1>0$. This proves $\mathfrak M_u(n_in_i\T)>0$.

Now assume rank deficiency. The trace pairing on $\Sym(2)$ is an inner product, so there is $C\in\Sym(2)\setminus\{0\}$ with
\[
 \tr\big(C\,\mathrm dM(s^0)[h]\big)=0\qquad(h\in\R^3).
\]
Let $h_+=s'(0)$ for the deformation with $T=n_in_i\T$ and put $\Lambda_+=\mathrm dM(s^0)[h_+]$. By the first part, $\xi\T\Lambda_+\xi=\mathfrak M_u(n_in_i\T)>0$ for every nonzero coordinate column $\xi$, so $\Lambda_+$ is positive definite. If $C$ were nonzero semidefinite, then $\Lambda_+^{1/2}C\Lambda_+^{1/2}$ would be nonzero semidefinite and would have nonzero trace, contradicting $\tr(C\Lambda_+)=0$. Thus $C$ has eigenvalues $a>0$ and $-d<0$, with orthonormal eigenvectors $\xi_\phi,\xi_\psi$, so that $C=a\,\xi_\phi\xi_\phi\T-d\,\xi_\psi\xi_\psi\T$. Let $\phi,\psi\in\mathcal E$ have coordinate columns $\xi_\phi,\xi_\psi$, and put $u=\sqrt a\,\phi$, $v=\sqrt d\,\psi$; they are independent. For the side variation $h=s'(0)$ of any $T\in\Sym(3)$,
\[
 0=\tr\big(C\,\mathrm dM(s^0)[h]\big)=a\,\xi_\phi\T \mathrm dM(s^0)[h]\,\xi_\phi-d\,\xi_\psi\T \mathrm dM(s^0)[h]\,\xi_\psi=\mathfrak M_u(T)-\mathfrak M_v(T),
\]
which is \eqref{eq:pencil}.
\end{proof}

\subsection{Orthogonal mean directions}
The pair given by Lemma~\ref{lem:definite} can be normalized so that the mean ambient gradients of its two members are orthogonal. For $u\in\mathcal E$ put $\mathbf m(u)=\int_\Omega F[u]\dd A$. Throughout, $\|\cdot\|$ is the $L^2(\Omega)$ norm, including vector and matrix fields with Euclidean and Frobenius norms respectively.
\begin{lemma}\label{lem:mean}
The map $\mathbf m\colon\mathcal E\to\R^3$ is injective.
\end{lemma}
\begin{proof}
The pointwise orthogonality of $\nabla u$ and $X$ gives
\[
 \|F\|^2=(\mu+p^2)\|u\|^2=p(2p+1)\|u\|^2,\qquad
 \|\nabla F\|^2=\gamma\|F\|^2
\]
by $\tr(E_u)=0$; here $\|F\|^2=\|\nabla u\|^2+p^2\|u\|^2$ and $\|\nabla u\|^2=\mu\|u\|^2$. Write $\mathbf m(u)=(m_1,m_2,m_3)$. Since $\mu$ is the first positive Neumann eigenvalue, the Poincar\'e inequality applied to $F_a-m_a/\Area$ gives $\|\nabla F_a\|^2\ge\mu(\|F_a\|^2-m_a^2/\Area)$. Summing over $a$ and using $\|\nabla F\|^2=\gamma\|F\|^2$ gives
\[
 \frac{|\mathbf m(u)|^2}{\Area}
 \ge\left(1-\frac{\gamma}{\mu}\right)\|F\|^2
 =\frac{2p(2p+1)}{p+1}\|u\|^2.
\]
The right side is positive for $u\ne0$, so the linear map $\mathbf m$ is injective.
\end{proof}
\begin{lemma}\label{lem:boost}
If $\mathrm dM(s^0)$ has rank less than three under \eqref{eq:long}, the independent pair in \eqref{eq:pencil} can be chosen with $\mathbf m(u)\perp \mathbf m(v)$ and $0<\|v\|^2\le\|u\|^2$.
\end{lemma}
\begin{proof}
Start with the pair of Lemma~\ref{lem:definite}. For $\alpha\in\R$ put
\[
 u_\alpha=(\cosh\alpha)u+(\sinh\alpha)v,\qquad
 v_\alpha=(\sinh\alpha)u+(\cosh\alpha)v .
\]
For every quadratic form $Q$, expansion gives $Q(u_\alpha)-Q(v_\alpha)=(\cosh^2\alpha-\sinh^2\alpha)(Q(u)-Q(v))=Q(u)-Q(v)$, since both expansions contain the same cross term $2\cosh\alpha\sinh\alpha$ times the polar form of $Q$ at $(u,v)$. Applied to $Q=\mathfrak M_{(\cdot)}(T)$ for each $T$, this shows that \eqref{eq:pencil} is preserved. Writing $\mathbf m_u=\mathbf m(u)$, $\mathbf m_v=\mathbf m(v)$, the new scalar product is
\[
 (\cosh(2\alpha))\,\mathbf m_u\cdot \mathbf m_v+
 \tfrac12(\sinh(2\alpha))(|\mathbf m_u|^2+|\mathbf m_v|^2).
\]
By injectivity the two vectors are independent, so the Cauchy--Schwarz inequality is strict and $2|\mathbf m_u\cdot \mathbf m_v|<2|\mathbf m_u||\mathbf m_v|\le|\mathbf m_u|^2+|\mathbf m_v|^2$. Choose the real $\alpha$ with
$\tanh(2\alpha)=-2\mathbf m_u\cdot \mathbf m_v/(|\mathbf m_u|^2+|\mathbf m_v|^2)$.
The change of basis has determinant one, so the functions remain independent. No $L^2$-orthogonality of the new pair is required. Interchange the two functions if needed to obtain the stated norm order.
\end{proof}

\section{A weighted Hessian inequality and three disjoint sectors}\label{sec:hessian}

This section continues under \eqref{eq:long} at a double point and proves two incompatible estimates for a matrix attached to a rank defect. The normalization
\[
 \mathcal K=\mathcal K(p)=\frac{2p(4p^2-1)}{3(2p^2-p+1)}
\]
is positive because $1<p<2$. For symmetric matrices of order three use the inner product and norm
\[
 [Y_1,Y_2]=\tfrac12\tr(Y_1Y_2),\qquad |Y_1|_*^2=[Y_1,Y_1].
\]
Thus $|Y_1|_* = |Y_1|_{\rm F}/\sqrt{2}$, where $|\cdot|_{\rm F}$ is the ordinary Frobenius norm. For any nonzero $w\in\mathcal E$ define
\begin{equation}\label{eq:Dw}
 D_w=\frac{\sum_i w(V_i)^2B_i}{2\mathcal K\|w\|^2}.
\end{equation}
The lower bound below uses the derivatives of two eigenfunctions together. The upper bound first treats each eigenfunction separately and then compares the two matrices using the signs of their inner products.

\subsection{The two mean directions}
This subsection proves the lower bound for the matrix $D$. Suppose $\mathrm dM(s^0)$ has rank less than three. Choose the pair $u,v$ from Lemma~\ref{lem:boost} and put
\[
 z=\frac{\mathbf m(u)}{|\mathbf m(u)|},\qquad y=\frac{\mathbf m(v)}{|\mathbf m(v)|},\qquad
 t=\frac{\|v\|^2}{\|u\|^2}\in(0,1].
\]
The unit vectors $y,z$ are orthogonal. Complete them by a unit vector $x$ perpendicular to both. By \eqref{eq:shape} and \eqref{eq:pencil} the matrices
$2(E_u-E_v)$ and $\gamma\sum_i (u(V_i)^2-v(V_i)^2)B_i$
have equal trace pairings with every symmetric $T$, by subtracting \eqref{eq:shape} for $v$ from \eqref{eq:shape} for $u$, and hence are equal. Since $t\|u\|^2=\|v\|^2$, definition \eqref{eq:Dw} gives
\begin{equation}\label{eq:matrixD}
 D=D_u-tD_v=\frac{E_u-E_v}{\gamma\mathcal K\|u\|^2},\qquad
 \tr D=0 .
\end{equation}
The division by $\gamma$ is legitimate because every triangle in the argument has $p>1$, hence $\gamma>0$.

\begin{lemma}[Two rows of a harmonic Hessian]\label{lem:weight}
Let $L$ be a real symmetric trace-free matrix of order three. For orthonormal $x,y$ and $a,b\ge0$,
\[
 a|Lx|^2+b|Ly|^2\ \ge\
 \frac{a+b-\sqrt{a^2-ab+b^2}}{3}\,|L|_{\rm F}^2 .
\]
\end{lemma}
\begin{proof}
Use an orthonormal frame starting with $x,y$, and write $L=(L_{ij})$ in it, with diagonal entries $h,k,-h-k$. Then
\[
 a|Lx|^2+b|Ly|^2=ah^2+bk^2+(a+b)L_{12}^2+aL_{13}^2+bL_{23}^2,
\]
\[
 |L|_{\rm F}^2=(2h^2+2hk+2k^2)+2L_{12}^2+2L_{13}^2+2L_{23}^2 .
\]
On the diagonal part the quotient is $(ah^2+bk^2)/(2h^2+2hk+2k^2)$, the quotient of the forms with matrices $\operatorname{diag}(a,b)$ and $\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$, the second positive definite. Its minimum is the smaller root $\varkappa$ of $\det\left(\begin{smallmatrix}a-2\varkappa&-\varkappa\\-\varkappa&b-2\varkappa\end{smallmatrix}\right)=3\varkappa^2-2(a+b)\varkappa+ab=0$, namely $\varkappa=(a+b-\sqrt{a^2-ab+b^2})/3$. The trials $h=0$ and $k=0$ give $\varkappa\le\min(a,b)/2$. The three off-diagonal entries have quotients $(a+b)/2$, $a/2$ and $b/2$, each at least $\min(a,b)/2\ge\varkappa$. Since neither form has cross terms between different groups of entries, the two displayed identities give $a|Lx|^2+b|Ly|^2\ge\varkappa|L|_{\rm F}^2$.
\end{proof}

\begin{lemma}[Lower bound under rank loss]\label{lem:weighted}
The matrix in \eqref{eq:matrixD} satisfies
\begin{equation}\label{eq:lower}
 |D|_*\ \ge\ \frac{\sqrt3}{2}\left(2\sqrt{1+t+t^2}-1-t\right)
 \ \ge\ \frac{\sqrt3}{2}\sqrt{1+t^2}.
\end{equation}
\end{lemma}
\begin{proof}
For a nonzero $w\in\mathcal E$ let $L_w$ be the ambient Hessian of the harmonic function $|X|^p w(X/|X|)$ evaluated at $|X|=1$. It is symmetric and trace free. The corner estimates of Appendix~\ref{app:obtuse} give square integrability. For a unit vector $e$ write $F_e=e\cdot F[w]$. The Euclidean gradient of its homogeneous extension of degree $p-1$ is $L_w e$, and its radial component at radius one is $(p-1)F_e$. Splitting into the orthogonal tangential and radial components gives
\[
 \|L_we\|^2=e\T E_w e+\big(\gamma+(p-1)^2\big)\|F_e\|^2.
\]
If $e\perp \mathbf m(w)$ then $\int_\Omega F_e=0$. The scalar Neumann inequality gives
$e\T E_w e\ge(\mu-\gamma)\|F_e\|^2=2p\|F_e\|^2$. Consequently
\begin{align}
 \|L_we\|^2&\le\frac{2p^2-p+1}{2p}\,e\T E_w e
       \quad(e\perp \mathbf m(w)),\label{eq:row}\\
 \int_\Omega |L_w|_{\rm F}^2\dd A
   &=(p-1)(2p-1)p(2p+1)\|w\|^2.\label{eq:allrows}
\end{align}
For the second line sum the exact identity over all three directions and use $\tr E_w=0$ and $\|F[w]\|^2=p(2p+1)\|w\|^2$.

Put $\mathsf S=1+t+t^2$. In the directions $x,y$ perpendicular to $\mathbf m(u)$ take weights $1,1+t$. By \eqref{eq:row}, Lemma~\ref{lem:weight} and \eqref{eq:allrows},
\begin{align*}
 -z\T E_u z+t\,y\T E_u y
 &=x\T E_u x+(1+t)y\T E_u y\\
 &\ge \frac{2p}{2p^2-p+1}
       \frac{2+t-\sqrt{\mathsf S}}{3}
       \int_\Omega |L_u|_{\rm F}^2\dd A\\
 &=\gamma\mathcal K(2+t-\sqrt{\mathsf S})\|u\|^2 .
\end{align*}
In fact $1-(1+t)+(1+t)^2=\mathsf S$ and
$2p(p-1)(2p-1)p(2p+1)/(3(2p^2-p+1))=\gamma\mathcal K$.
In the directions $x,z$ perpendicular to $\mathbf m(v)$ take weights $t,1+t$. The discriminant is $t^2-t(1+t)+(1+t)^2=\mathsf S$, so the same two estimates give
\[
 z\T E_v z-t\, y\T E_v y
 =t x\T E_v x+(1+t)z\T E_v z
 \ge\gamma\mathcal K(1+2t-\sqrt{\mathsf S})\|v\|^2 .
\]
Add these two inequalities, divide by $\gamma\mathcal K\|u\|^2$ and use \eqref{eq:matrixD}. This yields
\[
 \tr\big((t yy\T-zz\T)D\big)
 \ \ge\ (2+t-\sqrt{\mathsf S})+t(1+2t-\sqrt{\mathsf S})=2\mathsf S-(1+t)\sqrt{\mathsf S}.
\]
The scalar part of $t yy\T-zz\T$ has zero pairing with $D$. The squared Frobenius norm of its trace-free part is
$1+t^2-(t-1)^2/3=2\mathsf S/3$. Cauchy--Schwarz therefore bounds the left side above by $2\sqrt{\mathsf S/3}\,|D|_*$. Division gives the first part of \eqref{eq:lower}. For the second, both sides of
$2\sqrt{\mathsf S}\ge 1+t+\sqrt{1+t^2}$ are positive. Squaring reduces it to $\mathsf S\ge(1+t)\sqrt{1+t^2}$, whose squared difference is $\mathsf S^2-(1+t)^2(1+t^2)=t^2$.
\end{proof}

\subsection{The angle matrices have nonnegative pairings}
The upper bound needs the signs of the pairings between the angle variation matrices. Hereafter write $\sigma_i=\sin A_i=\sqrt{1-r_i^2}$. By \eqref{eq:long}, $0<r_1\le r_2\le r_3<1$. The angle cosine law gives
\begin{equation}\label{eq:law}
 \ell_k=-\cos s_k=\frac{r_k-r_i r_j}{\sigma_i\sigma_j}\in(0,1)
 \qquad (\{i,j,k\}=\{1,2,3\}).
\end{equation}

\begin{lemma}\label{lem:gram}
For $C_i=B_i/\sigma_i$ one has $[C_i,C_i]=1$ and
\[
 0<[C_i,C_j]=r_k-\tfrac12 r_i r_j(1-\ell_k^2)\le r_3
 \qquad(i\ne j).
\]
In particular $[D_u,D_v]\ge0$.
\end{lemma}
\begin{proof}
Put $\mathbf a_i=(n_j-r_in_k)/\sigma_i$ and $\mathbf a_j=(n_i-r_jn_k)/\sigma_j$. Since $n_j\cdot n_k=r_i$, $n_i\cdot n_k=r_j$ and $n_i\cdot n_j=r_k$, these are unit vectors perpendicular to $n_k$ with $\mathbf a_i\cdot \mathbf a_j=(r_k-r_ir_j)/(\sigma_i\sigma_j)=\ell_k$. Substitution in \eqref{eq:Bi} gives
\[
 C_i=r_i(\mathbf a_i \mathbf a_i\T-n_kn_k\T)-\sigma_i(\mathbf a_i n_k\T+n_k \mathbf a_i\T),
\]
obtained by writing $n_j=\sigma_i\mathbf a_i+r_in_k$ and using $1-r_i^2=\sigma_i^2$; likewise $C_j=r_j(\mathbf a_j \mathbf a_j\T-n_kn_k\T)-\sigma_j(\mathbf a_j n_k\T+n_k \mathbf a_j\T)$. In the basis $n_k,\mathbf a_i$ of their plane, $C_i$ has diagonal $(-r_i,r_i)$ and both off-diagonal entries $-\sigma_i$, and it vanishes on the orthogonal line, so $[C_i,C_i]=\tfrac12(2r_i^2+2\sigma_i^2)=1$. In $\tfrac12\tr(C_iC_j)$, the products of the terms with coefficients $r_ir_j$ give $\tfrac12r_ir_j\big((\mathbf a_i\cdot\mathbf a_j)^2+1\big)=r_i r_j(1+\ell_k^2)/2$; the mixed products vanish because each contains a factor $\mathbf a_i\cdot n_k$ or $\mathbf a_j\cdot n_k$; and the products of the terms with coefficients $\sigma_i\sigma_j$ give $\sigma_i\sigma_j\,\mathbf a_i\cdot\mathbf a_j=\sigma_i\sigma_j\ell_k$. By \eqref{eq:law}, $\sigma_i\sigma_j\ell_k=r_k-r_ir_j$, and the sum is the required expression. Positivity follows from $r_k>r_i r_j$, which is $\ell_k>0$. The upper bound follows from $r_ir_j(1-\ell_k^2)\ge0$ and $r_k\le r_3$. Since each $D_w$ is a nonnegative combination of the $C_i$, the last assertion follows.
\end{proof}

\subsection{Separate and simultaneous control of vertex values}
This subsection proves the upper bound, by controlling the vertex values first one at a time and then simultaneously. Let $P_p$ denote the Legendre solution regular at $1$ with $P_p(1)=1$, so that $P_p(\cos\rho)=\Phi_\mu(\rho)$. Write
\[
 \mathcal J(R)=\int_0^R P_p(\cos\rho)^2\sin\rho\,\dd\rho .
\]
For the next estimate let $\mathsf I,\mathsf J$ be any numbers with
\begin{equation}\label{eq:IJassume}
 0<\mathsf I\le \mathsf J,\qquad \mathsf I\le\mathcal J(\pi/4),\qquad \mathsf J\le\mathcal J(\pi/2).
\end{equation}
These letters will have fixed explicit values in Section~\ref{sec:scalar}.

\begin{lemma}[Sector estimate]\label{lem:sectors}
For any nonzero $w\in\mathcal E$,
\begin{equation}\label{eq:sectorbound}
 |D_w|_*^2\ \le\
 \frac{1-r_1^2}{A_1^2}\,
 \frac{\mathsf I+r_3(\mathsf J-\mathsf I)}{4\mathcal K^2 \mathsf I^2 \mathsf J}.
\end{equation}
\end{lemma}
\begin{proof}
The entire open sector of angle $A_i$ and radius $\pi/2$ centered at $V_i$ lies in the triangle. Indeed the two sides through $V_i$ are longer than $\pi/2$, so the two bounding radii of the sector lie on them. The whole opposite closed edge has distance strictly larger than $\pi/2$ from $V_i$, since every point of it is a normalization of a nonnegative combination of the other two vertices, each with negative scalar product with $V_i$. A geodesic ray from $V_i$ into the interior angle meets the great circles of the two incident sides again only at $-V_i$, at distance $\pi$. Up to radius $\pi/2$ it therefore stays in the two incident open hemispheres, inside which the triangle is cut out by the hemisphere of the opposite side, so the ray could leave the triangle only through the opposite edge, which is farther than $\pi/2$.

In geodesic polar coordinates $(\rho,\theta)$ at $V_i$, with $0<\theta<A_i$, put $\bar w(\rho)=A_i^{-1}\int_0^{A_i}w(\rho,\theta)\dd\theta$. Integrating $-\Delta w=\mu w$ in $\theta$, and using $\partial_\theta w=0$ on the two incident edges, gives $(\sin\rho\,\bar w')'/\sin\rho+\mu\bar w=0$ on $(0,\pi/2)$. The function $\bar w$ is bounded with $\bar w(\rho)\to w(V_i)$ as $\rho\to0$, by continuity of $w$ at the vertex, and the second solution of this equation is logarithmically unbounded at $0$. Hence $\bar w(\rho)=w(V_i)P_p(\cos\rho)$. Since the area element is $\sin\rho\dd\rho\dd\theta$, Cauchy--Schwarz in $\theta$ shows that the integral of $w^2$ over the sector up to radius $R\le\pi/2$ is at least
\[
 \int_0^R\frac{1}{A_i}\left|\int_0^{A_i} w(\rho,\theta)\dd\theta\right|^2
             \sin\rho\,\dd\rho=A_i w(V_i)^2\mathcal J(R).
\]
Take first $R=\pi/2$ for a single vertex. Next take $R=\pi/4$ simultaneously for the three vertices. These smaller sectors are disjoint by the triangle inequality since all pairwise vertex distances exceed $\pi/2$. Thus
\[
 \mathsf J A_i w(V_i)^2\le\|w\|^2,\qquad
 \mathsf I\sum_i A_i w(V_i)^2\le\|w\|^2 .
\]
Set $b_i=A_iw(V_i)^2/(2\mathcal K\|w\|^2)$. Then
\[
 D_w=\sum_i b_i\frac{\sigma_i}{A_i} C_i,\qquad
 0\le b_i\le\frac1{2\mathcal KJ},\qquad
 \sum_i b_i\le\frac1{2\mathcal KI}.
\]
Since $\sigma_i/A_i$ decreases with $A_i$ on $(\pi/2,\pi)$, Lemma~\ref{lem:gram} gives
\begin{align*}
 |D_w|_*^2
 &\le \frac{\sigma_1^2}{A_1^2}
 \left((1-r_3)\sum_i b_i^2+r_3\left(\sum_i b_i\right)^2\right)\\
 &\le \frac{\sigma_1^2}{A_1^2}
 \left(\frac{1-r_3}{4\mathcal K^2 \mathsf I\mathsf J}
             +\frac{r_3}{4\mathcal K^2 \mathsf I^2}\right).
\end{align*}
The last line uses $1-r_3\ge0$ and $\sum_i b_i^2\le(\max_i b_i)\sum_i b_i$. This proves \eqref{eq:sectorbound}.
\end{proof}

If the right side of \eqref{eq:sectorbound} is strictly less than $3/4$, then Lemma~\ref{lem:gram} gives
\begin{equation}\label{eq:upper}
 |D_u-tD_v|_*^2
 = |D_u|_*^2+t^2|D_v|_*^2-2t[D_u,D_v]
 < \tfrac34(1+t^2).
\end{equation}
This contradicts Lemma~\ref{lem:weighted}. It remains to verify the scalar inequality uniformly in $1<p<2$.

\section{A scalar inequality for all degrees between one and two}\label{sec:scalar}

Keep the hypotheses of Theorem~\ref{thm:rank}, so that $\mu=p(p+1)$ with $1<p<2$ by \eqref{eq:long}. Define
\[
 \mathsf L=\frac{3(2-p)}{1+2p},\qquad \mathsf X_0=\frac{11(2-p)}{7p},\qquad
 \alpha=\frac{157}{100}.
\]
Then $0<\mathsf L<1$. The constant $\mathsf X_0$ may exceed one. Its use below is restricted to an increasing affine expression.

\subsection{From the critical radius to the smallest angle}

The first step converts the bounds on the critical radius from Section~\ref{sec:sheets} into a lower bound for the smallest angle and an upper bound for the largest one.

\begin{lemma}\label{lem:radlow}
At a double point under \eqref{eq:long},
\[
 r_1>\mathsf L^2,\qquad
 \frac{1-r_1^2}{A_1^2}<\frac{1-\mathsf L^4}{(\alpha+\mathsf L^2)^2},\qquad
 r_3<\mathsf X_0 .
\]
\end{lemma}

\begin{proof}
Recall that $s_3<r_*<H$ by Corollary~\ref{cor:critical}. With $Y=-\cos H$ the first step is
\begin{equation}\label{eq:chain}
 r_1>Y^2>(-\cos r_*)^2>\mathsf L^2 .
\end{equation}
Since $H$ is the maximum distance from $V_3$ to $e_3$ by the ordering of the sides, $Y^2=1-(V_3\cdot n_3)^2$. This is the squared length of the projection of $n_3$ onto $V_3^\perp=\operatorname{span}(n_1,n_2)$. Taking the orthonormal vectors $n_1,(n_2-r_3 n_1)/\sqrt{1-r_3^2}$ gives
\[
 Y^2=r_2^2+\frac{\delta^2}{1-r_3^2},\qquad \delta=r_1-r_3 r_2 .
\]
By \eqref{eq:law}, $\delta>0$. The ordering gives $\delta\le r_2(1-r_3)<1-r_3^2$, whence
\[
 Y^2<r_2^2+\delta=r_1+r_2(r_2-r_3)\le r_1 .
\]
The middle inequality in \eqref{eq:chain} follows by increasing $-\cos r$ on $(\pi/2,\pi)$.

To obtain the last inequality, let $z=(1-\cos r)/2$ and $W(z)=P_p(1-2z)$. The radial equation becomes
\[
 z(1-z) W''+(1-2z) W'+\mu W=0,\qquad W(0)=1 .
\]
Equating coefficients gives $(j+1)^2 a_{j+1}=(j(j+1)-\mu)a_j$ for the regular power series, starting at $a_0=1$. The ratio test gives convergence for $|z|<1$. In particular
\begin{equation}\label{eq:leg}
 W(z)=1-\mu z+\sum_{j\ge2}a_j z^j,\qquad
 a_2=\mu(\mu-2)/4,\qquad a_3=a_2(6-\mu)/9 .
\end{equation}
Since $2<\mu<6$, one has $a_2=\mu(\mu-2)/4>0$ and $0<(j(j+1)-\mu)/(j+1)^2<1$ for $j\ge2$, so all $a_j$ with $j\ge2$ are positive and decreasing. Differentiation gives
\begin{align}
 \frac{2P_p'(1-2z)}{\mu}
 &=1-\sum_{j\ge1}d_j(z),&
 d_1&=\frac{\mu-2}{2}z,\nonumber\\
 d_{j+1}&=z\left(1-\frac{\mu}{(j+1)(j+2)}\right)d_j ,
 &d_j&=\frac{(j+1)a_{j+1}}{\mu}z^j .\label{eq:derivative-series}
\end{align}
Here the prime on $P_p$ is differentiation in its argument. The first critical radius is characterized by $\sum d_j=1$ since $\Phi_\mu'(r)=-\sin r\,P_p'(\cos r)$. This sum is strictly increasing for $0<z<1$.

At $z_0=(1+\mathsf L)/2<1$, set $d_j=d_j(z_0)$. The recurrence bounds the sum from above by $d_1+d_2+d_3/(1-z_0)$. To see that this is below one set $\tau=(p-1)/(2-p)>0$. Thus $p=(1+2\tau)/(1+\tau)$, $\mathsf L=3/(3+5\tau)$ and $z_0=(6+5\tau)/(6+10\tau)$. Substitution gives
\begin{align*}
 1-d_1-d_2-\frac{d_3}{1-z_0}
 &=1-\frac{(\mu-2)z_0}{2}
 \left[1+z_0(1-\mu/6)
  \left(1+\frac{z_0(1-\mu/12)}{1-z_0}\right)\right]\\
 &=\frac{\tau\,\Pi(\tau)}{2880(1+\tau)^6(3+5\tau)^2},
\end{align*}
where
\begin{align*}
 \Pi(\tau)={}&1296+8496\tau+22944\tau^2+32620\tau^3\\
           &+25705\tau^4+10630\tau^5+1800\tau^6 .
\end{align*}
All factors are positive. Hence $(1-\cos r_*)/2>z_0$, proving \eqref{eq:chain}.

Finally $A_1=\pi/2+\arcsin r_1>\alpha+\mathsf L^2$, because $\pi/2>157/100$ and $\arcsin r_1>r_1>\mathsf L^2$; with $1-r_1^2<1-\mathsf L^4$ this gives the second inequality of the lemma. Theorem~\ref{thm:sheets} gives $p<\pi/A_3$, so
\[
 r_3=\sin(A_3-\pi/2)\le A_3-\pi/2<\frac{\pi(2-p)}{2p}<\mathsf X_0,
\]
the last step because $\pi<22/7$. The elementary bounds $157/50<\pi<22/7$ used here also follow from $\pi=16\arctan(1/5)-4\arctan(1/239)$, replacing each arctangent by its two- and three-term alternating truncations in the appropriate order. The identity follows by taking tangents twice to get $\tan(4\arctan(1/5))=120/119$, then subtracting $\arctan(1/239)$ to obtain tangent one in the first quadrant.
\end{proof}

\subsection{Polynomial lower bounds for the two sector integrals}
Set $\mathsf Q(z)=1-\mu z+a_2z^2$ and define
\begin{align}
 \mathsf G(b)&=2\int_0^b\mathsf Q(z)^2\dd z\nonumber\\
 &=2\left[b-\mu b^2+\frac{\mu^2+2a_2}{3}b^3
             -\frac{\mu a_2}{2}b^4+\frac{a_2^2}{5}b^5\right],\label{eq:Bpoly}\\
 \mathsf I&=\mathsf G(7/48),\qquad \mathsf J=\mathsf G(1/2)-\frac9{128}a_3 .\label{eq:IJ}
\end{align}

\begin{lemma}\label{lem:IJ}
These numbers satisfy \eqref{eq:IJassume}, with $\mathsf J>\mathsf I$.
\end{lemma}
\begin{proof}
Changing variables gives $\mathcal J(R)=2\int_0^{(1-\cos R)/2} W(z)^2\dd z$. At $R=\pi/4$ the upper endpoint exceeds $7/48$, as $12\sqrt2<17$. On $[0,7/48]$ one has $W\ge \mathsf Q\ge1-6z\ge1/8$. Thus $0<\mathsf I\le\mathcal J(\pi/4)$.

For the second integral, \eqref{eq:leg} gives $0\le W-\mathsf Q\le a_3 z^3/(1-z)\le2a_3z^3$ on $[0,1/2]$. On this interval
\[
 \mathsf Q'(z)\le-\mu+a_2=\mu(\mu-6)/4\le0,\qquad
 \mathsf Q(z)\ge \mathsf Q(1/2)=\frac{(\mu-5)^2-9}{16}\ge-9/16 .
\]
Negative values of $\mathsf Q$ are accounted for before squaring. Namely,
\[
 W^2\ge \mathsf Q^2+2\mathsf Q(W-\mathsf Q)\ge \mathsf Q^2-\frac94 a_3z^3 .
\]
Multiplying by two and integrating to $1/2$ gives a loss of at most $9a_3/128$, proving $\mathsf J\le\mathcal J(\pi/2)$. For $\mathsf J>\mathsf I$ use the positive coefficients of $\mathsf C$ in \eqref{eq:polydata} below, obtained directly from \eqref{eq:Bpoly}--\eqref{eq:IJ}. This computation uses only the definitions and is independent of the sign of $\mathsf J-\mathsf I$.
\end{proof}

\subsection{The remaining scalar comparison}
The last step is a polynomial inequality in the degree $p$, which gives a uniform bound for the vertex matrices.

\begin{lemma}\label{lem:poly}
For every $1<p<2$,
\begin{equation}\label{eq:mainpoly}
 3\mathcal K^2 \mathsf I^2\mathsf J\,(\alpha+\mathsf L^2)^2
       >(1-\mathsf L^4)\big(\mathsf I+\mathsf X_0(\mathsf J-\mathsf I)\big).
\end{equation}
\end{lemma}
\begin{proof}
The substitution $\tau=(p-1)/(2-p)$ changes the interval into the positive real axis. Put
\[
 \mathsf R=1+\tau,\qquad \mathsf P=1+2\tau,\qquad \mathsf H=3+5\tau,\qquad \mathsf N=10192158720.
\]
In particular $p=\mathsf P/\mathsf R$, $\mathsf L=3/\mathsf H$, $\mathsf X_0=11/(7\mathsf P)$. Use the polynomials
\[
 \mathsf A=\mathsf N\mathsf R^8 \mathsf I,\quad \mathsf C=\mathsf N\mathsf R^8(\mathsf J-\mathsf I),\quad
 \mathsf k=2\mathsf P(4\mathsf P^2-\mathsf R^2),\quad \mathsf d=3\mathsf R(2\mathsf P^2-\mathsf P \mathsf R+\mathsf R^2).
\]
Then $\mathcal K=\mathsf k/\mathsf d$. For transparency the following are the full coefficient lists of $\mathsf A,\mathsf C$ in increasing powers of $\tau$.
\begin{equation}\label{eq:polydata}
\begin{array}{r|r|r}
 j &[\,\tau^j\,]\mathsf A &[\,\tau^j\,]\mathsf C\\ \hline
 0&2189967360&1207418880\\
 1&16521456000&5720807040\\
 2&54241958652&10342884612\\
 3&101272455396&10274617116\\
 4&117685269751&10311256841\\
 5&87234958132&12644216012\\
 6&40319742316&10319892116\\
 7&10634912736&4345437216\\
 8&1226860992&811570752
\end{array}
\end{equation}
To derive the two columns without rational functions put $\mathsf M=\mathsf P(\mathsf P+\mathsf R)$ and $\mathsf Q_0=\mathsf R^4$, $\mathsf Q_1=-\mathsf M\mathsf R^2$, $\mathsf Q_2=\mathsf M(\mathsf M-2\mathsf R^2)/4$. Then $\mathsf R^4\mathsf Q(z)=\mathsf Q_0+\mathsf Q_1z+\mathsf Q_2z^2$. Use
\[
 \mathsf N\mathsf R^8\mathsf G(b)=2\mathsf N\sum_{i,j=0}^2 \frac{\mathsf Q_i\mathsf Q_j b^{i+j+1}}{i+j+1},\qquad
 \mathsf N\mathsf R^8\frac{9a_3}{128}=\frac{\mathsf N \mathsf R^2 \mathsf Q_2(6\mathsf R^2-\mathsf M)}{128}.
\]
These identities yield \eqref{eq:polydata} by subtraction. In particular both columns are strictly positive.

Multiplication of the two sides of \eqref{eq:mainpoly} by
$7\mathsf P\mathsf d^2\mathsf N^3\mathsf R^{24}10^4\mathsf H^4>0$ gives the polynomials
\begin{align*}
 \mathsf U&=21\mathsf P \mathsf k^2 \mathsf A^2(\mathsf A+\mathsf C)(157\mathsf H^2+900)^2,\\
 \mathsf V&=10^4(\mathsf H^4-81)\mathsf N^2\mathsf d^2 \mathsf R^{16}(7\mathsf P \mathsf A+11\mathsf C).
\end{align*}
Both have degree 35. Every coefficient of $\mathsf U$ is positive since all its displayed factors have positive coefficients. With $\mathsf U_j=[\tau^j]\mathsf U$ and $\mathsf V_j=[\tau^j]\mathsf V$, the integer quotients $\lfloor 1000\mathsf V_j/\mathsf U_j\rfloor$ are as follows. Each row runs from left to right starting at the stated index.
\[
\begin{array}{c|rrrrrr}
 j&j&j+1&j+2&j+3&j+4&j+5\\ \hline
 0 &0&213&375&497&591&663\\
 6 &720&764&800&830&854&875\\
 12&894&910&924&937&947&956\\
 18&963&968&970&970&968&962\\
 24&954&943&929&913&893&871\\
 30&847&820&791&759&725&688
\end{array}
\]
These are integer divisions. Appendix~\ref{app:coeff} gives the full differences and a multiplication rule to check the expansion directly. Every quotient in the table is at most $970$, so $1000 \mathsf V_j<971 \mathsf U_j$ in every degree. Since $\tau>0$ and the coefficients of $\mathsf U$ are positive, summing yields $\mathsf V/\mathsf U<971/1000<1$. This proves the lemma.
\end{proof}

\begin{corollary}[Uniform bound for the vertex matrix]\label{cor:margin}
Under the hypotheses of Theorem~\ref{thm:rank}, every $w\in\mathcal E\setminus\{0\}$ satisfies
$|D_w|_*^2<2913/4000$.
\end{corollary}
\begin{proof}
Lemmas~\ref{lem:sectors}, \ref{lem:radlow} and \ref{lem:IJ} imply, for each nonzero $w\in\mathcal E$,
\[
 |D_w|_*^2\le
 \frac{1-r_1^2}{A_1^2}\frac{\mathsf I+r_3(\mathsf J-\mathsf I)}{4\mathcal K^2\mathsf I^2\mathsf J}
 \le \frac{(1-\mathsf L^4)(\mathsf I+\mathsf X_0(\mathsf J-\mathsf I))}
 {4(\alpha+\mathsf L^2)^2\mathcal K^2 \mathsf I^2\mathsf J}
 =\frac34\,\frac{\mathsf V}{\mathsf U}.
\]
Here $\mathsf U,\mathsf V$ are from the proof of Lemma~\ref{lem:poly}. To see the last identity, divide the right side of \eqref{eq:mainpoly} by its left side. The positive clearing factor cancels. Multiplying the resulting ratio by $3/4$ gives the displayed fraction. The replacement of $r_3$ by $\mathsf X_0$ takes place only after collecting the coefficient $\mathsf J-\mathsf I>0$. In particular no estimate here multiplies an upper bound by $1-\mathsf X_0$ of unknown sign. The bound $\mathsf V/\mathsf U<971/1000$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
Suppose the differential loses rank. Construct $u,v,t,D$ as in Section~\ref{sec:hessian}. By Corollary~\ref{cor:margin}, Lemma~\ref{lem:gram} and the calculation in \eqref{eq:upper},
\[
 |D|_*^2 < \frac{2913}{4000}(1+t^2).
\]
Lemma~\ref{lem:weighted} gives $|D|_*^2\ge(3/4)(1+t^2)$. The difference of the constants is $87/4000>0$. This contradiction proves full rank. The separation concerns the two estimates under the rank defect assumption. It does not bound the gap $\mu_2-\mu_1$ away from zero on nonequilateral triangles.
\end{proof}

\section{From local rank to global simplicity}\label{sec:global}

There are two issues in applying the inverse function theorem. The scalar matrices could occur on the known equilateral line, and an extremizing sequence could leave the space of nondegenerate triangles. Both issues are addressed before the maximization.

\subsection{The octant and local uniqueness along the equilateral line}

Theorem~\ref{thm:rank} does not apply at the regular octant, whose sides equal $\pi/2$, so the rank there is computed directly. Together with Theorem~\ref{thm:rank} this shows that no nonequilateral double point accumulates on the equilateral line.

\begin{lemma}\label{lem:oct}
The differential in Lemma~\ref{lem:rank} is invertible at the regular octant.
\end{lemma}
\begin{proof}
Take $X_1,X_2,X_3\ge0$ on the unit sphere. Even reflection across the coordinate planes identifies the Neumann problem with the invariant problem on the sphere, multiplying mass and energy by eight. Indeed the reflected functions have matching traces and any test can be averaged over the eight reflections. There are no invariant linear spherical harmonics. The invariant quadratic harmonics give the first positive eigenvalue $6$ and are precisely
\[
 u(X)=\sum_{i=1}^3 a_i X_i^2,\qquad \sum_i a_i=0 .
\]
Thus $p=2$ and $\gamma=2$. Formula \eqref{eq:shape} holds at the octant since its derivation uses only the smooth domain variation, the equation and the corner estimates. Here all functions in the pair are smooth on the entire sphere. Here $F_i=2a_i X_i$. Since $\nabla X_i\cdot\nabla X_j=\delta_{ij}-X_iX_j$,
\[
 (E_u)_{ij}=4a_i a_j\int_\Omega(\delta_{ij}-3X_iX_j)\dd A.
\]
The area is $\pi/2$ and $\int_\Omega X_i^2\dd A=\pi/6$ by symmetry. For $i\ne j$ the mixed integral is $1/3$, the product of $\int_0^{\pi/2}\sin^3\theta\,\dd\theta=2/3$ and $\int_0^{\pi/2}\cos\varphi\sin\varphi\,\dd\varphi=1/2$. Consequently $(E_u)_{ii}=0$ and $(E_u)_{ij}=-4a_i a_j$ for $i\ne j$.

Write $\mathbf e_i$ for the coordinate vectors. Now $V_i=\mathbf e_i$, $n_i=-\mathbf e_i$ and $B_k=-\mathbf e_i\mathbf e_j\T-\mathbf e_j\mathbf e_i\T$ for the index $k$ complementary to $i,j$. Substitution in \eqref{eq:shape} gives
\[
 \mathfrak M_u(T)=\tfrac13\sum_{i<j}(-16a_i a_j+4a_k^2)T_{ij}
                 =\tfrac43\sum_{i<j}(a_i-a_j)^2T_{ij}.
\]
Taking $T=\mathbf e_i\mathbf e_j\T+\mathbf e_j\mathbf e_i\T$ gives $\mathfrak M_u(T)=\tfrac43(a_i-a_j)^2$. In the coordinates $b=a_1-a_2$, $c=a_2-a_3$ on $\mathcal E$, the three quadratic forms obtained in this way are $\tfrac43b^2$, $\tfrac43c^2$ and $\tfrac43(b+c)^2$, and they span the three-dimensional space of quadratic forms on $\mathcal E$. Since $\mathfrak M_u(T)=\xi\T \mathrm dM(s^0)[s'(0)]\xi$, each of them lies in the image of $\mathrm dM(s^0)$, regarded as a space of quadratic forms on $\mathcal E$. Hence the rank is three.
\end{proof}

\begin{lemma}\label{lem:localdiag}
At a spherical equilateral triple of side length at least $\pi/2$, some open neighborhood contains no nonequilateral double point.
\end{lemma}
\begin{proof}
A real symmetric matrix of order two has a repeated eigenvalue exactly when it is scalar, so the double points near the center are the triples where $M$ is scalar. Every equilateral triple is a double point by the rotation argument of Section~\ref{sec:nodal}. At the center $M=\mu I_2$ and $\mathrm dM$ is invertible by Lemma~\ref{lem:oct} or Theorem~\ref{thm:rank}. By the inverse function theorem, $M$ maps an open neighborhood $U$ of the center diffeomorphically onto an open neighborhood $W$ of $\mu I_2$ in $\Sym(2)$. On the line $(s,s,s)$ it takes values in the line of scalar matrices, and its derivative along that line is nonzero by invertibility. The one-variable inverse function theorem therefore shows that the image of the equilateral segment in $U$ contains an open interval of the scalar line around $\mu I_2$. Shrink $W$, and $U$ accordingly, so that the scalar matrices in $W$ lie in that interval. A double point $s\in U$ then has $M(s)=M(s')$ for an equilateral $s'\in U$, and injectivity gives $s=s'$.
\end{proof}

\subsection{A compact superlevel of possible exceptions}

A hypothetical exception must be maximized on a compact set. The next lemma shows that the exceptions with degree bounded below form such a set.

\begin{lemma}\label{lem:compact}
Fix $1<p_0<2$. The set of labelled nonequilateral spherical triples with all sides longer than $\pi/2$, double first positive eigenvalue and degree $p\ge p_0$ is compact.
\end{lemma}
\begin{proof}
In any sequence of such triangles pass to a subsequence having the same side ordering and label this ordering as in \eqref{eq:long}. Realize each triangle on the unit sphere. Its matrix $N$ with rows $n_i\T$ has a convergent subsequence since each row is a unit vector. Theorem~\ref{thm:sheets} gives $A_3<\pi/p\le\pi/p_0$, and $\pi/p_0<\pi$, so
\[
 r_3=-\cos A_3<-\cos(\pi/p_0)=:\bar r<1.
\]
The factor $|\det N|$ is the product of the length of $n_1\times n_2$ and the length of the component of $n_3$ perpendicular to $\operatorname{span}(n_1,n_2)$. With $Y=-\cos H$ as in \eqref{eq:chain}, the squared lengths of these two quantities are $1-r_3^2$ and $1-Y^2$ by the proof of Lemma~\ref{lem:radlow}. Hence
\[
 (\det N)^2=(1-r_3^2)(1-Y^2)
 \ge (1-\bar r^{\,2})(1-\bar r)>0 ,
\]
since $Y^2<r_1\le r_3<\bar r$. The bound is uniform along the sequence, so the limiting normals are independent.

For each matrix, including the limit, the opposite vertex is
\[
 V_i=-N^{-1}\mathbf e_i/|N^{-1}\mathbf e_i|.
\]
Indeed the other two normal products vanish and the $i$th is negative. Moreover the entire closed triangle consists of the normalizations of nonzero nonnegative combinations of these three vectors, by writing $X=-N^{-1}(-NX)$ when $NX\le0$ componentwise. At the limit the triangle is nondegenerate, and $-\sum_i n_i$ has strictly positive product with every point of it. This proves open-hemisphere containment even in the limit. The vertices, side lengths and angles converge.

The ordered eigenvalues are continuous by the local metric comparison in Lemma~\ref{lem:rank}, which needs no multiplicity assumption for continuity. Hence the limiting first pair is double and $p\ge p_0$. Every limiting side and angle is at least $\pi/2$. If a limiting side is $\pi/2$, Proposition~\ref{prop:angle-classes} and Theorem~\ref{thm:short-side} leave only the regular octant. This is excluded by Lemma~\ref{lem:localdiag}. If all sides exceed $\pi/2$, an equilateral limit is excluded by the same lemma. The limit therefore belongs to the set. Since there are only finitely many orderings, this proves compactness for labelled triples.
\end{proof}

\subsection{Conclusion of the proof}
The proof of Theorem~\ref{thm:main} combines the acute case, Hatcher's nonacute hyperbolic theorem, the angle classes, the short-side theorem and the rank theorem with the compactness just proved.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Equilateral triangles have multiplicity two as proved in Section~\ref{sec:nodal}. For a nonequilateral triangle the Euclidean assertion follows from \cite[Theorem~1.2]{Siudeja} or \cite[Theorem~1.2]{CGY}. Rescale a nonflat metric to curvature $1$ or $-1$. Theorems~\ref{main} and~\ref{iso} give simplicity in the acute case. In negative curvature Hatcher's Corollary~1.4 \cite{Hatcher} covers the nonacute case.

In positive curvature, if a nonequilateral exception exists, its multiplicity is exactly two by Lemma~\ref{lem:trace}. The acute case is excluded, and Proposition~\ref{prop:angle-classes} leaves three obtuse angles and $1<p<2$, since the regular octant is equilateral. By Theorem~\ref{thm:short-side} all three sides exceed $\pi/2$. Choose $p_0$ equal to the degree of any one exception. The set in Lemma~\ref{lem:compact} is then nonempty, so the common eigenvalue attains its maximum $\mu$ there at a triple $s^0$.

By Theorem~\ref{thm:rank} the differential of $M$ at $s^0$ is invertible. Take its inverse function neighborhood inside the open set of nondegenerate nonequilateral triples with all three sides longer than $\pi/2$. This is possible even if two sides agree, because the coordinates are labelled and unrestricted. The image contains $(\mu+\varepsilon)I_2$ for all sufficiently small $\varepsilon>0$. The corresponding preimage has a double first positive eigenvalue by isolation of the pair and a strictly larger degree since $p\mapsto p(p+1)$ is strictly increasing. It belongs to the same superlevel set. This contradicts maximality and proves the assertion.
\end{proof}

\paragraph{Scope of the conclusion.}
Two uses of strictness in this argument are worth distinguishing. The sector estimates of Section~\ref{sec:hessian} use the strict inequalities $s_i>\pi/2$, through the inclusion of the sectors of radius $\pi/2$ and the disjointness of those of radius $\pi/4$, and they are never applied to a triangle with a side equal to $\pi/2$. Triangles with such a side are handled by Theorem~\ref{thm:short-side} and the separate calculation at the octant. Similarly, the threshold $p_0$ in Lemma~\ref{lem:compact} depends on the hypothetical exception used to choose it, and compactness uniform as $p_0\downarrow1$ is not needed.

The result provides a qualitative distinction between equal and unequal side triples. For instance, take labelled triples $(\pi/2,\pi/2,\pi/2+\varepsilon)$ with $0<\varepsilon<\pi/2$. The cosine law realizes them as sectors of radius $\pi/2$ and opening $\pi/2+\varepsilon$. Put $m=\pi/(\pi/2+\varepsilon)$. The separation of variables in Proposition~\ref{prop:angle-classes} gives $\mu_1=m(m+1)<6$, and the radial eigenfunction of eigenvalue $6$ shows $\mu_2\le6$. Consequently
\[
 0<\mu_2-\mu_1\le 6-m(m+1)\longrightarrow0
     \qquad(\varepsilon\downarrow0).
\]
This also illustrates why a small gap alone cannot identify a nonequilateral double point.

\appendix
\section{The spherical vector problem and a short side}\label{app:obtuse}

This appendix works with $\R^3$-valued functions on the unit sphere, with both radial and tangential components allowed. Two harmonic extensions of each positive scalar Neumann mode produce two vector eigenfields. A frame determined by a short side then forces the coordinates of each real vector ground state to have one sign. The main statement is the following.

\begin{theorem}\label{thm:short-side}
Let $T\subset\Sph$ have three obtuse angles and at least one side of length at most $\pi/2$. Then $2<\mu_1(T)<6$ and $\mu_1(T)$ is simple.
\end{theorem}

The proof rests on the spectral decomposition of the vector problem, which is established first for every nondegenerate spherical triangle in an open hemisphere. This decomposition uses no nodal or eigenvalue comparison result of Section~\ref{sec:nodal}, and it is also used in Sections~\ref{sec:nodal}, \ref{sec:sheets} and~\ref{sec:rank}.

Let $n_1,n_2,n_3$ be the exterior unit normals of the three planes that contain the sides $e_1,e_2,e_3$. Consider the componentwise energy $\int_T\sum_k|\nabla\mathbf F_k|^2$ and the mass $\int_T|\mathbf F|^2$ on
\[
 \mathcal V=\{\mathbf F\in H^1(T;\R^3): \mathbf F\cdot n_i=0\text{ on }e_i,\ i=1,2,3\}.
\]
The trace operator is continuous from $H^1(T)$ to $L^2(\partial T)$, so $\mathcal V$ is closed. It contains all compactly supported smooth fields and embeds compactly in $L^2$. Its energy plus mass is the squared $H^1$ norm. The associated eigenvalue problem has discrete spectrum and natural boundary condition $\partial_\nu\mathbf F\parallel n_i$ on the open side $e_i$, since the boundary pairing with every variation orthogonal to $n_i$ must vanish. More explicitly, in coordinates with one axis $n_i$, the normal component satisfies a Dirichlet condition and the two other components satisfy Neumann conditions. Odd reflection of the first component and even reflection of the other two give weak solutions through the side, so all three are smooth there. Write $\mu_j(T)=p_j(p_j+1)$ with $p_j>0$ for $j\ge1$. 
\begin{proposition}[Vector spectrum]\label{prop:vector}
The spectrum of the vector problem, with multiplicity, is the multiset
\begin{equation}\label{eq:vector-spec}
 \{2\}\ \uplus\ \{p_j(p_j-1),\ (p_j+1)(p_j+2):j\ge1\}
 \uplus\ \{\lambda_m^D:m\ge1\},
\end{equation}
where $\lambda_m^D$ are the Dirichlet eigenvalues of $T$. Each positive scalar Neumann mode gives one field on each of the two branches. Each scalar Dirichlet mode $\phi_m$ gives the field $x\times\nabla\phi_m$, where $x$ denotes position on the unit sphere.
\end{proposition}
\begin{proof}

\emph{The eigenfields.} For a Neumann eigenfunction $u_j$ of $\mu_j=p_j(p_j+1)$, the functions $r^{p_j}u_j$ and $r^{-p_j-1}u_j$ are harmonic on the Euclidean cone over $T$, by the formula
\[
 \Delta_{\R^3}(r^a u(x))=r^{a-2}
   \bigl(a(a+1)u(x)+\Delta_{\Sph}u(x)\bigr),\qquad x\in T .
\]
Indeed, $(-p_j-1)(-p_j)=p_j(p_j+1)$. Their gradients, restricted to the unit sphere, are
\[
 \nabla u_j+p_jxu_j,\qquad \nabla u_j-(p_j+1)xu_j .
\]
The ambient gradient components are harmonic and homogeneous of degrees $p_j-1$ and $-p_j-2$, so their restrictions satisfy the spherical equations with eigenvalues $(p_j-1)p_j$ and $(p_j+1)(p_j+2)$. The constant mode $u_0=1$ gives no field through its constant extension. The extension $r^{-1}$ gives $-x$ at radius one, so $x$ is taken as a single field with eigenvalue $2$. For a Dirichlet eigenfunction $\phi_m$ the field $x\times\nabla\phi_m$ is an eigenfield with eigenvalue $\lambda_m^D$, because its components are rotational derivatives of $\phi_m$, which commute with the spherical Laplacian. On a side $e_i$ the first two kinds of fields satisfy $\mathbf F\cdot n_i=\partial_{n_i}u_j=0$, since $x\cdot n_i=0$ there, and the third satisfies $(x\times\nabla\phi_m)\cdot n_i=\nabla\phi_m\cdot(n_i\times x)=0$, a tangential derivative of $\phi_m$ along $e_i$. Even reflection of the Neumann functions and odd reflection of the Dirichlet functions across the plane of $e_i$ give $\mathbf F(R_ix)=R_i\mathbf F(x)$ for the reflection $R_i$, on the reflected neighborhood. Differentiation in direction $n_i$ at the side gives $R_i\partial_\nu\mathbf F=-\partial_\nu\mathbf F$, which yields the natural condition. For the Dirichlet fields the change of sign under odd reflection cancels the factor $\det R_i=-1$ in the transformation of the cross product. For the Neumann branches the harmonic extensions are even, so the transformation law follows by the chain rule.

\emph{Membership in $H^1$ up to the vertices.}
The local estimate is the same for both scalar boundary conditions. At a corner of angle $\omega<\pi$ use geodesic polar distance $r$ and angular coordinate $\theta\in(0,\omega)$. With $z=\tan(r/2)$ the metric is $4(\dd z^2+z^2\dd\theta^2)/(1+z^2)^2$. For a scalar eigenvalue $\lambda\ge0$, write $a(z)=4\lambda/(1+z^2)^2$. The angular modes are the cosines for Neumann and sines for Dirichlet, of frequencies $\alpha_m=m\pi/\omega$, with $m\ge1$ and also $m=0$ in the Neumann case. Testing the equation against one mode gives the regular radial factor $z^{\alpha_m} v_m(z)$ with
\[
 (z^{2\alpha_m+1}v_m')'=-a(z)z^{2\alpha_m+1}v_m,\qquad v_m(0)=1 .
\]
The other independent factor has leading power $z^{-\alpha_m}$ or a logarithm when $\alpha_m=0$, and is excluded by finite energy. This follows also by reduction of order, multiplying the regular factor by a primitive of $z^{-2\alpha_m-1}v_m^{-2}$.

Choose $z_0>0$ inside the sector with $\lambda z_0^2\le1/4$. Integrating the displayed equation from zero, first once and then twice, gives
\[
 |v_m'(z)|\le\frac{4\lambda z}{2\alpha_m+2}
      \sup_{[0,z]}|v_m|,\qquad
 |v_m(z)-1|\le\frac{\lambda z^2}{\alpha_m+1}\sup_{[0,z]}|v_m|.
\]
The integral equation is a contraction on continuous functions on $[0,z_0]$, which also constructs this regular solution. Thus $\sup|v_m|\le4/3$, $|v_m|\ge2/3$, and the equation bounds $|v_m''|$ uniformly in $m$. At $z_0$ the Fourier coefficients of the scalar function are square summable by Parseval. Denote them by $b_m$ in orthonormal angular modes. On $0<z\le z_0/2$ the $m$th nonconstant term has second Cartesian derivatives bounded by
\[
 C |b_m|(1+\alpha_m)^2 z^{-2}(z/z_0)^{\alpha_m}.
\]
Indeed the radial factor is divided by $z_0^{\alpha_m}v_m(z_0)$ and each derivative is a bounded angular combination of $\partial_z$ and $z^{-1}\partial_\theta$. The uniform bounds on $v_m,v_m',v_m''$ give this estimate after two differentiations. By Cauchy--Schwarz the sum is $O(z^{\pi/\omega-2})$, since $\sum_{m\ge1}(1+\alpha_m)^4\,2^{-2(\alpha_m-\alpha_1)}<\infty$. The mode with $m=0$ has bounded second derivatives by $v_0'=O(z)$ and $v_0''=O(1)$. As $\pi/\omega>1$, all these bounds are square integrable against $z\,\dd z$ at zero. The metric factor is smooth and nonvanishing there. This proves that the displayed eigenfields belong to $H^1$.

For a bounded test field in $\mathcal V$, multiply by a cutoff equal to zero for $z\le \delta^2$, equal to one for $z\ge \delta$, and linear in $\log z$ in between, at each corner. Its squared gradient integral at that corner is $\omega/|\log \delta|$. Thus the cutoff fields converge in $H^1$ and integration by parts off the corners gives the weak vector equation in the limit. General test fields are limits of their bounded radial truncations $\mathbf F\mapsto \mathbf F\min(1,M/|\mathbf F|)$, with zero fixed. These projections preserve each linear trace constraint and are $1$-Lipschitz. Their derivatives agree with those of $\mathbf F$ on $|\mathbf F|<M$, so convergence follows by dominated convergence as $M\to\infty$.

\emph{Orthogonality and completeness.}
Choose real orthonormal scalar eigenbases, including orthogonal choices in repeated eigenspaces. The two fields from the same positive Neumann mode have inner product $\cQ_T(u_j)-p_j(p_j+1)\cM_T(u_j)=0$. Fields from different Neumann modes are orthogonal because both scalar forms are diagonal, and all the positive-mode fields are orthogonal to $x$. Here $x\cdot\nabla u_j=0$ pointwise. Write $J_xv=x\times v$ on the oriented tangent plane. The fields $J_x\nabla\phi_m$ are orthogonal to each other by the Dirichlet energy identity, to radial fields pointwise, and to all scalar gradients. Indeed for $\phi\in H_0^1(T)$ and $v\in H^1(T)$,
\[
 \int_T J_x\nabla\phi\cdot\nabla v
 =\int_T\dd\phi\wedge\dd v=0
\]
by approximation of $\phi$ by compactly supported smooth functions and distributional commutation of mixed derivatives. Each listed field has positive norm.

Let $\mathbf F\in L^2(T;\R^3)$ be orthogonal to every listed field. Taking differences and linear combinations of the two branches for each $j\ge1$ gives orthogonality to $xu_j$ and $\nabla u_j$ separately, since $2p_j+1>0$. Together with orthogonality to $x$, scalar completeness in $L^2(T)$ shows that $\mathbf F$ is tangential almost everywhere. The scalar eigenbases are also complete in their respective form domains $H^1(T)$ and $H^1_0(T)$. Indeed a function form-orthogonal to every scalar mode for the energy-plus-mass inner product has every $L^2$ coefficient zero by the weak equation. Thus
\[
 \int_T\mathbf F\cdot\nabla v=0\qquad(v\in H^1(T)).
\]

The one-form $\varpi$ metrically dual to $-J_x\mathbf F$ is closed in distributions even after extension by zero outside $T$. For every smooth test function $\psi$ near $\overline T$,
$\int_T\dd\psi\wedge\varpi=-\int_T\mathbf F\cdot\nabla\psi=0$.
This incorporates the boundary condition without taking a classical trace of $\mathbf F$.

Choose gnomonic coordinates on the containing hemisphere and a Euclidean disk $B$ containing the image of $\overline T$ in its interior. On this disk the coordinate and intrinsic norms are equivalent. Extend the coordinate coefficients of $\varpi$ by zero to the plane and convolve with smooth compactly supported approximate identities. The resulting forms are smooth and closed, and have primitives on $B$ by integration along radial segments. Normalize the primitives to have zero mean. Their gradients converge in $L^2(B)$, so by the Poincar\'e inequality the primitives converge in $H^1(B)$. The limit has differential $\varpi$, hence is constant on the connected complement in $B$ of the closed convex triangle. Subtract this constant. Equality of the interior and exterior traces on the polygon gives a potential $w\in H^1_0(T)$ with $\mathbf F=J_x\nabla w$. Orthogonality to every Dirichlet field now gives $\int_T\nabla w\cdot\nabla\phi_m=0$ for all $m$, hence $\nabla w=0$ by form density. This proves completeness, including the addition of multiplicities at coincidences in \eqref{eq:vector-spec}.

\end{proof}

With the vector spectrum at hand, a short side determines a frame in which every real vector ground state has coordinates of one sign. This gives the simplicity asserted in Theorem~\ref{thm:short-side}.

\begin{proof}[Proof of Theorem~\ref{thm:short-side}]
\emph{A frame adapted to the normals.} The normals are linearly independent because the triangle is nondegenerate, and their pairwise scalar products are positive, since $n_i\cdot n_j=-\cos A_k$ for the angle $A_k$ at the common vertex of $e_i$ and $e_j$ and all angles are obtuse. Label a side of length at most $\pi/2$ as $e_1$, with length $s_1$, so that $e_1$ is opposite the common vertex of $e_2$ and $e_3$. In the plane of $n_1,n_2$ let $\mathbf e=n_1$, and let $\mathbf t$ be the unit tangent at $n_1$ of the shorter arc from $n_1$ to $n_2$. In the triangle of the normals the angle at $n_1$ is $\pi-s_1\ge\pi/2$, as follows from the cosine law or by projecting $n_2$ and $n_3$ onto the tangent plane at $n_1$, where the angle between the projections has cosine $-\cos s_1$. Hence $n_3\cdot\mathbf t\le0$, while $n_3\cdot\mathbf e=n_3\cdot n_1>0$. Let $E_1$ be the unit vector in the direction of the projection of $n_3$ onto $\operatorname{span}(\mathbf e,\mathbf t)$. Its angle from $\mathbf e$, measured toward $\mathbf t$, lies in $(-\pi/2,0]$, and $E_1\cdot n_i=n_3\cdot n_i/|{\rm proj}\,n_3|>0$ for $i=1,2$. Therefore $n_1$ and $n_2$ lie in one closed quadrant of the plane starting at $E_1$. Let $E_2$ be the unit vector of the plane orthogonal to $E_1$ for which $E_2\cdot n_1\le0$ and $E_2\cdot n_2\le0$, and let $E_3$ be a unit normal of the plane with $n_3\cdot E_3<0$. In the frame $(E_1,E_2,E_3)$ the normals $n_1,n_2$ have the form $(\kappa_1,-\kappa_2,0)$ with $\kappa_1>0$, $\kappa_2\ge0$, and $\kappa_2>0$ for at least one of them, and $n_3$ has the form $(\kappa_3,0,-\kappa_4)$ with $\kappa_3,\kappa_4>0$.

\emph{Positivity of the vector ground state.} On a side with normal $(\kappa_1,-\kappa_2,0)$, $\kappa_1,\kappa_2>0$, the trace and natural conditions are $\kappa_1\mathbf F_1=\kappa_2\mathbf F_2$ and $\kappa_2\partial_\nu\mathbf F_1+\kappa_1\partial_\nu\mathbf F_2=0$, together with $\partial_\nu\mathbf F_3=0$. If $\kappa_2=0$ the trace condition is $\mathbf F_1=0$. The third side couples $\mathbf F_1$ and $\mathbf F_3$ in the same manner. The space $\mathcal V$ is closed under taking the componentwise absolute value, which preserves energy and mass, so the absolute value of a real ground state is a nonnegative ground state. Each of its components solves the scalar equation inside $T$ and is therefore either positive in the interior or identically zero, by the strong maximum principle. If a component vanished identically, both Cauchy data of its partner would vanish on a coupled open side, and the partner would vanish by unique continuation. The positive couplings connect all three indices, so all components are positive inside. On the open coupled sides the participating components are positive as well. If both vanished at a point, Hopf's lemma would give normal derivatives of the same strict sign, contradicting the positive linear relation between them. The regularity on open sides follows from the reflection parity. Here and in this argument the absolute values are taken component by component. For any real nonzero ground state $\mathbf F$, each of its componentwise absolute values is therefore strictly positive in the interior. Continuity on the connected interior makes each component of $\mathbf F$ have constant sign, and the positive traces on each coupled side for the field of absolute values make those signs agree. Hence a nonzero ground state cannot vanish at a fixed interior point in its first component. The evaluation of that component is injective on the ground eigenspace, and the ground eigenvalue $\gamma$ of the vector problem is simple.

\emph{Conclusion.} A constant vector in $\mathcal V$ is zero because the normals are independent, so $\gamma>0$. Since $x$ is an eigenfield with eigenvalue $2$, $\gamma\le2$. If $\gamma=2$, the ground eigenspace would be spanned by $x$, so the coordinates of $x$ in the frame $(E_1,E_2,E_3)$ would have one common sign on $T$, and the pairwise scalar products of the vertices would be nonnegative. That is impossible for three obtuse angles. If every $c_i=\cos s_i$ were nonnegative, the cosine law $\cos A_i=(c_i-c_jc_k)/(\sin s_j\sin s_k)<0$ would give $c_i<c_jc_k$ for each $i$, which fails for a maximal $c_i$ because $c_jc_k\le c_i$. Thus $\gamma<2$. The Dirichlet ground energy of $T$ exceeds $2$, by strict domain monotonicity from a containing hemisphere, whose height function is a positive Dirichlet eigenfunction at $2$. Equality would make an extension by zero a ground state on that hemisphere. In \eqref{eq:vector-spec} the values $2$, $(p_j+1)(p_j+2)$ and $\lambda_m^D$ are all at least $2>\gamma$, so $\gamma=p_j(p_j-1)$ for some $j$. Every $p_j(p_j-1)\ge\gamma>0$, so every $p_j>1$. Since $p(p-1)$ is increasing for $p>1$, the lowest value of that branch is $p_1(p_1-1)$, with the multiplicity of $\mu_1$. As $\gamma$ is simple, $\mu_1$ is simple, and $0<p_1(p_1-1)<2$ gives $1<p_1<2$, that is $2<\mu_1<6$.
\end{proof}

\section{Integer expansion of the scalar comparison}\label{app:coeff}
For an explicit check of Lemma~\ref{lem:poly}, the following table gives every integer $q_j$ in
\[
 \mathsf U-\mathsf V=15925248\sum_{j=0}^{35}q_j\tau^j .
\]
Here $\mathsf U,\mathsf V$ are the two polynomials displayed in its proof. To reproduce the arithmetic, use coefficient lists in ascending order. For lists $a,b$ write
$(a*b)_j=\sum_{i=\max(0,j-\deg b)}^{\min(j,\deg a)}a_i b_{j-i}$.
This rule follows by collecting the products of monomials of total degree $j$. A superscript in parentheses on a list denotes its repeated convolution. Write $\mathbf 1=(1)$ and use polynomial names for their coefficient lists. A constant added to a list changes only the first entry. Starting with \eqref{eq:polydata}, form
\begin{align*}
 \mathsf k&=2\mathsf P*(4\mathsf P^{(2)}-\mathsf R^{(2)}),\\
 \mathsf d&=3\mathsf R*(2\mathsf P^{(2)}-\mathsf P*\mathsf R+\mathsf R^{(2)}),\\
 \mathsf U&=21\mathsf P*\mathsf k^{(2)}*\mathsf A^{(2)}*(\mathsf A+\mathsf C)*(157\mathsf H^{(2)}+900\mathbf 1)^{(2)},\\
 \mathsf V&=10^4\mathsf N^2(\mathsf H^{(4)}-81\mathbf 1)*\mathsf d^{(2)}*\mathsf R^{(16)}*(7\mathsf P*\mathsf A+11\mathsf C).
\end{align*}
Thus each entry $q_j$ below is $(\mathsf U_j-\mathsf V_j)/15925248$. For example $\mathsf V_0=0$, while $\mathsf U_0=21\cdot 6^2\cdot 2189967360^2\cdot3397386240\cdot2313^2$.
\begin{center}
\footnotesize
\begin{tabular}{@{}r@{\enspace}r@{\qquad}r@{\enspace}r@{}}
\toprule
$j$ & $q_j$ & $j$ & $q_j$\\\midrule
0&4138157959957575353889718272000&18&7691599590358536018155468422784126159550\\
1&133553613886380363991216029696000&19&6785638964535438875025482162802659911995\\
2&2104818469887194588301788971008000&20&5688176294399762070529007583985024292506\\
3&21605373395212085769208480992460800&21&4627013605460793488316875037722038565551\\
4&162498724672164341108368245808988160&22&3659907882968185412563645420961664035092\\
5&954756719985152926111829746175199360&23&2758726840559840137598162686486638866640\\
6&4559566168490028977902766184002837088&24&1920619730458760151119975884164461363520\\
7&18170377187794475357533626889269627888&25&1198968310477061222396483283588300330144\\
8&61522956554526636310599899998505601168&26&655818920879310454556991796886559538816\\
9&179212101996078381194595702015857627184&27&308804753899652718138815422218981760000\\
10&453016079470862871905130279579102585486&28&123268857686474556350982441726936289792\\
11&999691808288968766231323085674008284631&29&41056165282664260553402613510232870656\\
12&1933791751851529900612361815512113590002&30&11190614170900337039014954229445903360\\
13&3288680393344653329756283551206721374035&31&2431642364719542985828099509771264000\\
14&4929045548058157753876023935584527896320&32&405297045489221175329664775557120000\\
15&6528823110103970058067222055274395556334&33&48693979395163465464975893913600000\\
16&7675436022843300712537351839628717246564&34&3757312633337340612696664473600000\\
17&8070284074809668882164193907983136869358&35&139970525921900203382931456000000\\
\bottomrule
\end{tabular}
\end{center}

The strictly positive entries in this table alone suffice for the qualitative contradiction, since they give $\mathsf V/\mathsf U<1$ on the positive axis. For the quantitative version, if $b_j$ denotes the entry in the shorter table of Lemma~\ref{lem:poly}, one can check the divisions without rounding by using
\[
 (999-b_j)\mathsf U_j < 1000\cdot15925248\,q_j
              \le (1000-b_j)\mathsf U_j .
\]
Indeed substituting $15925248\,q_j=\mathsf U_j-\mathsf V_j$ reduces this pair to
$b_j \mathsf U_j\le1000\mathsf V_j<(b_j+1)\mathsf U_j$. All tests involve just the coefficients of the displayed polynomials.

\section*{Code and reproducibility}\label{sec:code}
\addcontentsline{toc}{section}{Code and reproducibility}

The proof contains a single finite computation: the expansion, in Section~\ref{sec:scalar} and Appendix~\ref{app:coeff}, of the inequality \eqref{eq:mainpoly} into two polynomials $\mathsf U,\mathsf V$ of degree $35$ in $\tau$ with integer coefficients. Two programs that recompute this expansion and compare it with the printed numbers are archived on Zenodo, with DOI \href{https://doi.org/10.5281/zenodo.25112392}{10.5281/zenodo.25112392} \cite{Code}.

Both programs use exact rational arithmetic and no floating-point numbers. They read the printed tables directly from the \LaTeX{} sources of Section~\ref{sec:scalar} and Appendix~\ref{app:coeff}, so any discrepancy of a single digit makes them fail. They reach the printed numbers by different routes and share no code.
\begin{itemize}
\item \texttt{check\_identities.py} evaluates every quantity at $\tau=1,\dots,36$. Each identity it checks is an equality of polynomials of degree at most $35$, so agreement at these $36$ points proves it. It verifies the identity with $\Pi(\tau)$ in the proof of Lemma~\ref{lem:radlow}, the coefficient table \eqref{eq:polydata}, the product formulas for $\mathsf U$ and $\mathsf V$ in the proof of Lemma~\ref{lem:poly}, the integers $q_j$ of Appendix~\ref{app:coeff}, and the table of quotients $\lfloor1000\,\mathsf V_j/\mathsf U_j\rfloor$, whose maximum $970$ gives $\mathsf V/\mathsf U<971/1000$.
\item \texttt{verify\_convolution.py} builds $\mathsf U$ and $\mathsf V$ as products of coefficient lists, by the rule stated in Appendix~\ref{app:coeff}, without evaluating at sample points. It verifies $1000\,\mathsf V_j<971\,\mathsf U_j$ for every $j$, the integers $q_j$, the constant $2913/4000$ of Corollary~\ref{cor:margin} and the gap $87/4000$ used in the proof of Theorem~\ref{thm:rank}.
\end{itemize}
The programs require Python~3.10 or later and only its standard library. The command \texttt{python3 run\_all.py} runs both in under a second, and the archive includes the expected output. The analytic arguments of Sections~\ref{sec:nodal}--\ref{sec:global} and Appendix~\ref{app:obtuse} are not computer-verified; the programs certify only that the numbers printed in Section~\ref{sec:scalar} and Appendix~\ref{app:coeff} are the ones these arguments require.

\bigskip
\noindent{\footnotesize\scshape Universidad Nacional de Colombia, Medellín, Colombia}\par
\noindent{\footnotesize\itshape E-mail address}{\footnotesize: \href{mailto:sapinedamo@unal.edu.co}{\nolinkurl{sapinedamo@unal.edu.co}}}

\end{document}